\documentclass[10pt,letterpaper,reqno]{amsart}

\usepackage[margin=0.86in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\setlist{itemsep=2pt, topsep=3pt, parsep=0pt}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,shapes.geometric,fit,calc,patterns}
\usepackage[hyperfootnotes=false]{hyperref}

\makeatletter
\def\@settitle{\begin{center}%
  \baselineskip15\p@\relax
  \bfseries\large
  \@title
  \end{center}%
}
\def\@setauthors{%
  \begingroup
  \trivlist
  \centering\footnotesize \@topsep24\p@\relax
  \advance\@topsep by -\baselineskip
  \item\relax
  \author@andify\authors
  \def\\{\protect\linebreak}%
  {\normalsize\authors}%
  \ifx\@empty\@date\else
    \\[5pt]{\small\@date}%
  \fi
  \endtrivlist
  \endgroup
}
\def\@setdate{}
\makeatother

\definecolor{linkblue}{RGB}{0,70,170}
\definecolor{priorfill}{RGB}{214,238,218}
\definecolor{priorborder}{RGB}{56,132,76}
\definecolor{newfill}{RGB}{24,116,54}
\definecolor{newborder}{RGB}{12,72,32}
\definecolor{openfill}{RGB}{242,242,244}
\definecolor{openborder}{RGB}{120,120,128}
\definecolor{curveblue}{RGB}{20,76,154}
\definecolor{curvebluefill}{RGB}{218,232,250}
\definecolor{ceilingred}{RGB}{172,28,42}
\definecolor{accentteal}{RGB}{14,110,102}
\definecolor{accentamber}{RGB}{176,102,12}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue,
  pdftitle={The Miranda-Paolini-Stepanov (2006) Horseshoe Conjecture Is True},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{problem}[theorem]{Problem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\Int}{Int}
\DeclareMathOperator{\SMT}{SMT}
\DeclareMathOperator{\cl}{cl}
\newcommand{\Haus}{\mathcal{H}^1}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Oext}{\Omega_{\mathrm{ext}}}
\newcommand{\Otilde}{\widetilde{\Omega}}
\newcommand{\OtildeOne}{\widetilde{\Omega}_1}

\def\invcurveA{(0.7648,-0.6442) (0.7652,-0.6445) (0.7662,-0.6453) (0.7681,-0.6466) (0.7707,-0.6484) (0.7741,-0.6506) (0.7784,-0.6531) (0.7837,-0.6560) (0.7901,-0.6593) (0.7975,-0.6628) (0.8061,-0.6665) (0.8159,-0.6704) (0.8272,-0.6744) (0.8399,-0.6785) (0.8542,-0.6825) (0.8704,-0.6865) (0.8884,-0.6902) (0.9086,-0.6936) (0.9311,-0.6964) (0.9561,-0.6986) (0.9839,-0.6998) (1.0148,-0.6998) (1.0492,-0.6983) (1.0873,-0.6948) (1.1296,-0.6888) (1.1764,-0.6797) (1.2283,-0.6665) (1.2857,-0.6484) (1.3491,-0.6239) (1.4189,-0.5915) (1.4957,-0.5491) (1.5796,-0.4942) (1.6707,-0.4232) (1.7685,-0.3321) (1.8717,-0.2153) (1.9778,-0.0661) (2.0820,0.1242) (2.1762,0.3663) (2.2465,0.6726)}
\def\invcurveB{(0.9394,-0.3429) (0.9398,-0.3430) (0.9411,-0.3434) (0.9432,-0.3440) (0.9463,-0.3448) (0.9502,-0.3457) (0.9552,-0.3466) (0.9612,-0.3475) (0.9682,-0.3484) (0.9764,-0.3491) (0.9857,-0.3497) (0.9963,-0.3500) (1.0083,-0.3499) (1.0216,-0.3494) (1.0365,-0.3482) (1.0530,-0.3464) (1.0712,-0.3437) (1.0913,-0.3400) (1.1134,-0.3349) (1.1377,-0.3284) (1.1642,-0.3200) (1.1933,-0.3094) (1.2250,-0.2962) (1.2596,-0.2799) (1.2973,-0.2597) (1.3381,-0.2351) (1.3823,-0.2049) (1.4300,-0.1682) (1.4812,-0.1235) (1.5357,-0.0691) (1.5933,-0.0030) (1.6533,0.0775) (1.7145,0.1753) (1.7751,0.2945) (1.8321,0.4395) (1.8805,0.6161) (1.9132,0.8306) (1.9187,1.0903) (1.8797,1.4022)}
\def\invcurveC{(1.0000,0.0000) (1.0004,0.0000) (1.0018,0.0001) (1.0040,0.0002) (1.0071,0.0006) (1.0112,0.0011) (1.0161,0.0019) (1.0221,0.0031) (1.0290,0.0047) (1.0369,0.0068) (1.0459,0.0095) (1.0559,0.0129) (1.0671,0.0170) (1.0795,0.0221) (1.0931,0.0283) (1.1079,0.0357) (1.1241,0.0444) (1.1417,0.0549) (1.1608,0.0672) (1.1813,0.0816) (1.2034,0.0986) (1.2270,0.1185) (1.2523,0.1418) (1.2792,0.1690) (1.3077,0.2008) (1.3376,0.2380) (1.3688,0.2815) (1.4010,0.3324) (1.4337,0.3919) (1.4663,0.4617) (1.4977,0.5436) (1.5265,0.6397) (1.5505,0.7526) (1.5665,0.8853) (1.5703,1.0411) (1.5553,1.2236) (1.5124,1.4363) (1.4285,1.6821) (1.2849,1.9617)}
\def\invcurveD{(0.9394,0.3429) (0.9398,0.3431) (0.9410,0.3436) (0.9430,0.3445) (0.9459,0.3459) (0.9495,0.3478) (0.9539,0.3503) (0.9590,0.3534) (0.9650,0.3573) (0.9717,0.3620) (0.9792,0.3676) (0.9875,0.3742) (0.9966,0.3819) (1.0065,0.3909) (1.0171,0.4014) (1.0285,0.4134) (1.0407,0.4272) (1.0537,0.4430) (1.0674,0.4611) (1.0817,0.4817) (1.0966,0.5053) (1.1120,0.5321) (1.1278,0.5626) (1.1437,0.5974) (1.1595,0.6371) (1.1749,0.6823) (1.1893,0.7338) (1.2021,0.7926) (1.2124,0.8598) (1.2191,0.9365) (1.2206,1.0242) (1.2146,1.1243) (1.1984,1.2386) (1.1680,1.3688) (1.1181,1.5164) (1.0414,1.6827) (0.9282,1.8678) (0.7651,2.0699) (0.5344,2.2834)}
\def\invcurveE{(0.7648,0.6442) (0.7652,0.6445) (0.7662,0.6454) (0.7677,0.6470) (0.7699,0.6492) (0.7727,0.6523) (0.7759,0.6561) (0.7797,0.6608) (0.7840,0.6665) (0.7887,0.6732) (0.7938,0.6810) (0.7993,0.6901) (0.8052,0.7005) (0.8114,0.7124) (0.8178,0.7258) (0.8244,0.7410) (0.8312,0.7582) (0.8379,0.7775) (0.8445,0.7991) (0.8509,0.8234) (0.8569,0.8507) (0.8622,0.8811) (0.8665,0.9152) (0.8695,0.9534) (0.8708,0.9960) (0.8697,1.0438) (0.8656,1.0971) (0.8574,1.1568) (0.8441,1.2234) (0.8241,1.2978) (0.7954,1.3806) (0.7554,1.4727) (0.7010,1.5745) (0.6278,1.6863) (0.5303,1.8079) (0.4013,1.9378) (0.2314,2.0728) (0.0089,2.2068) (-0.2810,2.3282)}
\def\invcurveF{(0.4976,0.8674) (0.4978,0.8678) (0.4984,0.8690) (0.4994,0.8710) (0.5006,0.8739) (0.5022,0.8777) (0.5039,0.8824) (0.5058,0.8881) (0.5079,0.8949) (0.5100,0.9028) (0.5122,0.9120) (0.5142,0.9224) (0.5162,0.9341) (0.5179,0.9474) (0.5194,0.9622) (0.5204,0.9788) (0.5208,0.9972) (0.5205,1.0176) (0.5193,1.0403) (0.5170,1.0653) (0.5132,1.0929) (0.5077,1.1233) (0.5001,1.1569) (0.4899,1.1937) (0.4765,1.2342) (0.4591,1.2787) (0.4369,1.3274) (0.4088,1.3806) (0.3734,1.4387) (0.3291,1.5017) (0.2737,1.5696) (0.2047,1.6424) (0.1186,1.7194) (0.0115,1.7994) (-0.1218,1.8801) (-0.2875,1.9579) (-0.4934,2.0265) (-0.7483,2.0761) (-1.0623,2.0907)}
\def\figThreeTrue{(0.0000,0.0000) (0.0495,0.0001) (0.0990,0.0006) (0.1485,0.0022) (0.1980,0.0051) (0.2475,0.0100) (0.2970,0.0173) (0.3465,0.0274) (0.3960,0.0408) (0.4455,0.0579) (0.4950,0.0793) (0.5445,0.1053) (0.5940,0.1363) (0.6435,0.1729) (0.6930,0.2153) (0.7425,0.2640) (0.7920,0.3195) (0.8415,0.3820) (0.8910,0.4520) (0.9405,0.5298) (0.9900,0.6158) (1.0395,0.7103) (1.0890,0.8136) (1.1385,0.9261) (1.1880,1.0477) (1.2375,1.1700) (1.2870,1.2884) (1.3365,1.4027) (1.3860,1.5128) (1.4355,1.6182) (1.4850,1.7188) (1.5345,1.8153) (1.5840,1.9119) (1.6335,2.0091) (1.6830,2.1065) (1.7325,2.2041) (1.7820,2.3015) (1.8315,2.3985) (1.8810,2.4949) (1.9305,2.5903) (1.9800,2.6845) (2.0295,2.7773) (2.0790,2.8683) (2.1285,2.9573) (2.1780,3.0440) (2.2275,3.1280) (2.2770,3.2090) (2.3265,3.2869) (2.3760,3.3612) (2.4255,3.4316) (2.4750,3.4979) (2.5245,3.5598) (2.5740,3.6169) (2.6235,3.6691) (2.6730,3.7160) (2.7225,3.7575) (2.7720,3.7933) (2.8215,3.8232) (2.8710,3.8471) (2.9205,3.8648) (2.9700,3.8763) (3.0195,3.8814) (3.0690,3.8802) (3.1185,3.8725) (3.1680,3.8586) (3.2175,3.8384) (3.2670,3.8121) (3.3165,3.7799) (3.3660,3.7385) (3.4155,3.6780) (3.4650,3.5976) (3.5145,3.4973) (3.5640,3.3769) (3.6135,3.2365) (3.6630,3.0758) (3.7125,2.8949) (3.7620,2.6939) (3.8115,2.4726) (3.8610,2.2312) (3.9105,1.9696) (3.9600,1.6880) (4.0095,1.3864) (4.0590,1.0649) (4.1085,0.7236) (4.1580,0.3626) (4.2075,0.0000) (4.2570,0.0000) (4.3065,0.0000) (4.3560,0.0000) (4.4055,0.0000) (4.4550,0.0000) (4.5045,0.0000) (4.5540,0.0000) (4.6035,0.0000) (4.6530,0.0000) (4.7025,0.0000) (4.7520,0.0000) (4.8015,0.0000) (4.8510,0.0000) (4.9005,0.0000) (4.9500,0.0000) (4.9995,0.0000) (5.0490,0.0000) (5.0985,0.0000) (5.1480,0.0000) (5.1975,0.0000) (5.2470,0.0000) (5.2965,0.0000) (5.3460,0.0000) (5.3955,0.0000) (5.4450,0.0000) (5.4945,0.0000) (5.5440,0.0000) (5.5935,0.0000) (5.6430,0.0000) (5.6925,0.0000) (5.7420,0.0000) (5.7915,0.0000) (5.8410,0.0000) (5.8905,0.0000)}
\def\figThreeEnvA{(0.0000,0.0000) (0.0625,0.0002) (0.1250,0.0013) (0.1875,0.0044) (0.2500,0.0104) (0.3125,0.0203) (0.3750,0.0351) (0.4375,0.0557) (0.5000,0.0831) (0.5625,0.1182) (0.6250,0.1620) (0.6875,0.2154) (0.7500,0.2794) (0.8125,0.3549) (0.8750,0.4427) (0.9375,0.5437) (1.0000,0.6590) (1.0625,0.7892) (1.1250,0.9354) (1.1875,1.0982) (1.2500,1.2786) (1.3125,1.4774) (1.3750,1.6954) (1.4375,1.9332) (1.5000,2.1918)}
\def\figThreeEnvB{(1.5382,1.9802) (1.5765,2.0727) (1.6147,2.1672) (1.6529,2.2635) (1.6912,2.3618) (1.7294,2.4620) (1.7676,2.5642) (1.8059,2.6683) (1.8441,2.7743) (1.8824,2.8823) (1.9206,2.9923) (1.9588,3.1042) (1.9971,3.2182) (2.0353,3.3342) (2.0735,3.4523) (2.1118,3.5724) (2.1500,3.6947)}
\def\figThreeEnvRowA{(2.1500,3.6222) (2.1933,3.6257) (2.2367,3.6303) (2.2800,3.6358) (2.3233,3.6424) (2.3667,3.6502) (2.4100,3.6593) (2.4533,3.6696) (2.4967,3.6814) (2.5400,3.6946) (2.5833,3.7094) (2.6267,3.7260) (2.6700,3.7442) (2.7133,3.7644) (2.7567,3.7866) (2.8000,3.8110)}
\def\figThreeEnvRowB{(2.8000,3.8509) (2.8100,3.8515) (2.8200,3.8522) (2.8300,3.8531) (2.8400,3.8540) (2.8500,3.8550) (2.8600,3.8562) (2.8700,3.8575) (2.8800,3.8589) (2.8900,3.8605) (2.9000,3.8621) (2.9100,3.8639) (2.9200,3.8659) (2.9300,3.8680) (2.9400,3.8702) (2.9500,3.8725)}
\def\figThreeEnvRowC{(2.9500,3.8875) (2.9617,3.8861) (2.9733,3.8849) (2.9850,3.8839) (2.9967,3.8830) (3.0083,3.8824) (3.0200,3.8820) (3.0317,3.8817) (3.0433,3.8817) (3.0550,3.8819) (3.0667,3.8823) (3.0783,3.8829) (3.0900,3.8838) (3.1017,3.8848) (3.1133,3.8861) (3.1250,3.8876)}
\def\figThreeEnvRowD{(3.1250,3.8781) (3.1387,3.8717) (3.1525,3.8655) (3.1662,3.8598) (3.1800,3.8543) (3.1937,3.8492) (3.2075,3.8444) (3.2212,3.8399) (3.2350,3.8359) (3.2487,3.8322) (3.2625,3.8288) (3.2762,3.8259) (3.2900,3.8233) (3.3037,3.8211) (3.3175,3.8193) (3.3312,3.8180)}
\def\figThreeEnvRowE{(3.3312,3.7694) (3.4044,3.7089) (3.4776,3.6292) (3.5507,3.5303) (3.6239,3.4120) (3.6971,3.2742) (3.7703,3.1167) (3.8435,2.9395) (3.9166,2.7424) (3.9898,2.5253) (4.0630,2.2881) (4.1362,2.0306) (4.2094,1.7529) (4.2825,1.4548) (4.3557,1.1361) (4.4289,0.7969)}
\def\figThreeEnvRowF{(4.4289,0.0000) (4.5263,0.0000) (4.6238,0.0000) (4.7212,0.0000) (4.8187,0.0000) (4.9161,0.1348) (5.0135,0.2404) (5.1110,0.3081) (5.2084,0.3379) (5.3059,0.3296) (5.4033,0.2834) (5.5007,0.1992) (5.5982,0.0772) (5.6956,0.0000) (5.7930,0.0000) (5.8905,0.0000)}
\def\figFourChord{(0.0000,0.0000) (0.0603,0.0666) (0.1206,0.1333) (0.1809,0.1998) (0.2412,0.2664) (0.3015,0.3328) (0.3618,0.3992) (0.4221,0.4655) (0.4823,0.5317) (0.5426,0.5977) (0.6029,0.6636) (0.6632,0.7293) (0.7235,0.7949) (0.7838,0.8602) (0.8441,0.9253) (0.9044,0.9902) (0.9647,1.0548) (1.0250,1.1192) (1.0853,1.1833) (1.1456,1.2471) (1.2059,1.3105) (1.2662,1.3737) (1.3265,1.4365) (1.3867,1.4989) (1.4470,1.5610) (1.5073,1.6226) (1.5676,1.6839) (1.6279,1.7447) (1.6882,1.8051) (1.7485,1.8651) (1.8088,1.9246) (1.8691,1.9835) (1.9294,2.0420) (1.9897,2.1000) (2.0500,2.1574) (2.1103,2.2143) (2.1706,2.2707) (2.2308,2.3265) (2.2911,2.3817) (2.3514,2.4362) (2.4117,2.4902) (2.4720,2.5436) (2.5323,2.5963) (2.5926,2.6483) (2.6529,2.6997) (2.7132,2.7504) (2.7735,2.8004) (2.8338,2.8497) (2.8941,2.8983) (2.9544,2.9462) (3.0147,2.9933) (3.0750,3.0397) (3.1352,3.0853) (3.1955,3.1301) (3.2558,3.1741) (3.3161,3.2174) (3.3764,3.2598) (3.4367,3.3014) (3.4970,3.3422) (3.5573,3.3821) (3.6176,3.4212) (3.6779,3.4594) (3.7382,3.4968) (3.7985,3.5333) (3.8588,3.5688) (3.9191,3.6035) (3.9794,3.6373) (4.0396,3.6702) (4.0999,3.7021) (4.1602,3.7331) (4.2205,3.7632) (4.2808,3.7923) (4.3411,3.8205) (4.4014,3.8477) (4.4617,3.8739) (4.5220,3.8991) (4.5823,3.9234) (4.6426,3.9467) (4.7029,3.9690) (4.7632,3.9903) (4.8235,4.0106) (4.8837,4.0299) (4.9440,4.0481) (5.0043,4.0654) (5.0646,4.0816) (5.1249,4.0968) (5.1852,4.1110) (5.2455,4.1241) (5.3058,4.1362) (5.3661,4.1472) (5.4264,4.1573) (5.4867,4.1662) (5.5470,4.1741) (5.6073,4.1810) (5.6676,4.1868) (5.7279,4.1915) (5.7881,4.1952) (5.8484,4.1979) (5.9087,4.1995) (5.9690,4.2000)}
\def\figFourG{(0.0000,0.0000) (0.0603,0.0666) (0.1206,0.1332) (0.1809,0.1996) (0.2412,0.2659) (0.3015,0.3320) (0.3618,0.3978) (0.4221,0.4632) (0.4823,0.5284) (0.5426,0.5931) (0.6029,0.6575) (0.6632,0.7214) (0.7235,0.7849) (0.7838,0.8478) (0.8441,0.9103) (0.9044,0.9722) (0.9647,1.0335) (1.0250,1.0942) (1.0853,1.1544) (1.1456,1.2139) (1.2059,1.2727) (1.2662,1.3309) (1.3265,1.3884) (1.3867,1.4452) (1.4470,1.5013) (1.5073,1.5566) (1.5676,1.6112) (1.6279,1.6650) (1.6882,1.7181) (1.7485,1.7704) (1.8088,1.8218) (1.8691,1.8725) (1.9294,1.9223) (1.9897,1.9713) (2.0500,2.0194) (2.1103,2.0667) (2.1706,2.1131) (2.2308,2.1586) (2.2911,2.2032) (2.3514,2.2470) (2.4117,2.2898) (2.4720,2.3317) (2.5323,2.3727) (2.5926,2.4127) (2.6529,2.4518) (2.7132,2.4900) (2.7735,2.5272) (2.8338,2.5634) (2.8941,2.5987) (2.9544,2.6330) (3.0147,2.6663) (3.0750,2.6987) (3.1352,2.7300) (3.1955,2.7604) (3.2558,2.7897) (3.3161,2.8181) (3.3764,2.8454) (3.4367,2.8718) (3.4970,2.8971) (3.5573,2.9214) (3.6176,2.9447) (3.6779,2.9670) (3.7382,2.9882) (3.7985,3.0085) (3.8588,3.0277) (3.9191,3.0459) (3.9794,3.0631) (4.0396,3.0792) (4.0999,3.0943) (4.1602,3.1084) (4.2205,3.1215) (4.2808,3.1336) (4.3411,3.1446) (4.4014,3.1546) (4.4617,3.1636) (4.5220,3.1716) (4.5823,3.1786) (4.6426,3.1846) (4.7029,3.1895) (4.7632,3.1935) (4.8235,3.1965) (4.8837,3.1985) (4.9440,3.1994) (5.0043,3.1994) (5.0646,3.1985) (5.1249,3.1965) (5.1852,3.1936) (5.2455,3.1897) (5.3058,3.1849) (5.3661,3.1791) (5.4264,3.1724) (5.4867,3.1647) (5.5470,3.1561) (5.6073,3.1466) (5.6676,3.1362) (5.7279,3.1249) (5.7881,3.1127) (5.8484,3.0996) (5.9087,3.0857) (5.9690,3.0708)}
\def\figFourFmaster{(0.0000,0.0000) (0.0603,0.0666) (0.1206,0.1331) (0.1809,0.1995) (0.2412,0.2655) (0.3015,0.3311) (0.3618,0.3962) (0.4221,0.4607) (0.4823,0.5246) (0.5426,0.5876) (0.6029,0.6497) (0.6632,0.7109) (0.7235,0.7709) (0.7838,0.8299) (0.8441,0.8875) (0.9044,0.9438) (0.9647,0.9996) (1.0250,1.0554) (1.0853,1.1112) (1.1456,1.1670) (1.2059,1.2224) (1.2662,1.2772) (1.3265,1.3313) (1.3867,1.3847) (1.4470,1.4373) (1.5073,1.4892) (1.5676,1.5403) (1.6279,1.5906) (1.6882,1.6401) (1.7485,1.6888) (1.8088,1.7366) (1.8691,1.7834) (1.9294,1.8293) (1.9897,1.8742) (2.0500,1.9182) (2.1103,1.9610) (2.1706,2.0028) (2.2308,2.0434) (2.2911,2.0828) (2.3514,2.1209) (2.4117,2.1578) (2.4720,2.1933) (2.5323,2.2273) (2.5926,2.2606) (2.6529,2.2939) (2.7132,2.3273) (2.7735,2.3606) (2.8338,2.3939) (2.8941,2.4272) (2.9544,2.4605) (3.0147,2.4939) (3.0750,2.5272) (3.1352,2.5605) (3.1955,2.5938) (3.2558,2.6271) (3.3161,2.6605) (3.3764,2.6938) (3.4367,2.7271) (3.4970,2.7604) (3.5573,2.7937) (3.6176,2.8271) (3.6779,2.8604) (3.7382,2.8937) (3.7985,2.9270) (3.8588,2.9603) (3.9191,2.9937) (3.9794,3.0270) (4.0396,3.0603) (4.0999,3.0936) (4.1602,3.1269) (4.2205,3.1603) (4.2808,3.1936) (4.3411,3.2269) (4.4014,3.2602) (4.4617,3.2935) (4.5220,3.3269) (4.5823,3.3602) (4.6426,3.3935) (4.7029,3.4268) (4.7632,3.4601) (4.8235,3.4935) (4.8837,3.5268) (4.9440,3.5601) (5.0043,3.5934) (5.0646,3.6267) (5.1249,3.6601) (5.1852,3.6934) (5.2455,3.7267) (5.3058,3.7600) (5.3661,3.7933) (5.4264,3.8267) (5.4867,3.8600) (5.5470,3.8933) (5.6073,3.9266) (5.6676,3.9599) (5.7279,3.9933) (5.7881,4.0266) (5.8484,4.0599) (5.9087,4.0932) (5.9690,4.1265)}
\def\figFourPhiCap{(0.0000,0.0000) (0.0603,0.0666) (0.1206,0.1331) (0.1809,0.1995) (0.2412,0.2655) (0.3015,0.3311) (0.3618,0.3962) (0.4221,0.4607) (0.4823,0.5246) (0.5426,0.5876) (0.6029,0.6497) (0.6632,0.7109) (0.7235,0.7709) (0.7838,0.8299) (0.8441,0.8875) (0.9044,0.9438) (0.9647,0.9996) (1.0250,1.0554) (1.0853,1.1112) (1.1456,1.1670) (1.2059,1.2224) (1.2662,1.2772) (1.3265,1.3313) (1.3867,1.3847) (1.4470,1.4373) (1.5073,1.4892) (1.5676,1.5403) (1.6279,1.5906) (1.6882,1.6401) (1.7485,1.6888) (1.8088,1.7366) (1.8691,1.7834) (1.9294,1.8293) (1.9897,1.8742) (2.0500,1.9182) (2.1103,1.9610) (2.1706,2.0028) (2.2308,2.0434) (2.2911,2.0828) (2.3514,2.1209) (2.4117,2.1578) (2.4720,2.1933) (2.5323,2.2273) (2.5926,2.2606) (2.6529,2.2939) (2.7132,2.3273) (2.7735,2.3606) (2.8338,2.3939) (2.8941,2.4272) (2.9544,2.4605) (3.0147,2.4939) (3.0750,2.5272) (3.1352,2.5605) (3.1955,2.5938) (3.2558,2.6271) (3.3161,2.6605) (3.3764,2.6880) (3.4367,2.6880) (3.4970,2.6880) (3.5573,2.6880) (3.6176,2.6880) (3.6779,2.6880) (3.7382,2.6880) (3.7985,2.6880) (3.8588,2.6880) (3.9191,2.6880) (3.9794,2.6880) (4.0396,2.6880) (4.0999,2.6880) (4.1602,2.6880) (4.2205,2.6880) (4.2808,2.6880) (4.3411,2.6880) (4.4014,2.6880) (4.4617,2.6880) (4.5220,2.6880) (4.5823,2.6880) (4.6426,2.6880) (4.7029,2.6880) (4.7632,2.6880) (4.8235,2.6880) (4.8837,2.6880) (4.9440,2.6880) (5.0043,2.6880) (5.0646,2.6880) (5.1249,2.6880) (5.1852,2.6880) (5.2455,2.6880) (5.3058,2.6880) (5.3661,2.6880) (5.4264,2.6880) (5.4867,2.6880) (5.5470,2.6880) (5.6073,2.6880) (5.6676,2.6880) (5.7279,2.6880) (5.7881,2.6880) (5.8484,2.6880) (5.9087,2.6880) (5.9690,2.6880)}

\title[The Miranda--Paolini--Stepanov (2006) Horseshoe Conjecture Is True]{The Miranda--Paolini--Stepanov (2006) Horseshoe Conjecture Is True}
\author{Dave Goel}
\date{\href{https://doi.org/10.5281/zenodo.24907226}{December 6, 2026, 21:23 UTC}\textsuperscript{\normalfont 1} \textperiodcentered{} \href{https://mathpreprints.org/HBXKE.RROLB}{mathpreprints.org/HBXKE.RROLB}}

\begin{document}

\begin{abstract}
We prove the Miranda--Paolini--Stepanov (2006) horseshoe conjecture. For every planar circle and every covering radius strictly smaller than its radius, the unique compact connected set of minimal one-dimensional Hausdorff measure whose closed neighborhood of that radius covers the circle is, up to rotation, the symmetric horseshoe formed by a concentric circular arc and two tangent line segments. This closes the twenty-year open range where the circle's radius is at most $4.98$ times the covering radius, and in the degenerate limit yields an independent elementary proof of the Faber--Mycielski--Pedersen lower bound for connected opaque sets of the unit disk.\footnotemark[2]
\end{abstract}

\maketitle

\vspace{-0.8em}
\begin{center}
\begin{minipage}{0.84\textwidth}
\end{minipage}
\end{center}
\vspace{0.25em}

\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_mps-horseshoe-conjecture/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-06, 21:23 UTC} --- v1.10: \href{https://doi.org/10.5281/zenodo.24907226}{doi:10.5281/zenodo.24907226} (latest \href{https://doi.org/10.5281/zenodo.24907225}{24907225}) $\cdot$ \href{https://hexagonmath.org/2612.00770}{Hexagon 2612.00770}
\item \textbf{2026-12-08, 09:04 UTC} --- v2.01: \href{https://doi.org/10.5281/zenodo.24968899}{doi:10.5281/zenodo.24968899} $\cdot$ \href{https://github.com/david44hello/paper_mps-horseshoe-conjecture/tree/v2.01}{GitHub v2.01}
\item \textbf{2026-12-22, 20:48 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25542763}{doi:10.5281/zenodo.25542763} $\cdot$ \href{https://github.com/david44hello/paper_mps-horseshoe-conjecture/tree/v3}{GitHub v3}
\item \textbf{2026-12-23, 17:40 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25565877}{doi:10.5281/zenodo.25565877} $\cdot$ \href{https://github.com/david44hello/paper_mps-horseshoe-conjecture/tree/v4}{GitHub v4}
\item \textbf{2026-12-26, 17:55 UTC} --- v5: \href{https://doi.org/10.5281/zenodo.25663216}{doi:10.5281/zenodo.25663216} $\cdot$ \href{https://github.com/david44hello/paper_mps-horseshoe-conjecture/tree/v5}{GitHub v5}
\end{itemize}}
\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_mps-horseshoe-conjecture/tree/main/lean}}
\setcounter{footnote}{2}

\begin{figure}[p]
\centering
\resizebox{0.96\textwidth}{!}{%
\begin{tikzpicture}[scale=1.0, >=Latex]
  \begin{scope}[shift={(0, 4.90)}]
    \node[font=\bfseries\normalsize, anchor=west] at (-7.8, 3.92)
      {(a) Status of the conjecture across its domain $R/r \in (1,\infty)$};

    \node[font=\bfseries\small, anchor=east, align=right] at (-5.65, 2.65)
      {BEFORE\\[-1pt]\scriptsize\normalfont(2006--2026)};

    \fill[openfill] (-5.4, 2.05) rectangle (2.2, 3.25);
    \fill[pattern=north east lines, pattern color=gray!38] (-5.4, 2.05) rectangle (2.2, 3.25);
    \draw[openborder, dashed, line width=1.0pt] (-5.4, 2.05) rectangle (2.2, 3.25);
    \node[fill=white, fill opacity=0.92, text opacity=1, inner sep=3.5pt, rounded corners=2pt,
          font=\small, align=center, text=black!85] at (-1.6, 2.65)
      {\textbf{Open} ($1 < R/r \le 4.98$)\\[-1pt]
       \scriptsize Surveys and problem lists \begin{NoHyper}\cite{CT2024,Tep2025,Tep2026}\end{NoHyper}};

    \fill[priorfill] (2.2, 2.05) rectangle (7.6, 3.25);
    \draw[priorborder, line width=0.9pt] (7.6, 3.25) -- (2.2, 3.25) -- (2.2, 2.05) -- (7.6, 2.05);
    \draw[priorborder!75, dashed, line width=0.85pt] (7.6, 2.05) -- (7.6, 3.25);
    \node[font=\scriptsize, align=center, text=black] at (4.9, 2.65)
      {\textbf{Proved (prior)}\\[-1pt]Unique horseshoe ($R/r > 4.98$)\\[-1pt]Cherkashin--Teplitskaya \begin{NoHyper}\cite{CT2018}\end{NoHyper}};

    \draw[-{Latex[length=3.0mm,width=2.4mm]}, newborder, line width=1.6pt]
      (-1.6, 1.92) -- (-1.6, 1.22);
    \node[font=\bfseries\scriptsize, text=newborder, anchor=west] at (-1.38, 1.57)
      {Proved (Theorem~\ref*{thm:main})};

    \node[font=\bfseries\small, anchor=east, align=right, text=newborder] at (-5.65, 0.45)
      {AFTER\\[-1pt]\scriptsize\normalfont(This Paper)};

    \fill[newfill] (-5.4, -0.15) rectangle (2.2, 1.05);
    \draw[newborder, line width=1.4pt] (-5.4, -0.15) rectangle (2.2, 1.05);
    \node[font=\small\bfseries, align=center, text=white] at (-1.6, 0.45)
      {Proved here: unique horseshoe\\[2pt]
       \scriptsize\normalfont $1 < R/r \le 4.98$ (Theorem~\ref*{thm:main})};

    \fill[priorfill] (2.2, -0.15) rectangle (7.6, 1.05);
    \draw[priorborder, line width=0.9pt] (7.6, 1.05) -- (2.2, 1.05) -- (2.2, -0.15) -- (7.6, -0.15);
    \draw[priorborder!75, dashed, line width=0.85pt] (7.6, -0.15) -- (7.6, 1.05);
    \node[font=\scriptsize, align=center, text=black] at (4.9, 0.45)
      {\textbf{Proved (prior)}\\[-1pt]Unique horseshoe ($R/r > 4.98$)\\[-1pt]Also covered by Theorem~\ref*{thm:main}};

    \draw[-{Latex[length=2.4mm]}, black, line width=0.9pt] (-5.4, -0.62) -- (7.88, -0.62);
    \node[font=\small\bfseries, anchor=west] at (7.90, -0.62) {$R/r$};
    \foreach \x/\lbl in {-5.4/{$1$}, -3.49/{$2$}, -1.58/{$3$}, 0.33/{$4$}, 2.2/{$4.98$}, 4.15/{$6$}}{
      \draw[black, line width=0.8pt] (\x, -0.52) -- (\x, -0.72);
      \node[font=\footnotesize, anchor=north] at (\x, -0.76) {\lbl};
    }
    \node[font=\footnotesize, text=black!75, anchor=north] at (6.95, -0.76) {$\cdots \;\to \infty$};

    \draw[-{Latex[length=2.0mm]}, curveblue, line width=0.95pt] (-5.4, -1.62) -- (-5.4, -1.10);
    \node[font=\scriptsize, anchor=west, text=black!85] at (-5.20, -1.55)
      {\textcolor{curveblue}{\textbf{Limit $R/r \to 1^+$ (Corollary~\ref*{cor:opaque}):}} recovers the connected opaque-disk bound $\Haus(\Gamma) \ge \pi + 2$ \begin{NoHyper}\cite{FMP1984}\end{NoHyper}};

    \begin{scope}[shift={(0.0, -2.32)}]
      \fill[priorfill] (-5.25, -0.14) rectangle (-4.70, 0.14);
      \draw[priorborder, line width=0.8pt] (-5.25, -0.14) rectangle (-4.70, 0.14);
      \node[font=\footnotesize, anchor=west] at (-4.58, 0) {Proved (prior)};

      \fill[openfill] (-1.75, -0.14) rectangle (-1.20, 0.14);
      \fill[pattern=north east lines, pattern color=gray!42] (-1.75, -0.14) rectangle (-1.20, 0.14);
      \draw[openborder, dashed, line width=0.8pt] (-1.75, -0.14) rectangle (-1.20, 0.14);
      \node[font=\footnotesize, anchor=west] at (-1.08, 0) {Open (2006--2026)};

      \fill[newfill] (2.25, -0.14) rectangle (2.80, 0.14);
      \draw[newborder, line width=0.95pt] (2.25, -0.14) rectangle (2.80, 0.14);
      \node[font=\footnotesize\bfseries, anchor=west, text=newborder] at (2.92, 0) {Proved here (Theorem~\ref*{thm:main})};
    \end{scope}
  \end{scope}

  \draw[black!22, line width=0.6pt] (-7.8, 2.02) -- (7.8, 2.02);

  \begin{scope}[shift={(0, -2.10)}]
    \node[font=\bfseries\normalsize, anchor=west] at (-7.8, 3.68)
      {(b) Geometric before-and-after inside the open range (shown at $R/r = 2$)};

    \begin{scope}[shift={(-4.35, 0.55)}]
      \node[font=\bfseries\small, text=black!80, anchor=south] at (0, 2.38)
        {BEFORE (2006--2026): $R/r = 2$ (Open)};
      \begin{scope}[scale=2.12]
        \fill[openfill] (0,0) circle (1.0);
        \fill[pattern=north east lines, pattern color=gray!32] (0,0) circle (1.0);
        \draw[black, line width=1.1pt] (0,0) circle (1.0);
        \draw[densely dotted, black!55, line width=0.8pt] (0,0) circle (0.5);
        \draw[black!52, dashed, line width=1.25pt, line cap=round] (60:0.5) arc (60:300:0.5);
        \draw[black!52, dashed, line width=1.25pt, line cap=round] (0.2500, 0.4330) -- (0.5670, 0.2500);
        \draw[black!52, dashed, line width=1.25pt, line cap=round] (0.2500,-0.4330) -- (0.5670,-0.2500);
        \draw[black!62, densely dashed, line width=1.25pt, line cap=round]
          (0.02, 0.0) -- (60:0.5)
          (0.02, 0.0) -- (180:0.5)
          (0.02, 0.0) -- (300:0.5);
        \fill[black!65] (0.02, 0.0) circle (1.5pt);
        \node[fill=white, fill opacity=0.95, text opacity=1, draw=openborder, dashed, line width=0.8pt,
              rounded corners=3pt, inner sep=3.5pt, font=\bfseries\large, text=black!85] at (0.0, 0.0) {\,?\,};
        \node[font=\scriptsize, text=black] at (-0.98, 0.88) {$M$};
      \end{scope}
      \node[font=\scriptsize, text=black!80, anchor=north, align=center] at (0, -2.26)
        {Open since 2006 ($1 < R/r \le 4.98$):\\[-1pt]horseshoe or interior Steiner tree?};
    \end{scope}

    \draw[-{Latex[length=3.6mm,width=2.8mm]}, newborder, line width=2.0pt]
      (-1.55, 0.55) -- (1.55, 0.55);
    \node[font=\bfseries\small, text=newborder, anchor=south, align=center] at (0, 0.72)
      {Proved\\[-1pt]\scriptsize(Theorem~\ref*{thm:main})};
    \node[font=\scriptsize, text=black!75, anchor=north, align=center] at (0, 0.36)
      {Rules out all\\[-1pt]interior branches};

    \begin{scope}[shift={(4.35, 0.55)}]
      \node[font=\bfseries\small, text=newborder, anchor=south] at (0, 2.38)
        {AFTER (This Paper): $R/r = 2$ (Proved)};
      \begin{scope}[scale=2.12]
        \fill[black!7] (0,0) circle (1.0);
        \draw[dashed, newborder!65, line width=0.65pt] (0.5670, 0.2500) circle (0.5000);
        \draw[dashed, newborder!65, line width=0.65pt] (0.5670,-0.2500) circle (0.5000);
        \draw[black, line width=1.1pt] (0,0) circle (1.0);
        \draw[densely dotted, black!55, line width=0.8pt] (0,0) circle (0.5);
        \draw[newfill, line width=2.5pt, line cap=round] (60:0.5) arc (60:300:0.5);
        \draw[newfill, line width=2.5pt, line cap=round] (0.2500, 0.4330) -- (0.5670, 0.2500);
        \draw[newfill, line width=2.5pt, line cap=round] (0.2500,-0.4330) -- (0.5670,-0.2500);
        \fill[newborder] (0.5670, 0.2500) circle (1.5pt);
        \fill[newborder] (0.5670,-0.2500) circle (1.5pt);
        \node[font=\scriptsize, text=black] at (-0.98, 0.88) {$M$};
        \node[font=\scriptsize\bfseries, text=newborder] at (-0.67, -0.18) {$\Sigma_H$};
      \end{scope}
      \node[font=\scriptsize, text=newborder, anchor=north, align=center] at (0, -2.26)
        {Proved here: unique optimal horseshoe $\Sigma_H$\\[-1pt](no interior Steiner branches)};
    \end{scope}
  \end{scope}
\end{tikzpicture}%
}
\caption{Before-and-after overview of the Miranda--Paolini--Stepanov (2006) horseshoe conjecture. \textbf{(a)} Status across the parameter domain $R/r \in (1,\infty)$: Cherkashin and Teplitskaya \cite{CT2018} settled $R/r > 4.98$, leaving $1 < R/r \le 4.98$ open since 2006; Theorem~\ref{thm:main} proves the conjecture across the entire domain $R/r > 1$ uniformly and recovers the connected opaque-disk bound $\Haus(\Gamma) \ge \pi + 2$ in the $R/r \to 1^+$ limit (Corollary~\ref{cor:opaque}). \textbf{(b)} Geometric before-and-after at the representative previously open ratio $R/r = 2$: before this paper, it was unknown whether an interior $120^\circ$ Steiner branch inside $B_{R-r}(0)$ could beat the horseshoe; Theorem~\ref{thm:main} eliminates all interior penetration and establishes the optimal horseshoe $\Sigma_H$ as the unique minimizer up to rotation (see Figure~\ref{fig:horseshoe} for its exact geometry).}
\label{fig:overview}
\end{figure}

\section{Introduction}

For a nonempty compact set $M \subset \R^2$ and a covering radius $r > 0$, consider the maximal distance functional $F_M(\Sigma) := \sup_{y \in M}\dist(y, \Sigma)$ on compact connected sets $\Sigma \subset \R^2$. A compact connected set $\Sigma \subset \R^2$ is a \emph{maximal distance minimizer} (or $r$-minimizer) for $(M, r)$ if it minimizes one-dimensional Hausdorff measure $\Haus(\Sigma)$ subject to the covering constraint
\[
  M \;\subseteq\; \overline{B_r(\Sigma)} \;:=\; \{x \in \R^2 : \dist(x, \Sigma) \le r\},
\]
equivalently $F_M(\Sigma) \le r$. Motivated by optimal urban transportation networks and pipeline layout \cite{BOS2002,BPSS2009}, Paolini and Stepanov \cite{PS2004} and Miranda, Paolini, and Stepanov \cite{MPS2006} established existence of minimizers for every compact $M \subset \R^2$ and $r > 0$ via Blaschke's selection theorem and Go\l\k{a}b's lower semicontinuity theorem, together with equivalence to the dual problem of minimizing $F_M(\Sigma)$ over continua of prescribed length whenever $r$ lies strictly below the circumradius of $M$. Because portions of a minimizer not needed to maintain the covering constraint (non-energetic points \cite{MPS2006}) simply minimize length with fixed endpoints, maximal distance minimizers combine continuous covering geometry with classical Euclidean Steiner minimal trees \cite{GP1968,IT1994,PS2013}.

Despite an extensive structural and regularity theory---including absence of loops \cite{PS2004,MPS2006} and planar $2\pi/3$ tree regularity \cite{GT2025}---explicit global minimizers are known for very few targets \cite{CT2024}. Even for the boundary of a rectangle at sufficiently small $r > 0$, every minimizer is (up to symmetry) an asymmetric $21$-segment Steiner-like tree \cite{CGST2021}. The most fundamental curved test case is the circle $M = \partial B_R(0)$ of radius $R > 0$. When $r \ge R$, the singleton $\{0\}$ covers $M$ with length zero. For $0 < r < R$, tracing the concentric inner circle $\partial B_{R-r}(0)$ covers $M$ with length $2\pi(R-r)$, while opening a mouth and extending two tangent segments outward until their radius-$r$ end-caps meet at the mouth midpoint yields a strictly shorter \emph{horseshoe}. In 2006, Miranda, Paolini, and Stepanov \cite[\S 7, Example~1, Fig.~6]{MPS2006} conjectured that for every $R > r > 0$, every maximal distance minimizer of the circle $\partial B_R(0)$ is such a horseshoe.

Twelve years later, Cherkashin and Teplitskaya \cite[Theorem~2.2]{CT2018} proved the horseshoe conjecture under the sufficient condition $R > 4.98 r$ (specifically $R > \delta_{\mathrm{crit}} r$ with $\delta_{\mathrm{crit}} \approx 4.9798$, and $R > 5r$ for general smooth closed convex curves of minimal curvature radius $R$; they also noted in \cite[Remark~2.23]{CT2018} that their turning-angle Lemma~2.22 extends to $R > 2.9 r$ under an additional no-Steiner-point hypothesis). Local curvature bounds alone cannot reach $R \to r^+$: for a long $R$-stadium (whose boundary has minimal curvature radius $R$), Cherkashin and Teplitskaya \cite[Example~2.5]{CT2018} and \cite[\S 6.2, Fig.~8]{CT2024} constructed periodic $120^\circ$ Steiner-tripod trees that strictly beat every horseshoe whenever $1 < R/r < 1.75$. Thus any proof for the circle below $1.75 r$ must use global circular geometry. For twenty years since 2006, the range $r < R \le \delta_{\mathrm{crit}} r$ (customarily cited as $r < R \le 4.98 r$) remained open, and was reaffirmed as a central open problem in the 2024 survey of Cherkashin and Teplitskaya \cite[\S 6.2, Question~6.5]{CT2024} and in Teplitskaya's open-problem collections \cite[\S 1.1, Question~1.1]{Tep2025} and \cite[\S 3, Question~3.1]{Tep2026}.

\begin{table}[t]
\centering
\caption{Comparison of prior results and the contribution of this paper for maximal distance minimizers of a circle $M = \partial B_R(0)$ and related planar targets.}
\label{tab:landscape}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}p{3.6cm}@{}}
\toprule
\textbf{Target and regime} & \textbf{Best prior result} & \textbf{Status before} & \textbf{This paper} \\
\midrule
Circle $\partial B_R(0)$, $R \le r$ & Singleton $\{0\}$ optimal & Proved (trivial) & Unchanged \\
Circle $\partial B_R(0)$, $R > 4.98 r$ & Unique horseshoe \cite{CT2018} (also smooth convex curves for $R > 5r$) & Proved (local turning-angle analysis) & Circle case covered uniformly by Theorem~\ref{thm:main} \\
\textbf{Circle $\partial B_R(0)$, $r < R \le 4.98 r$} & $R > 2.9 r$ only if no Steiner points \cite[Rem.~2.23]{CT2018} & \textbf{Open since 2006} \cite{MPS2006,CT2024,Tep2025,Tep2026} & \textbf{Unique horseshoe $\Sigma_H(R,r)$ (Theorem~\ref{thm:main})} \\
Limit $R \to r^+$ (opaque disk) & $\Haus(\Gamma) \ge \pi + 2$ with uniqueness \cite{FMP1984} & Proved directly (planar convex-hull geometry) & Sharp lower bound recovered as Corollary~\ref{cor:opaque} \\
Long $R$-stadium, $1 < R/r < 1.75$ & Periodic tripod beats horseshoe \cite{CT2018,CT2024} & Proved non-horseshoe & Non-circular comparison (shows local curvature bounds cannot suffice) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Main results}

In this paper we prove the Miranda--Paolini--Stepanov horseshoe conjecture. We establish both global optimality and uniqueness up to rotation (Figures~\ref{fig:overview}--\ref{fig:horseshoe} and Table~\ref{tab:landscape}).

\begin{theorem}[The Miranda--Paolini--Stepanov horseshoe conjecture]
\label{thm:main}
For every $R > r > 0$, every maximal distance minimizer $\Sigma \subset \R^2$ of the circle $M = \partial B_R(0)$ at distance $r$ is uniquely, up to rotation about the origin, the symmetric optimal horseshoe $\Sigma_H(R, r)$, consisting of the circular arc of $\partial B_{R-r}(0)$ of angular span $2(\pi - \alpha^*)$ together with the two tangent line segments of length $t^*$ at its endpoints, where
\[
  \rho := R - r > 0, \qquad
  \alpha^* := \arccos\!\left(\frac{\rho}{R}\right) \in \left(0, \frac{\pi}{2}\right), \qquad
  t^* := \sqrt{2Rr - r^2} - r = \sqrt{R^2 - \rho^2} - r > 0.
\]
Its exact length is
\[
  L_H(R, r) \;=\; 2(\pi - \alpha^*)\rho + 2\bigl(\sqrt{2Rr - r^2} - r\bigr).
\]
\end{theorem}

\begin{figure}[t]
\centering
\resizebox{0.96\textwidth}{!}{%
\begin{tikzpicture}[scale=1.0, >=Latex]
  \begin{scope}[shift={(-4.35, 0.55)}]
    \node[font=\bfseries\small, text=priorborder, anchor=south] at (0, 2.40)
      {(a) Large radius: $R/r = 6$ (\begin{NoHyper}\cite[Thm.~2.2]{CT2018}\end{NoHyper}; Thm.~\ref*{thm:main})};
    \begin{scope}[scale=2.20]
      \fill[black!8] (0,0) circle (1.0);
      \fill[white] (0,0) circle (0.6667);
      \draw[dashed, priorborder!80, line width=0.65pt] (0.9079, 0.1389) circle (0.1667);
      \draw[dashed, priorborder!80, line width=0.65pt] (0.9079,-0.1389) circle (0.1667);
      \draw[black, line width=1.1pt] (0,0) circle (1.0);
      \draw[densely dotted, black!60, line width=0.8pt] (0,0) circle (0.8333);
      \draw[black!55, line width=0.6pt] (0,0) -- (1.0, 0);
      \draw[black!55, line width=0.6pt] (0,0) -- (0.6944, 0.4606);
      \draw[black!55, line width=0.6pt] (0,0) -- (0.6944,-0.4606);
      \draw[black!45, densely dashed, line width=0.6pt] (0.9079, 0.1389) -- (1.0, 0);
      \draw[black!45, densely dashed, line width=0.6pt] (0.9079,-0.1389) -- (1.0, 0);
      \draw[curveblue, line width=0.8pt] (0.28, 0) arc (0:33.56:0.28);
      \node[font=\scriptsize, text=curveblue] at (0.41, 0.11) {$\alpha^*$};
      \draw[priorborder, line width=2.2pt, line cap=round] (33.56:0.8333) arc (33.56:326.44:0.8333);
      \draw[priorborder, line width=2.2pt, line cap=round] (0.6944, 0.4606) -- (0.9079, 0.1389);
      \draw[priorborder, line width=2.2pt, line cap=round] (0.6944,-0.4606) -- (0.9079,-0.1389);
      \fill[black] (0,0) circle (1.2pt) node[left, font=\scriptsize] {$O$};
      \fill[priorborder] (0.6944, 0.4606) circle (1.4pt);
      \node[font=\scriptsize, text=black] at (0.53, 0.50) {$B$};
      \fill[priorborder] (0.6944,-0.4606) circle (1.4pt);
      \node[font=\scriptsize, text=black] at (0.53,-0.50) {$C$};
      \fill[priorborder] (0.9079, 0.1389) circle (1.4pt);
      \fill[priorborder] (0.9079,-0.1389) circle (1.4pt);
      \fill[black] (1.0, 0) circle (1.4pt) node[right, font=\scriptsize] {$A$};
      \node[font=\scriptsize, text=black] at (-0.98, 0.88) {$M$};
      \node[font=\scriptsize\bfseries, text=priorborder] at (-0.64, -0.22) {$\Sigma_H$};
      \node[font=\scriptsize, text=black!75] at (0.28, 0.34) {$\rho$};
    \end{scope}
    \node[font=\scriptsize, text=black!80, anchor=north] at (0, -2.30)
      {Narrow mouth $\alpha^* \approx 33.6^\circ$, thin annulus $r/R = \tfrac{1}{6}$ ($\rho/R = \tfrac{5}{6}$)};
  \end{scope}

  \begin{scope}[shift={(4.35, 0.55)}]
    \node[font=\bfseries\small, text=newborder, anchor=south] at (0, 2.40)
      {(b) Small radius: $R/r = 2$ (Theorem~\ref*{thm:main})};
    \begin{scope}[scale=2.20]
      \fill[black!8] (0,0) circle (1.0);
      \draw[dashed, newborder!72, line width=0.65pt] (0.5670, 0.2500) circle (0.5000);
      \draw[dashed, newborder!72, line width=0.65pt] (0.5670,-0.2500) circle (0.5000);
      \draw[black, line width=1.1pt] (0,0) circle (1.0);
      \draw[densely dotted, black!60, line width=0.8pt] (0,0) circle (0.5);
      \draw[black!55, line width=0.6pt] (0,0) -- (1.0, 0);
      \draw[black!55, line width=0.6pt] (0,0) -- (0.2500, 0.4330);
      \draw[black!55, line width=0.6pt] (0,0) -- (0.2500,-0.4330);
      \draw[black!45, densely dashed, line width=0.6pt] (0.5670, 0.2500) -- (1.0, 0);
      \draw[black!45, densely dashed, line width=0.6pt] (0.5670,-0.2500) -- (1.0, 0);
      \draw[black!65, line width=0.5pt] (0.205, 0.355) -- (0.283, 0.310) -- (0.328, 0.388);
      \draw[curveblue, line width=0.8pt] (0.145, 0) arc (0:60:0.145);
      \node[fill=white, fill opacity=0.92, text opacity=1, inner sep=0.6pt, font=\scriptsize, text=curveblue] at (0.215, 0.115) {$\alpha^*$};
      \draw[newfill, line width=2.4pt, line cap=round] (60:0.5) arc (60:300:0.5);
      \draw[newfill, line width=2.4pt, line cap=round] (0.2500, 0.4330) -- (0.5670, 0.2500);
      \draw[newfill, line width=2.4pt, line cap=round] (0.2500,-0.4330) -- (0.5670,-0.2500);
      \fill[black] (0,0) circle (1.2pt) node[left, font=\scriptsize] {$O$};
      \fill[newborder] (0.2500, 0.4330) circle (1.4pt);
      \node[font=\scriptsize, text=black] at (0.11, 0.61) {$B$};
      \fill[newborder] (0.2500,-0.4330) circle (1.4pt);
      \node[font=\scriptsize, text=black] at (0.11,-0.61) {$C$};
      \fill[newborder] (0.5670, 0.2500) circle (1.5pt);
      \node[font=\scriptsize, text=black] at (0.68, 0.39) {$E_1$};
      \fill[newborder] (0.5670,-0.2500) circle (1.5pt);
      \node[font=\scriptsize, text=black] at (0.68,-0.40) {$E_2$};
      \fill[black] (1.0, 0) circle (1.4pt) node[right, font=\scriptsize] {$A$};
      \node[font=\scriptsize, text=black] at (-0.98, 0.88) {$M$};
      \node[font=\scriptsize\bfseries, text=newborder] at (-0.67, -0.18) {$\Sigma_H$};
      \node[font=\scriptsize, text=black!75] at (0.00, 0.29) {$\rho$};
      \node[font=\scriptsize\bfseries, text=newborder] at (0.45, 0.44) {$t^*$};
      \node[fill=white, fill opacity=0.88, text opacity=1, inner sep=0.6pt, font=\scriptsize, text=black!75] at (0.83, 0.25) {$r$};
    \end{scope}
    \node[font=\scriptsize, text=black!80, anchor=north] at (0, -2.30)
      {Wide mouth $\alpha^* = 60^\circ$, thick annulus $r/R = \tfrac{1}{2}$ ($\rho/R = \tfrac{1}{2}$)};
  \end{scope}

  \node[font=\footnotesize, text=black!90, align=center] at (0, -2.50)
    {Optimal horseshoe for all $R > r > 0$: \quad
     $\rho = R - r$, \quad $\alpha^* = \arccos(\rho/R)$, \quad
     $t^* = \sqrt{2Rr - r^2} - r$, \quad
     $L_H(R,r) = 2(\pi - \alpha^*)\rho + 2t^*$};
\end{tikzpicture}%
}
\caption{Exact geometry of the optimal horseshoe $\Sigma_H(R,r)$ (scaled to unit outer radius, with gray shading indicating the radius-$r$ covering region of the inner circle $\partial B_{R-r}(0)$ and dashed circles marking the end-caps of radius $r$ at the tangent endpoints $E_1, E_2$) in \textbf{(a)} the large-radius regime ($R/r = 6$, narrow mouth) and \textbf{(b)} the small-radius regime ($R/r = 2$, wide mouth).}
\label{fig:horseshoe}
\end{figure}

Our proof of Theorem~\ref{thm:main} is self-contained, elementary, and computer-free. It uses neither Cherkashin and Teplitskaya's turning-angle bounds \cite{CT2018} nor the regularity theorems of \cite{MPS2006,GT2025}; the only external facts invoked are existence of a minimizer via Blaschke's and Go\l\k{a}b's theorems \cite{MPS2006}, standard properties of finite Euclidean Steiner minimal trees \cite{GP1968,Mel1961}, rectifiability and arcwise connectivity of finite-length planar continua \cite[Lemma~3.12 and Theorem~3.14]{Fal1985}, and classical textbook results (the one-dimensional coarea formula, \v{S}ura-Bura's lemma, and the Jordan Curve Theorem). Every numerical inequality in the proof is established by one-variable calculus with outward-rounded bounds (including the six-subinterval estimate of Table~\ref{tab:six-row}).

Taking the degenerate limit $R \to r^+$ in Theorem~\ref{thm:main} yields, as a short corollary, an independent proof of the sharp lower bound in the classical Faber--Mycielski--Pedersen theorem \cite{FMP1984} for connected opaque sets of the unit disk (where \cite{FMP1984} also characterized uniqueness of the extremal curve; recall that a compact connected set $\Gamma \subset \R^2$ meets every line intersecting $B_1(0)$ if and only if $B_1(0) \subseteq \conv(\Gamma)$).

\begin{corollary}[Connected opaque-disk bound via $R \to r^+$]
\label{cor:opaque}
Every compact connected set $\Gamma \subset \R^2$ satisfying $B_1(0) \subseteq \conv(\Gamma)$ has length
\[
  \Haus(\Gamma) \;\ge\; \pi + 2.
\]
\end{corollary}

\begin{proof}
Assume without loss of generality that $\Haus(\Gamma) < \infty$. Since $\Gamma$ is compact, $\Gamma \subset B_K(0)$ for some $K \ge 1$ and $\conv(\Gamma)$ is compact, so $\overline{B_1(0)} \subseteq \conv(\Gamma)$. For every $\rho > 0$ small enough that $r' := \sqrt{1 + (K^2 - 1)\rho^2} < 1 + \rho$ (namely $0 < \rho < \frac{2}{K^2 - 2}$ if $K > \sqrt{2}$, or any $\rho > 0$ if $K \le \sqrt{2}$), every point $Q \in \partial B_{1+\rho}(0)$ admits a point $p \in \Gamma$ maximizing $\langle \cdot, Q/\|Q\|\rangle$ on $\Gamma$ and hence satisfying $\langle p, Q/\|Q\| \rangle \ge 1$. Therefore
\[
  \|\rho p - Q\|^2 \;=\; (1+\rho)^2 - 2\rho(1+\rho)\langle p, Q/\|Q\|\rangle + \rho^2\|p\|^2
  \;\le\; (1+\rho)^2 - 2\rho(1+\rho) + K^2\rho^2 \;=\; (r')^2.
\]
Thus $\rho\Gamma$ is a compact connected competitor covering $\partial B_{1+\rho}(0)$ at distance $r' < 1 + \rho$. By existence of a minimizer \cite{MPS2006} and Theorem~\ref{thm:main} applied to $(R', r') = (1+\rho, r')$ (with $\rho' := (1+\rho) - r' = \rho(1 - O(\rho)) > 0$), we obtain $\Haus(\rho\Gamma) \ge L_H(1+\rho, r')$. Dividing by $\rho$ and letting $\rho \to 0^+$ (using $\alpha^* = \arccos(\rho'/R') \to \frac{\pi}{2}$ and $\sqrt{2R'r' - (r')^2} - r' = \sqrt{1 + 2\rho + O(\rho^2)} - (1 + O(\rho^2)) = \rho + O(\rho^2)$) gives
\[
  \Haus(\Gamma) \;\ge\; \lim_{\rho \to 0^+} \frac{L_H(1+\rho, r')}{\rho} \;=\; 2\!\left(\pi - \frac{\pi}{2}\right) + 2 \;=\; \pi + 2. \qedhere
\]
\end{proof}

\subsection{Outline of the proof}

By scaling invariance we normalize $r = 1$, $R > 1$, and $\rho := R - 1 > 0$. Sections~\ref{sec:setup}--\ref{sec:closure} present all geometric constructions, structural reductions, figures, and theorem statements in full, while the longer one-variable calculus estimates and multi-case exterior bounds are collected in Appendices~\ref{app:Fmaster}--\ref{app:surplus}:

\begin{enumerate}[leftmargin=2em, itemsep=3pt]
  \item \textbf{Involute calibrations and exterior rigidity (Sections~\ref{sec:setup}--\ref{sec:exterior}).} We show first that every minimizer lies inside $\overline{B_R(0)}$ (Proposition~\ref{prop:outer-disk}) and construct four global unit-norm calibrations $\Phi_\pm, \Psi_\pm$ on the universal exterior cover $\Otilde$ of $\Oext := \R^2 \setminus \Int(B_\rho(0))$ (Lemma~\ref{lem:calibrations}). These yield a short proof of \emph{exterior rigidity} for every $R > 1$ (Theorem~\ref{thm:exterior-rigidity}): any compact connected covering set disjoint from $\Int(B_\rho(0))$ has length at least $L_H(R,1)$, with equality if and only if it is a rotated copy of $\Sigma_H(R,1)$. The conjecture thus reduces to proving that no minimizer intersects $\Int(B_\rho(0))$.
  \item \textbf{Concave-potential lower bound for circle-inscribed Steiner trees (Section~\ref{sec:master-steiner}).} Independently of the exterior problem, we prove a universal lower bound $\Haus(T) > \sum_{i=1}^{k-1} W(\psi_i)$ for every compact connected set $T$ spanning $k \ge 2$ points on $S^1$ with non-largest consecutive gap arcs $2\psi_1, \dots, 2\psi_{k-1}$ and any admissible potential $W$, via a five-subcase non-full splitting lemma (Lemma~\ref{lem:nonfull-split}) and vertex-disjoint Melzak--Ptolemy cherry contraction against a strictly concave barrier $B(\psi)$ (Theorem~\ref{thm:master-engine}). We realize this bound explicitly by the least concave majorant $F_{\mathrm{master}}$ (Theorem~\ref{thm:Fmaster-admissible}, proved in Appendix~\ref{app:Fmaster}) and introduce its capped potentials $\phi_{0.64} := \min(\frac{1}{2} F_{\mathrm{master}}, 0.64)$ and $\Phi_{0.64} := 2\phi_{0.64} = \min(F_{\mathrm{master}}, 1.28)$, together with the middle credit $c_{0.64}(u) := u - \phi_{0.64}(u)$.
  \item \textbf{Elimination of $R$ for end components and middle-component separation (Section~\ref{sec:end-mid} and Appendix~\ref{app:end-mid}).} We reduce multi-attachment end components without loss (Theorem~\ref{thm:end-reduction}), eliminate $R$ in favor of an $R$-independent functional $\Lambda_*(v)$ (Theorem~\ref{thm:R-elim}), and show via a six-subinterval estimate that the end-component deficit is strictly below $0.03890$ (Theorem~\ref{thm:lambda-star-props}; exact zero deficit outside a corner trapezoid $\mathcal{B}(R)$, Theorem~\ref{thm:outside-B}). We then establish single- and multi-attachment separation for middle components against $c_{0.64}$ (Theorems~\ref{thm:single-attach} and~\ref{thm:multi-attach}) and against the loose potential $\Lambda_{\mathrm{loose}}$ (Lemma~\ref{lem:lambda-loose}); the dual-bound and multi-case calculus proofs are collected in Appendix~\ref{app:end-mid}.
  \item \textbf{Reduction to a finite full-component Steiner forest (Section~\ref{sec:forest}).} Assuming for contradiction that a minimizer $\Sigma$ meets $\Int(B_\rho(0))$, we prove closed trapped-pocket exclusion (Lemma~\ref{lem:pockets}), rule out two-component exterior covers (Lemma~\ref{lem:no-two-comp}), and apply the coarea formula, radial pushout, \v{S}ura-Bura's lemma, recursive redundant-component absorption, and finite-partition variational minimization to approximate $\Sigma$ within arbitrary $\varepsilon > 0$ by a finite forest $\widetilde{\Sigma}_\varepsilon$ (Theorem~\ref{thm:forest-reduction}). Its $m \ge 3$ disjoint essential exterior components lie in non-crossing cyclic order (Theorem~\ref{thm:annulus-order}), and its interior decomposes into edge-disjoint full Euclidean Steiner components $T_1, \dots, T_r$ (each either a single chord or a genuine $120^\circ$ full Steiner tree on $k_i \ge 3$ terminals) whose non-omitted boundary gaps admit a planar assignment bijection (Theorem~\ref{thm:forest-bijection}) and the Global Forest Identity~\eqref{eq:global-forest}.
  \item \textbf{Exclusion of chord-only forests, Steiner surplus, and proof of Theorem~\ref{thm:main} (Sections~\ref{sec:chord-only}--\ref{sec:closure}).} A log-derivative coarea estimate directly on $\Sigma$ yields an $\varepsilon$-independent macroscopic chord floor and excludes all chord-only forests (Theorem~\ref{thm:chord-only}). Consequently, $\widetilde{\Sigma}_\varepsilon$ must contain at least one genuine $120^\circ$ full Steiner component $T^*$ on $\kappa \ge 3$ terminals. We prove that every such component beats $\sum_{\ell=1}^{\kappa-1} \Phi_{0.64}(\psi_\ell)$ by strictly more than $0.0780$ (Theorem~\ref{thm:steiner-surplus}, proved in Appendix~\ref{app:surplus}), overpowering the combined end-component deficit $2(0.03890) = 0.07780$ by an $\varepsilon$-independent margin $+0.00020\,\rho$ (Theorem~\ref{thm:completion}). Letting $\varepsilon \to 0^+$ yields a contradiction and completes the proof of Theorem~\ref{thm:main}.
\end{enumerate}

\section{Normalization, outer-disk containment, and involute calibrations}
\label{sec:setup}

By scaling invariance, normalize $r = 1$ and let $R > 1$, $\rho := R - 1 > 0$. Write $M := \partial B_R(0)$, $M_1 := \partial B_\rho(0)$, and $\Oext := \R^2 \setminus \Int(B_\rho(0))$. Define the tangent half-angle $\alpha^*(R) := \arccos(\rho/R) \in (0, \frac{\pi}{2})$, the involute excess
\[
  F(s) \;:=\; \sqrt{s^2 - \rho^2} - \rho\arccos\!\left(\frac{\rho}{s}\right) \;\ge\; 0 \qquad (s \ge \rho),
\]
and the horseshoe gap saving
\[
  G(R) \;:=\; 2\pi\rho - L_H(R, 1) \;=\; 2\bigl(1 - F(R)\bigr) \;=\; 2\bigl(\rho\alpha^*(R) + 1 - \sqrt{R^2 - \rho^2}\bigr) \;>\; 0.
\]
We write $L_H(R) := L_H(R,1) = 2\pi\rho - G(R)$ identically, and note that $t^* = \sqrt{R^2 - \rho^2} - 1 = \sqrt{2R - 1} - 1 > 0$ since $R > 1$.

\begin{proposition}[Outer-disk containment]
\label{prop:outer-disk}
Every maximal distance minimizer $\Sigma \subset \R^2$ of $M = \partial B_R(0)$ at distance $r = 1$ ($R > 1$) satisfies $\Sigma \subseteq \overline{B_R(0)}$ and $\Haus(\Sigma) \le L_H(R) < 2\pi\rho$.
\end{proposition}

\begin{proof}
Let $\Pi_R : \R^2 \to \overline{B_R(0)}$ denote radial nearest-point projection ($\Pi_R(x) = x$ on $\overline{B_R(0)}$, and $\Pi_R(x) = \frac{R}{\|x\|} x$ on $\R^2 \setminus \overline{B_R(0)}$). Because $\overline{B_R(0)}$ is convex and $M \subset \overline{B_R(0)}$, $\Pi_R$ is globally $1$-Lipschitz, preserves compactness and connectedness, and preserves $M$-coverage ($|\Pi_R(x) - Q| \le |x - Q|$ for all $Q \in M$). Moreover, for any radius $S > R$ and any $x, y \in \R^2 \setminus B_S(0)$ with $a := \|x\| \ge S$, $b := \|y\| \ge S$, and angle $\theta$ between $x$ and $y$,
\[
  |\Pi_R(x) - \Pi_R(y)|^2 \;=\; 2R^2(1 - \cos\theta)
  \;\le\; \frac{R^2}{S^2}\Bigl((a - b)^2 + 2ab(1 - \cos\theta)\Bigr)
  \;=\; \frac{R^2}{S^2}|x - y|^2,
\]
so $\Pi_R$ is globally $\frac{R}{S}$-Lipschitz on $\R^2 \setminus B_S(0)$.

Suppose for contradiction that a minimizer $\Sigma$ contains a point $p_0 \in \Sigma$ with $R_0 := \|p_0\| > R$. Note that $0 < \Haus(\Sigma) \le L_H(R) < \infty$, since no single point covers $\partial B_R(0)$ for $R > 1$ and $\Sigma$ competes with $\Sigma_H(R,1)$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Case 1 ($\Sigma \cap \overline{B_R(0)} = \emptyset$).} By compactness, $S := \min_{x \in \Sigma} \|x\| > R$, so $\Haus(\Pi_R(\Sigma)) \le \frac{R}{S}\Haus(\Sigma) < \Haus(\Sigma)$, contradicting minimality of $\Sigma$.
  \item \emph{Case 2 ($\Sigma \cap \overline{B_R(0)} \neq \emptyset$).} Set $R_1 := \frac{R + R_0}{2} \in (R, R_0)$ and $U := \Sigma \cap (\R^2 \setminus \overline{B_{R_1}(0)})$. The $1$-Lipschitz map $f(x) := \max(\|x\|, R_1)$ sends the connected set $\Sigma$ onto an interval containing $[R_1, R_0]$ and equals $R_1$ on $\Sigma \setminus U$, so $f(U) \supseteq (R_1, R_0]$ and hence $\Haus(U) \ge \Haus(f(U)) \ge R_0 - R_1 > 0$. Since $\Pi_R$ is $\frac{R}{R_1}$-Lipschitz on $U \subset \R^2 \setminus B_{R_1}(0)$ and $1$-Lipschitz on $\Sigma \setminus U$,
  \begin{align*}
    \Haus\bigl(\Pi_R(\Sigma)\bigr)
    &\;\le\; \Haus\bigl(\Pi_R(U)\bigr) + \Haus\bigl(\Pi_R(\Sigma \setminus U)\bigr)
    \;\le\; \frac{R}{R_1}\Haus(U) + \Haus(\Sigma \setminus U) \\
    &\;=\; \Haus(\Sigma) - \Bigl(1 - \frac{R}{R_1}\Bigr)\Haus(U) \;<\; \Haus(\Sigma),
  \end{align*}
  contradicting minimality of $\Sigma$.
\end{itemize}
Therefore $\Sigma \subseteq \overline{B_R(0)}$. Comparing against the optimal horseshoe $\Sigma_H(R, 1)$ gives $\Haus(\Sigma) \le L_H(R) = 2\pi\rho - G(R) < 2\pi\rho$.
\end{proof}

Let $\Otilde := [\rho, \infty) \times \R$ denote the universal cover of $\Oext$ in polar coordinates $(s, \phi)$, equipped with its intrinsic path metric $d_{\Otilde}$ (under which the covering projection $\pi(s, \phi) = (s\cos\phi, s\sin\phi)$ is locally isometric and globally $1$-Lipschitz). On $\Otilde$, define the four $C^1$-smooth \emph{global involute calibrations} (globally $1$-Lipschitz potentials whose level curves are circle involutes, yielding direct path-length lower bounds; Figure~\ref{fig:cal-forest}(a) in Section~\ref{sec:forest}):
\[
  \Phi_+(s, \phi) := F(s) + \rho\phi, \qquad
  \Phi_-(s, \phi) := F(s) - \rho\phi, \qquad
  \Psi_-(s, \phi) := \rho\phi - F(s), \qquad
  \Psi_+(s, \phi) := -\rho\phi - F(s).
\]
Since $F'(s) = \frac{\sqrt{s^2 - \rho^2}}{s}$ and the metric is $ds^2 + s^2 d\phi^2$, we have $\|\nabla \Phi_\pm\|^2 = \|\nabla \Psi_\pm\|^2 = \frac{s^2 - \rho^2}{s^2} + \frac{\rho^2}{s^2} \equiv 1$ on $\Int(\Otilde)$, so $\Phi_\pm$ and $\Psi_\pm$ are globally $1$-Lipschitz with respect to $d_{\Otilde}$. For each $\theta \in \R$, denote by $D_\theta^\rho(R) := \overline{B_1(R e^{i\theta})}$ (lifted at angle $\theta$ in $\Otilde$) the unrescaled unit covering disk centered at $(R, \theta)$.

When working in dimensionless coordinates rescaled by $1/\rho$, we write $\OtildeOne := [1, \infty) \times \R$, $\alpha := \alpha^*(R) \in (0, \frac{\pi}{2})$, $R_1 := R/\rho = \sec\alpha$, $r_1 := 1/\rho = \sec\alpha - 1$, $\gamma(s) := \arccos(1/s) \in [0, \frac{\pi}{2})$, $F_1(s) := \sqrt{s^2 - 1} - \arccos(1/s) = \tan\gamma(s) - \gamma(s)$, the rescaled calibrations $\Psi_-^{(1)}(s,\phi) := \phi - F_1(s)$ and $\Psi_+^{(1)}(s,\phi) := -\phi - F_1(s)$ (with $\Phi_\pm^{(1)}(s,\phi) := F_1(s) \pm \phi$), and (writing $G_1(\alpha)$ interchangeably with $G_1(R)$ under $\alpha = \alpha^*(R)$)
\[
  \frac{1}{2} G_1(R) \;:=\; \frac{G(R)}{2\rho} \;=\; r_1 - F_1(R_1) \;=\; \alpha - 1 + \sec\alpha - \tan\alpha \;=\; \alpha - 1 + \tan\!\left(\frac{\pi}{4} - \frac{\alpha}{2}\right),
\]
which satisfies
\begin{equation}
\label{eq:G1-deriv}
  \frac{d}{d\alpha}\!\left(\frac{1}{2} G_1(\alpha)\right) \;=\; 1 - \sec\alpha(\sec\alpha - \tan\alpha) \;=\; \frac{\sin\alpha}{1 + \sin\alpha} \;\in\; \left(0, \frac{1}{2}\right).
\end{equation}
In $\OtildeOne$, the rescaled covering disk $D_\theta(R) := \frac{1}{\rho} D_\theta^\rho(R) = \overline{B_{r_1}(R_1 e^{i\theta})}$ (lifted at angle $\theta$) is externally tangent to $S^1 = \partial B_1(0)$ at $e^{i\theta}$ and contained in the tangent supporting half-plane $H_\theta := \{X \in \R^2 : \langle X, e^{i\theta}\rangle \ge 1\}$ (lifted as $\widetilde{H}_\theta \subset \OtildeOne$ on $\{|\phi - \theta| < \frac{\pi}{2}\}$).

\begin{lemma}[Universal calibration bound on disks and half-planes]
\label{lem:calibrations}
Let $X = (s, \phi) \in \OtildeOne$ and $R > 1$.
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item For every $u \ge 0$,
  \begin{equation}
  \label{eq:cal-disk}
    d_{\OtildeOne}\bigl(X, D_{-u}(R)\bigr) \;\ge\; u + \phi - F_1(s) - \frac{1}{2} G_1(R).
  \end{equation}
  Moreover, $\Psi_-^{(1)}(s, \phi) = \phi - F_1(s)$ satisfies $\Psi_-^{(1)}(Q) \le -u + \frac{1}{2} G_1(R)$ for all $Q \in D_{-u}(R)$, with equality if and only if $Q = Q_{-u}^* := e^{i(-u + \alpha)} + t_1^* e^{i(-u + \alpha - \pi/2)} \in \partial D_{-u}(R)$, where $t_1^* := \tan\alpha - r_1 = \alpha - \frac{1}{2} G_1(R) > 0$. Equality in~\eqref{eq:cal-disk} holds whenever $X$ lies on the calibrated tangent segment $\{e^{i(-u + \alpha)} + t\, e^{i(-u + \alpha - \pi/2)} : t \in [0, t_1^*]\}$ or on the circular arc $\{(1, \phi) : \phi \ge -u + \alpha\}$. Symmetrically, on $D_b(R)$, $\Psi_+^{(1)}(s, \phi) = -\phi - F_1(s)$ satisfies $\Psi_+^{(1)}(Q) \le -b + \frac{1}{2} G_1(R)$ with equality if and only if $Q = Q_b^* := e^{i(b - \alpha)} + t_1^* e^{i(b - \alpha + \pi/2)}$.
  \item For $u \ge 0$ with $\delta := u + \phi \ge 0$,
  \begin{equation}
  \label{eq:exact-disk-dist}
    d_{\OtildeOne}\bigl(X, D_{-u}(R)\bigr) \;=\; \begin{cases}
    u + \phi + F_1(s) - \dfrac{1}{2} G_1(R), & \delta \ge \alpha + \gamma(s) \quad \text{(wrapping)}, \\[8pt]
    \Bigl(\sqrt{s^2 + R_1^2 - 2 s R_1 \cos\delta} - r_1\Bigr)_+, & 0 \le \delta \le \alpha + \gamma(s) \quad \text{(non-wrapping)}.
    \end{cases}
  \end{equation}
  \item For every $v \ge 0$,
  \begin{equation}
  \label{eq:cal-halfplane}
    d_{\OtildeOne}\bigl(X, \widetilde{H}_{+v}\bigr) \;\ge\; v - \phi - F_1(s) + 1 - \frac{\pi}{2}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On $\Int(\OtildeOne) = (1, \infty) \times \R$, $\Psi_-^{(1)}(s, \phi) = \phi - F_1(s)$ is $C^\infty$ with unit gradient $\nabla\Psi_-^{(1)}(s, \phi) = -\sin\gamma(s)\,\hat e_r + \cos\gamma(s)\,\hat e_\phi = e^{i(\phi + \frac{\pi}{2} + \gamma(s))}$, so $\Psi_-^{(1)}$ is globally $1$-Lipschitz on $\OtildeOne$. The disk $D_{-u}(R) = \overline{B_{r_1}(C)}$ ($C = (\sec\alpha, -u)$) is convex and lies in $\OtildeOne$, meeting $\{s = 1\}$ only at $e^{-iu}$; hence for every $Q \in D_{-u}(R) \setminus \{C\}$, $[C, Q) \subset \Int(\OtildeOne)$. Setting $e := \frac{Q - C}{|Q - C|}$, the fundamental theorem of calculus gives
\[
  \Psi_-^{(1)}(Q) - \Psi_-^{(1)}(C) \;=\; \int_0^{|Q - C|} \bigl\langle \nabla\Psi_-^{(1)}(C + \tau e),\, e\bigr\rangle\,d\tau \;\le\; |Q - C| \;\le\; r_1,
\]
whence $\Psi_-^{(1)}(Q) \le \Psi_-^{(1)}(C) + r_1 = -u - F_1(R_1) + r_1 = -u + \frac{1}{2} G_1(R)$. Equality forces $|Q - C| = r_1$ and $\nabla\Psi_-^{(1)}(C + \tau e) = e$ on $[0, r_1)$; evaluating at $\tau = 0$ uniquely pins $e = \nabla\Psi_-^{(1)}(C) = e^{i(-u + \alpha + \pi/2)}$, i.e., $Q = C + r_1 e^{i(-u + \alpha + \pi/2)} = Q_{-u}^*$. Indeed, along the tangent segment $\sigma(t) := e^{i(-u + \alpha)} + t\, e^{i(-u + \alpha - \pi/2)}$ ($t \in [0, \tan\alpha]$, moving from $e^{i(-u+\alpha)}$ toward $C$), we have $s(t) = \sqrt{1 + t^2}$, $\gamma(s(t)) = \arctan t$, $\phi(t) = -u + \alpha - \arctan t$, and $\Psi_-^{(1)}(\sigma(t)) = -u + \alpha - t$, so $\Psi_-^{(1)}(Q_{-u}^*) = -u + \alpha - t_1^* = -u + \frac{1}{2} G_1(R)$. By $1$-Lipschitzness of $\Psi_-^{(1)}$, $d_{\OtildeOne}(X, Q) \ge \Psi_-^{(1)}(X) - \Psi_-^{(1)}(Q)$ yields~\eqref{eq:cal-disk}, with equality for $X = \sigma(t)$ ($t \in [0, t_1^*]$) and $X = (1, \phi)$ ($\phi \ge -u + \alpha$).

(2) The counterclockwise tangent from $C = R_1 e^{-iu}$ to $S^1$ meets $S^1$ at $-u + \alpha$, while the clockwise tangent from $X = (s, \phi)$ meets $S^1$ at $\phi - \gamma(s)$. When $\delta \ge \alpha + \gamma(s)$, the shortest path in $\OtildeOne$ from $X$ to $C$ consists of the tangent segment $\tan\gamma(s)$, circular arc $\delta - \alpha - \gamma(s)$, and tangent segment $\tan\alpha$; subtracting $r_1$ gives $u + \phi + F_1(s) - \frac{1}{2} G_1(R)$. When $0 \le \delta \le \alpha + \gamma(s)$, the straight segment $[X, C]$ lies inside $\OtildeOne$, giving $(\|X - C\| - r_1)_+$.

(3) On $\widetilde{H}_{+v}$, $\nabla\Psi_+^{(1)} = -\sin\gamma\,\hat e_r - \cos\gamma\,\hat e_\phi = -e^{i(\phi + \pi/2 - \gamma)}$, so $\langle \nabla\Psi_+^{(1)}, e^{iv}\rangle = \sin(\phi - v - \gamma)$. Every $Q = (s, \phi) \in \widetilde{H}_{+v}$ satisfies $s\cos(\phi - v) \ge 1 = s\cos\gamma$, hence $|\phi - v| \le \gamma$, so $\phi - v - \gamma \in [-2\gamma, 0] \subset (-\pi, 0]$ and $\sin(\phi - v - \gamma) \le 0$. Thus $\Psi_+^{(1)}$ is non-increasing along $e^{iv}$, attaining its supremum over $\widetilde{H}_{+v}$ on $\partial \widetilde{H}_{+v}$. Parameterizing $\partial\widetilde{H}_{+v}$ by $Q(t) = e^{iv} + t e^{i(v - \pi/2)}$ ($t \in \R$) gives $\Psi_+^{(1)}(Q(t)) = -v + 2\arctan t - t$ for $t \ge 0$ (uniquely maximized at $t = 1$ with value $-v + \frac{\pi}{2} - 1$) and $\Psi_+^{(1)}(Q(t)) = -v - |t| \le -v$ for $t < 0$. By $1$-Lipschitzness of $\Psi_+^{(1)}$, $d_{\OtildeOne}(X, Q) \ge \Psi_+^{(1)}(X) - \Psi_+^{(1)}(Q)$ yields~\eqref{eq:cal-halfplane}.
\end{proof}

\section{Exterior rigidity for all \texorpdfstring{$R > 1$}{R > 1}}
\label{sec:exterior}

The global involute calibrations of Lemma~\ref{lem:calibrations} immediately establish rigidity and uniqueness for all exterior competitors at every radius $R > 1$.

\begin{theorem}[Exterior rigidity for all $R > 1$]
\label{thm:exterior-rigidity}
Let $R > 1$ ($\rho = R - 1 > 0$) and let $\Sigma \subset \Oext = \R^2 \setminus \Int(B_\rho(0))$ be any compact connected set with $\Haus(\Sigma) < \infty$ covering $M = \partial B_R(0)$ at distance $1$. Then
\[
  \Haus(\Sigma) \;\ge\; L_H(R, 1) \;=\; 2\bigl(\pi - \alpha^*(R)\bigr)\rho + 2\bigl(\sqrt{2R - 1} - 1\bigr),
\]
with equality if and only if $\Sigma$ is a rotated copy of the unique optimal horseshoe $\Sigma_H(R, 1)$.
\end{theorem}

\begin{proof}
Set $\Sigma' := \Pi_R(\Sigma) \subset \overline{B_R(0)} \setminus \Int(B_\rho(0))$. By the proof of Proposition~\ref{prop:outer-disk}, $\Sigma'$ is compact, connected, covers $M$, and satisfies $\Haus(\Sigma') \le \Haus(\Sigma)$, with strict inequality $\Haus(\Sigma') < \Haus(\Sigma)$ whenever $\Sigma \not\subseteq \overline{B_R(0)}$.

If the radial projection $\Pi_{M_1}(\Sigma') = \{\frac{\rho}{\|x\|} x : x \in \Sigma'\}$ equals all of $M_1$, then since $\Pi_{M_1}$ is $1$-Lipschitz on $\Oext$, we obtain $\Haus(\Sigma) \ge \Haus(\Sigma') \ge \Haus(M_1) = 2\pi\rho > L_H(R)$ strictly (as $G(R) > 0$ by~\eqref{eq:G1-deriv}).

Assume therefore that $\Pi_{M_1}(\Sigma') \subsetneq M_1$. Rotate coordinates so that $\Sigma'$ is disjoint from the closed positive ray $\{\phi = 0,\, s \ge \rho\}$. The inverse branch $\iota : \Oext \setminus \{\phi = 0\} \to [\rho, \infty) \times (0, 2\pi) \subset \Otilde$ is a local isometry (preserving $\Haus$ and all curve lengths), lifting $\Sigma'$ to a compact connected continuum $\widetilde{\Sigma}' \subset [\rho, R] \times (0, 2\pi)$ with $\Haus(\widetilde{\Sigma}') = \Haus(\Sigma') < \infty$. Because every $X = (s, \phi) \in \widetilde{\Sigma}'$ satisfies $\rho \le s \le R$, we have $|X - R e^{i\phi}| = R - s \le 1$, so $J(X) := \{\theta \in (-\alpha^*(R), 2\pi + \alpha^*(R)) : X \in D_\theta^\rho(R)\}$ is a nonempty closed interval containing $\phi$ of half-width at most $\alpha^*(R) < \frac{\pi}{2}$. By compactness and connectedness of $\widetilde{\Sigma}'$, $\bigcup_{X \in \widetilde{\Sigma}'} J(X)$ is a single closed interval $[a, b] \subset (-\alpha^*(R), 2\pi + \alpha^*(R))$. Since $\Sigma'$ covers $M$, the projection of $[a, b]$ modulo $2\pi$ is all of $\R/2\pi\Z$, forcing $b' := b - a \ge 2\pi$.

Rotating coordinates by $-a$, we obtain points $P_+ \in \widetilde{\Sigma}' \cap D_0^\rho(R)$ and $P_- \in \widetilde{\Sigma}' \cap D_{b'}^\rho(R)$ with $b' \ge 2\pi$. Since $\widetilde{\Sigma}'$ is a compact connected metric space of finite $\Haus$-measure, it is arcwise connected \cite[Lemma~3.12 and Theorem~3.14]{Fal1985}, so there exists an injective rectifiable arc $\gamma \subset \widetilde{\Sigma}'$ joining $P_+$ to $P_-$. Let $\sigma$ be a shortest path in $\Otilde$ from $P_+$ to $P_-$. Any shortest path staying strictly inside the locally Euclidean open region $\{s > \rho\}$ is a straight Euclidean line segment, which changes polar angle by strictly less than $\pi$; since $\phi(P_-) - \phi(P_+) \ge (b' - \alpha^*(R)) - \alpha^*(R) \ge 2\pi - 2\alpha^*(R) > \pi$ (as $\alpha^*(R) < \frac{\pi}{2}$), $\sigma$ must touch $\{s = \rho\}$ at some point $Z = (\rho, \phi_Z)$ (where $F(\rho) = 0$). Splitting $\sigma$ at $Z$ and applying Lemma~\ref{lem:calibrations}(1) (rescaled by $\rho$) yields
\begin{align*}
  \Haus(\Sigma) \;\ge\; \Haus(\Sigma') \;=\; \Haus(\widetilde{\Sigma}') \;\ge\; \Haus(\gamma)
  &\;\ge\; d_{\Otilde}(Z, P_+) + d_{\Otilde}(Z, P_-) \\
  &\;\ge\; \bigl(\Psi_-(Z) - \Psi_-(P_+)\bigr) + \bigl(\Psi_+(Z) - \Psi_+(P_-)\bigr) \\
  &\;\ge\; \Bigl(\rho\phi_Z - \frac{1}{2} G(R)\Bigr) + \Bigl(\rho(b' - \phi_Z) - \frac{1}{2} G(R)\Bigr) \\
  &\;=\; b'\rho - G(R) \;\ge\; 2\pi\rho - G(R) \;=\; L_H(R).
\end{align*}

To characterize equality, suppose $\Haus(\Sigma) = L_H(R)$. Then every inequality above must be an equality:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item $\Haus(\Sigma) = \Haus(\Sigma')$ forces $\Sigma = \Sigma' \subseteq \overline{B_R(0)}$ (by the proof of Proposition~\ref{prop:outer-disk}), and $\Pi_{M_1}(\Sigma) \subsetneq M_1$.
  \item $b' = 2\pi$, $\Psi_-(P_+) = \frac{1}{2} G(R)$, and $\Psi_+(P_-) = -2\pi\rho + \frac{1}{2} G(R)$. By the unique maximizer characterization of Lemma~\ref{lem:calibrations}(1) (rescaled by $\rho$), this uniquely pins $P_+ = \rho Q_0^* \in \partial D_0^\rho(R)$ and $P_- = \rho Q_{2\pi}^* \in \partial D_{2\pi}^\rho(R)$.
  \item $\Haus(\gamma) = d_{\Otilde}(\rho Q_0^*, \rho Q_{2\pi}^*)$ forces the injective arc $\gamma$ to equal the unique shortest path in $\Otilde$ joining $\rho Q_0^*$ to $\rho Q_{2\pi}^*$, namely the lifted horseshoe $\widetilde{\Sigma}_H(R, 1)$.
  \item Finally, $\Sigma' = \pi(\gamma)$: if there existed any $w \in \Sigma' \setminus \pi(\gamma)$, setting $\eta := \dist_{\R^2}(w, \pi(\gamma)) > 0$, the Euclidean $1$-Lipschitz map $x \mapsto \dist_{\R^2}(x, \pi(\gamma))$ maps the connected set $\Sigma'$ onto an interval containing $[0, \eta]$ and vanishes on $\pi(\gamma)$, giving $\Haus(\Sigma' \setminus \pi(\gamma)) \ge \eta > 0$, contradicting $\Haus(\Sigma') = \Haus(\pi(\gamma)) = L_H(R)$.
\end{enumerate}
Hence $\Sigma = \Sigma_H(R, 1)$ up to rotation.
\end{proof}

By Theorem~\ref{thm:exterior-rigidity}, proving Theorem~\ref{thm:main} for all $R > 1$ is equivalent to proving that \emph{no maximal distance minimizer $\Sigma$ of $M = \partial B_R(0)$ intersects $\Int(B_\rho(0))$}.

\section{A concave-potential lower bound for circle-inscribed Steiner trees}
\label{sec:master-steiner}

In this self-contained section we work on the unit circle $S^1 = \partial B_1(0)$. For any finite set $S \subset S^1$, we denote by $\SMT(S)$ a Euclidean Steiner minimal tree spanning $S$ (necessarily contained in $\conv(S) \subset \overline{B_1(0)}$; see \cite{GP1968,IT1994}). For any continuous increasing potential $W : [0, \frac{\pi}{2}] \to \R_{\ge 0}$ with $W(0) = 0$, state the four \emph{admissibility conditions}:
\begin{enumerate}[label=(A\arabic*), leftmargin=2.8em]
  \item \emph{Slope floor:} $W(y) - W(x) \ge y - x$ for all $0 \le x \le y \le \frac{\pi}{2}$.
  \item \emph{Chord base:} $W(\psi) < 2\sin\psi$ strictly for all $\psi \in (0, \frac{\pi}{2}]$.
  \item \emph{Concave Melzak barrier on $(0, \frac{\pi}{3}]$:} $W(\psi) < B(\psi)$ strictly for all $\psi \in (0, \frac{\pi}{3}]$, where $\rho_{\triangle}(\psi) := \cos\psi + \sqrt{3}\sin\psi = 2\sin(\psi + \frac{\pi}{6})$ and
  \[
    B(\psi) \;:=\; \sqrt{\rho_{\triangle}(\psi)^2 - \frac{1}{4}} - \frac{\sqrt{3}}{2} + \frac{\psi}{2} - \frac{\pi}{12} + \frac{1}{2}\arcsin\!\left(\frac{1}{2 \rho_{\triangle}(\psi)}\right).
  \]
  \item \emph{Large-cherry ceiling on $[\frac{\pi}{3}, \frac{\pi}{2}]$:} $W(\psi) - \psi < B(\frac{\pi}{3}) - \frac{\pi}{3}$ ($B(\frac{\pi}{3}) - \frac{\pi}{3} > 0.41140$) for all $\psi \in [\frac{\pi}{3}, \frac{\pi}{2}]$.
\end{enumerate}

\begin{lemma}[Non-full splitting]
\label{lem:nonfull-split}
Let $W : [0, \frac{\pi}{2}] \to \R_{\ge 0}$ be any non-decreasing function, and for any finite set $S \subset S^1$ ($|S| \ge 2$) define $\mathcal{W}(S) := \sum_{\ell \neq \ell_{\max}} W(\psi_\ell)$, omitting one largest gap of $S$ (so every evaluated half-gap lies in $(0, \frac{\pi}{2}]$). Suppose a Euclidean Steiner minimal tree $T \subset \overline{B_1(0)}$ on $S$ ($|S| = k \ge 3$) decomposes as an edge-disjoint union $T = T_1 \cup T_2$ sharing only a single cut-terminal $a_p \in S$, with terminal sets $S_1, S_2 \subset S^1$ ($2 \le |S_1|, |S_2| < k$). Then
\[
  \mathcal{W}(S_1) + \mathcal{W}(S_2) \;\ge\; \mathcal{W}(S),
  \qquad\text{and hence}\qquad
  \Haus(T) - \mathcal{W}(S) \;\ge\; \bigl(\Haus(T_1) - \mathcal{W}(S_1)\bigr) + \bigl(\Haus(T_2) - \mathcal{W}(S_2)\bigr).
\]
\end{lemma}

\begin{proof}
Since $T$ is a Steiner minimal tree on the strictly convex circle $S^1$, all edges at $a_p$ enter an open half-plane at pairwise angles $\ge 120^\circ$, so $\deg_T(a_p) = 2$; hence $\deg_{T_2}(a_p) = 1$, making $T_2 \setminus \{a_p\}$ connected and therefore contained in a single component of $\overline{B_1(0)} \setminus T_1$, which forces all terminals of $S_2 \setminus \{a_p\}$ strictly inside a single gap $I^* = 2\phi_s$ of $S_1$ (with endpoints $a_p, a_q \in S_1$). Let $b^*$ be the terminal of $S_2$ inside $I^*$ closest along $I^*$ to $a_q$, and let $I_a = 2\psi_a \subset I^*$ be the original gap of $S$ between $b^*$ and $a_q$. In $S_2$, all gaps of $S_1$ outside $I^*$ merge with $I_a$ into a single gap $I_{\mathrm{merged}} = 2\Phi_{\mathrm{merged}}$, while every other original gap of $S$ inside $I^*$ stays unmodified in $S_2$. Let $I_k = 2\psi_k$ be the omitted largest gap of $S$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Case 1 ($I_k \subseteq I^*$).} Here $I^* \supseteq I_k$ is a largest gap of $S_1$, so $\mathcal{W}(S_1)$ omits $I^*$ and sums $W$ over all original gaps outside $I^*$.
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{Subcase 1a ($I_k = I_a$):} $I_{\mathrm{merged}} > I_a = I_k$ is largest in $S_2$, so $\mathcal{W}(S_2)$ sums over all original gaps inside $I^*$ except $I_k$, giving $\mathcal{W}(S_1) + \mathcal{W}(S_2) = \mathcal{W}(S)$.
    \item \emph{Subcase 1b ($I_k \neq I_a$ and $I_{\mathrm{merged}} \ge I_k$):} $I_{\mathrm{merged}}$ is largest in $S_2$ (forcing $\psi_k \le \frac{\pi}{2}$ since $I_k + I_{\mathrm{merged}} \le 2\pi$), so $\mathcal{W}(S_2)$ sums over all original gaps inside $I^*$ except $I_a$, including $W(\psi_k) \ge W(\psi_a)$.
    \item \emph{Subcase 1c ($I_k \neq I_a$ and $I_{\mathrm{merged}} < I_k$):} $I_k$ is largest in $S_2$ (forcing $\Phi_{\mathrm{merged}} < \frac{\pi}{2}$), so $\mathcal{W}(S_2)$ omits $I_k$ and includes $W(\Phi_{\mathrm{merged}}) \ge W(\psi_a)$.
  \end{itemize}
  \item \emph{Case 2 ($I_k$ lies outside $I^*$).} Since $I_{\mathrm{merged}}$ strictly contains $I_k$, $I_{\mathrm{merged}}$ is largest in $S_2$, so $\mathcal{W}(S_2)$ sums over all original gaps inside $I^*$ except $I_a$. Meanwhile, the gaps of $S_1$ are $I^*$ together with all original gaps outside $I^*$ (the largest of which is $I_k$):
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{Subcase 2a ($I_k \ge I^*$):} $I_k$ is largest in $S_1$ (forcing $\phi_s \le \frac{\pi}{2}$), so $\mathcal{W}(S_1)$ omits $I_k$ and includes $W(\phi_s) \ge W(\psi_a)$.
    \item \emph{Subcase 2b ($I^* > I_k$):} $I^*$ is largest in $S_1$ (forcing $\psi_k < \frac{\pi}{2}$ since $I_k + I^* \le 2\pi$), so $\mathcal{W}(S_1)$ omits $I^*$ and sums over all original gaps outside $I^*$, including $W(\psi_k) \ge W(\psi_a)$.
  \end{itemize}
\end{itemize}
In all five subcases, $\mathcal{W}(S_1) + \mathcal{W}(S_2) \ge \mathcal{W}(S)$ and every argument of $W$ lies in $(0, \frac{\pi}{2}]$.
\end{proof}

\begin{theorem}[Concave-potential lower bound for circle-inscribed Steiner trees]
\label{thm:master-engine}
For every function $W : [0, \frac{\pi}{2}] \to \R_{\ge 0}$ satisfying (A1)--(A4), every $k \ge 2$, every set $S = \{a_1, \dots, a_k\} \subset S^1$ of $k$ distinct points with consecutive gap arcs $I_1 = 2\psi_1, \dots, I_k = 2\psi_k$ ($\sum \psi_i = \pi$, $\psi_k = \max_i \psi_i$), and every compact connected set $T \subset \R^2$ spanning $S$,
\[
  \Haus(T) \;>\; \mathcal{W}(S) \;:=\; \sum_{i=1}^{k-1} W(\psi_i).
\]
\end{theorem}

\begin{proof}
Replace $T$ by a Euclidean Steiner minimal tree spanning $S$ ($T \subset \conv(S) \subset \overline{B_1(0)}$) and induct strongly on $k \ge 2$. Base $k = 2$: $\psi_1 \in (0, \frac{\pi}{2}]$ and $\Haus(T) = 2\sin\psi_1 > W(\psi_1)$ by~(A2).

\emph{Step 1 (Non-full reduction).} If $T$ is not a single full Steiner component, some terminal $a_p \in S$ has degree $\ge 2$ in $T$, decomposing $T = T_1 \cup T_2$ into edge-disjoint subtrees sharing only $a_p$ with $2 \le |S_1|, |S_2| < k$. Lemma~\ref{lem:nonfull-split} and the induction hypothesis give $\Haus(T) - \mathcal{W}(S) \ge (\Haus(T_1) - \mathcal{W}(S_1)) + (\Haus(T_2) - \mathcal{W}(S_2)) > 0$.

\emph{Step 2 (Vertex-disjoint cherries and exact concave barrier $B(\psi)$).} Assume $T$ is a single full Steiner component on $k \ge 3$ terminals (every terminal has degree $1$; every Steiner vertex lies in $B_1(0)$ with degree $3$ and $120^\circ$ angles). A \emph{cherry} is a Steiner vertex $s$ adjacent to two consecutive terminals $(a_i, a_{i+1})$ spanning gap $I_i = 2\psi_i$. For $k = 3$, choose $i \in \{1, 2\}$ with $\psi_i = \min(\psi_1, \psi_2) \le \frac{\pi}{3}$ ($i \neq k$). For $k \ge 4$, the $(k - 2)$-vertex Steiner subtree has at least two leaves, giving two distinct vertex-disjoint cherries $(a_i, a_{i+1})$ and $(a_j, a_{j+1})$ (hence never adjacent gaps on $S^1$): if neither is $k$, pick the smaller one ($\psi_i + \psi_j + \psi_k < \pi \implies \psi_i < \frac{\pi}{3}$ and $i \neq k$); if one is $k$, the other cherry $i \neq k$ is strictly non-adjacent to $I_k$ ($i - 1 \neq k$ and $i + 1 \neq k$).

Rotate coordinates so that $a_i = e^{-i\psi_i}$ and $a_{i+1} = e^{+i\psi_i}$ ($\psi_i \in (0, \frac{\pi}{2})$), and let $e_i = (\rho_i, 0)$ be the outward Melzak equilateral vertex \cite{Mel1961} of $\triangle a_i a_{i+1} e_i$ ($\rho_i := \rho_{\triangle}(\psi_i) \in (1, 2]$; Figure~\ref{fig:melzak}(a)). Since $s \in B_1(0)$ lies on the minor arc of the circumcircle of $\triangle a_i a_{i+1} e_i$ opposite $e_i$, the bisector segment $[s, e_i]$ crosses chord $(a_i, a_{i+1})$ into the open minor cap and exits $S^1$ at a unique point $p = e^{i\theta}$ ($\theta \in (-\psi_i, \psi_i)$). By Ptolemy's theorem, $|s - e_i| = |s - a_i| + |s - a_{i+1}|$, so the reduced tree $T_{\mathrm{red}} := ((T \setminus \{s a_i, s a_{i+1}\}) \cup [s, e_i]) \setminus (p, e_i]$ is a connected planar tree spanning $S_{\mathrm{red}} := (S \setminus \{a_i, a_{i+1}\}) \cup \{p\} \subset S^1$ with $k - 3$ interior $120^\circ$ Steiner vertices and exact length $\Haus(T) = \Haus(T_{\mathrm{red}}) + |p - e_i|$ (in particular $\Haus(T_{\mathrm{red}}) \ge \Haus(\SMT(S_{\mathrm{red}})) > \mathcal{W}(S_{\mathrm{red}})$ by the induction hypothesis).

Write $\alpha := \frac{\psi_i + \theta}{2} > 0$ and $\beta := \frac{\psi_i - \theta}{2} > 0$ ($\alpha + \beta = \psi_i$). By evenness of $|p(\theta) - e_i|$, both $|p - e_i| + \alpha$ and $|p - e_i| + \beta$ are bounded below by $\min_{\vartheta \in [0, \psi_i]} g(\vartheta)$, where $g(\vartheta) := |p(\vartheta) - e_i| + \frac{\psi_i - \vartheta}{2}$ has $g'(\vartheta) = \sin(\angle O p(\vartheta) e_i) - \frac{1}{2}$; since $\angle O p(\vartheta) e_i$ decreases strictly from $\pi$ at $\vartheta = 0$ to $\angle O a_{i+1} e_i = \frac{5\pi}{6} - \psi_i \in [\frac{\pi}{3}, \frac{5\pi}{6})$ at $\vartheta = \psi_i$, $g$ is uniquely minimized at the interior point where $\angle O p e_i = \frac{5\pi}{6}$ ($\vartheta_0(\psi_i) := \frac{\pi}{6} - \arcsin\frac{1}{2\rho_i} \in (0, \psi_i)$, $|p(\vartheta_0) - e_i| = \sqrt{\rho_i^2 - \frac{1}{4}} - \frac{\sqrt{3}}{2}$) with exact minimum $B(\psi_i)$. Differentiating gives $B'(\psi) = \frac{1}{2} + \frac{\sqrt{4\rho_{\triangle}^2 - 1}}{2\rho_{\triangle}} \rho_{\triangle}'(\psi)$ and
\begin{equation}
\label{eq:B-concave}
  B''(\psi) \;=\; -\frac{2(\rho_{\triangle}^4 - 1)}{\rho_{\triangle}^2\sqrt{4\rho_{\triangle}^2 - 1}} \;<\; 0 \qquad \forall \psi \in \left(0, \frac{\pi}{2}\right] \quad \text{(strictly concave)}.
\end{equation}

\emph{Step 3 (Closing all gap-order cases).} In $S_{\mathrm{red}}$, $(\psi_{i-1}, \psi_i, \psi_{i+1})$ becomes $(\widetilde{\psi}_{i-1}, \widetilde{\psi}_{i+1}) := (\psi_{i-1} + \alpha,\, \psi_{i+1} + \beta)$. Using~(A1) (every non-maximum gap of $S_{\mathrm{red}}$ is at most $\frac{\pi}{2}$):
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{Case I ($i - 1 = k$ or $i + 1 = k$, so $\psi_i \le \frac{\pi}{3}$ by Step~2):} without loss of generality $i - 1 = k$.
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{Subcase Ia ($\psi_k + \alpha \ge \psi_{i+1} + \beta$):} $\widetilde{\psi}_{i-1} = \psi_k + \alpha$ is largest in $S_{\mathrm{red}}$, so $\mathcal{W}(S) - \mathcal{W}(S_{\mathrm{red}}) = W(\psi_i) - [W(\psi_{i+1} + \beta) - W(\psi_{i+1})] \le W(\psi_i) - \beta < |p - e_i|$ by~(A3).
    \item \emph{Subcase Ib ($\psi_{i+1} + \beta > \psi_k + \alpha$, largest-gap flip, forcing $\psi_{i+1} \le \psi_k < \psi_k + \alpha < \frac{\pi}{2}$):} $\widetilde{\psi}_{i+1}$ is largest in $S_{\mathrm{red}}$, so $\mathcal{W}(S) - \mathcal{W}(S_{\mathrm{red}}) = W(\psi_i) - [W(\psi_k + \alpha) - W(\psi_{i+1})] \le W(\psi_i) - (\psi_k - \psi_{i+1}) - \alpha \le W(\psi_i) - \alpha < |p - e_i|$ by evenness of $|p(\theta) - e_i|$ and~(A3).
  \end{itemize}
  \item \emph{Case II ($i - 1, i + 1 \neq k$ and $\max(\widetilde{\psi}_{i-1}, \widetilde{\psi}_{i+1}) \le \psi_k$):} $\psi_k$ stays largest, so $\mathcal{W}(S) - \mathcal{W}(S_{\mathrm{red}}) \le W(\psi_i) - \psi_i$. If $\psi_i \le \frac{\pi}{3}$, $|p - e_i| + \psi_i > B(\psi_i) > W(\psi_i)$; if $\psi_i \in (\frac{\pi}{3}, \frac{\pi}{2})$, $|p - e_i| \ge \rho_i - 1 \ge \sqrt{3} - 1 > 0.732 > 0.4115 > W(\psi_i) - \psi_i$ by~(A4).
  \item \emph{Case III ($i - 1, i + 1 \neq k$ and $\max(\widetilde{\psi}_{i-1}, \widetilde{\psi}_{i+1}) > \psi_k$):} without loss of generality $\widetilde{\psi}_{i-1} > \psi_k$ is largest in $S_{\mathrm{red}}$, so $\mathcal{W}(S) - \mathcal{W}(S_{\mathrm{red}}) \le W(\psi_i) - (\psi_k - \psi_{i-1}) - \beta$. If $\psi_i \le \frac{\pi}{3}$, then $\psi_k - \psi_{i-1} \ge 0$ and $|p - e_i| + \beta \ge B(\psi_i) > W(\psi_i)$. If $\psi_i \in (\frac{\pi}{3}, \frac{\pi}{2})$, then $\psi_{i-1} + \psi_i + \psi_k < \pi$ and $\psi_k \ge \psi_i$ imply $\psi_k - \psi_{i-1} > 3\psi_i - \pi$; by strict concavity of $B(\psi) + 2\psi - \pi$ on $[\frac{\pi}{3}, \frac{\pi}{2}]$ (endpoints $B(\frac{\pi}{3}) - \frac{\pi}{3} < B(\frac{\pi}{2})$), we obtain $|p - e_i| + \beta + (\psi_k - \psi_{i-1}) > \psi_i + (B(\frac{\pi}{3}) - \frac{\pi}{3}) > W(\psi_i)$ by~(A4). \qedhere
\end{enumerate}
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=1.0, >=Latex]
  \begin{scope}[shift={(-4.45, 2.05)}, scale=1.55]
    \node[font=\bfseries\small, anchor=south] at (0.35, 1.56)
      {(a) Melzak--Ptolemy cherry contraction};

    \fill[black!5] (0,0) circle (1.0);
    \draw[black, line width=0.95pt] (0,0) circle (1.0);
    \fill[black] (0,0) circle (1.1pt) node[below left, font=\scriptsize] {$O$};

    \coordinate (ai) at (0.8776, -0.4794);
    \coordinate (ai1) at (0.8776, 0.4794);
    \coordinate (ei) at (1.7079, 0.0);
    \coordinate (s) at (0.6412, 0.2073);
    \coordinate (p) at (0.9902, 0.1395);
    \coordinate (rest) at (-0.65, 0.38);

    \draw[black!35, densely dotted, line width=0.65pt] (1.1544, 0) circle (0.5535);
    \draw[curveblue!70, dashed, line width=0.75pt] (ai) -- (ei) -- (ai1) -- cycle;

    \draw[curveblue, line width=1.45pt] (s) -- (ai) (s) -- (ai1);
    \draw[black!75, line width=1.4pt] (rest) -- (s);
    \node[font=\scriptsize, text=black!75, anchor=south] at (0.05, 0.32) {$T \setminus \{sa_i,sa_{i+1}\}$};

    \draw[newfill, line width=1.8pt] (s) -- (p);
    \draw[ceilingred, line width=1.55pt] (p) -- (ei);

    \fill[black] (ai) circle (1.4pt) node[below right, font=\scriptsize] {$a_i$};
    \fill[black] (ai1) circle (1.4pt) node[above right, font=\scriptsize] {$a_{i+1}$};
    \fill[curveblue] (ei) circle (1.5pt) node[right, font=\scriptsize] {$e_i$};
    \fill[newborder] (s) circle (1.5pt) node[below left, font=\scriptsize, xshift=-1.5pt, yshift=1pt] {$s$};
    \fill[ceilingred] (p) circle (1.5pt) node[fill=white, fill opacity=0.88, text opacity=1, inner sep=0.6pt, above right, font=\scriptsize, xshift=2pt, yshift=2pt] {$p$};

    \node[font=\scriptsize, align=center, text=black!85] at (0.45, -1.25)
      {$|s-a_i|+|s-a_{i+1}| = |s-e_i| = |s-p|+|p-e_i|$};
  \end{scope}

  \begin{scope}[shift={(1.45, 0.0)}, scale=1.0]
    \node[font=\bfseries\small, anchor=south] at (3.1, 4.52)
      {(b) $F_{\mathrm{master}}$ beneath $B(\psi)$ on $(0,\frac{\pi}{3}]$ and $2\sin\psi$ on $(0,\frac{\pi}{2}]$};

    \draw[-{Latex[length=2.2mm]}, black, line width=0.8pt] (0, 0) -- (6.25, 0) node[right, font=\footnotesize] {$\psi$};
    \draw[-{Latex[length=2.2mm]}, black, line width=0.8pt] (0, 0) -- (0, 4.38);

    \foreach \y/\lbl in {1.05/{$0.5$}, 2.10/{$1.0$}, 3.15/{$1.5$}, 4.20/{$2.0$}}{
      \draw[black!12, line width=0.5pt] (0, \y) -- (5.97, \y);
      \draw[black, line width=0.6pt] (-0.07, \y) -- (0.07, \y);
      \node[font=\scriptsize, anchor=east] at (-0.1, \y) {\lbl};
    }
    \foreach \p/\lbl in {0.2684/{$\psi_a,\psi_b$}, 0.6662/{$\psi_0$}, 0.8858/{$u_C$}, 1.0472/{$\frac{\pi}{3}$}, 1.5708/{$\frac{\pi}{2}$}}{
      \draw[black, line width=0.6pt] (\p*3.8, -0.07) -- (\p*3.8, 0.07);
      \node[font=\scriptsize, anchor=north] at (\p*3.8, -0.10) {\lbl};
    }

    \fill[accentamber!22] (0.2356*3.8, 0) rectangle (0.3013*3.8, 4.2);
    \draw[black!45, densely dotted, line width=0.75pt] (1.0472*3.8, 0) -- (1.0472*3.8, 4.15);

    \draw[black!65, dashed, line width=1.15pt] plot coordinates {\figFourChord};
    \draw[curveblue, dash dot, line width=1.45pt] plot coordinates {\figFourG};
    \draw[newfill, line width=1.75pt] plot coordinates {\figFourFmaster};
    \draw[ceilingred, densely dotted, line width=1.45pt] plot coordinates {\figFourPhiCap};

    \fill[ceilingred] (0.8858*3.8, 1.28*2.1) circle (1.8pt);

    \begin{scope}[shift={(1.98, 0.88)}]
      \draw[rounded corners=2pt, fill=white, fill opacity=0.96, draw=black!30, line width=0.5pt]
        (-0.08, -0.68) rectangle (4.18, 1.05);
      \draw[black!65, dashed, line width=1.15pt] (0.06, 0.80) -- (0.54, 0.80);
      \node[font=\scriptsize, anchor=west] at (0.62, 0.80) {Chord $2\sin\psi$ (cond.\ (A2))};
      \draw[curveblue, dash dot, line width=1.45pt] (0.06, 0.40) -- (0.54, 0.40);
      \node[font=\scriptsize, anchor=west] at (0.62, 0.40) {Cherry barrier $B(\psi)$ (A3)};
      \draw[newfill, line width=1.75pt] (0.06, 0.00) -- (0.54, 0.00);
      \node[font=\scriptsize, anchor=west] at (0.62, 0.00) {$F_{\mathrm{master}}(\psi)$};
      \draw[ceilingred, densely dotted, line width=1.45pt] (0.06, -0.40) -- (0.54, -0.40);
      \node[font=\scriptsize, anchor=west] at (0.62, -0.40) {Capped $\Phi_{0.64}$ (cap $1.28$)};
    \end{scope}
  \end{scope}
\end{tikzpicture}%
}
\caption{\textbf{(a)} Melzak--Ptolemy cherry contraction (Theorem~\ref{thm:master-engine}): replacing the two cherry edges $[s,a_i], [s,a_{i+1}]$ by $[s,p]$ inside $B_1(0)$ shortens the tree by exactly $|p - e_i|$, where $e_i$ is the outward equilateral vertex. \textbf{(b)} Exact curves on $[0, \frac{\pi}{2}]$: the least concave majorant $F_{\mathrm{master}}(\psi)$ (solid green, with shaded common tangent bridge $[\psi_a, \psi_b]$) lies strictly beneath the concave cherry barrier $B(\psi)$ (dash-dot blue) on $(0, \frac{\pi}{3}]$ (condition~(A3), marked by the vertical dotted guide) and strictly beneath the chord length $2\sin\psi$ (dashed) on $(0, \frac{\pi}{2}]$ (condition~(A2); past $\frac{\pi}{3}$, condition~(A4) takes over), while the capped potential $\Phi_{0.64}(\psi) := 2\phi_{0.64}(\psi) = \min(F_{\mathrm{master}}(\psi), 1.28)$ (dotted red) plateaus at $1.28$ for $\psi \ge u_C$.}
\label{fig:melzak}
\end{figure}

\begin{theorem}[Admissibility and breakpoints of $F_{\mathrm{master}}$]
\label{thm:Fmaster-admissible}
Let $\psi_0 := \arcsin(\frac{\sqrt{5} - 1}{2}) \in (0.666239, 0.666240)$ (so $\sec\psi_0\tan\psi_0 = 1$ and $\sec\psi_0 > 1.2720196$) and $b_{\mathrm{super}} := \psi_0 - (\sec\psi_0 - 1) \in (0.394219, 0.394220)$. Define on $[0, \infty)$:
\[
  g_1(\psi) := 2\psi - 4\sin\psi(1 - \cos\psi) \quad (\psi \in [0, 0.30]), \qquad
  \Phi_0(\psi) := \begin{cases}
    2\psi - (\sec\psi - 1), & \psi \in [0, \psi_0], \\
    b_{\mathrm{super}} + \psi, & \psi \in [\psi_0, \infty),
  \end{cases}
\]
and let $F_{\mathrm{master}} : [0, \infty) \to \R_{\ge 0}$ be the least concave majorant of $\max(g_1\mathbf{1}_{[0, 0.30]},\, \Phi_0)$ on $[0, \infty)$. Set
\begin{gather*}
  \phi(\alpha) := \frac{1}{2} F_{\mathrm{master}}(\alpha), \qquad
  \bar{\phi}(\alpha) := \frac{1}{2}\Phi_0(\alpha), \qquad
  \phi_{0.64}(u) := \min\bigl(\phi(u),\, 0.64\bigr), \\
  \Phi_{0.64}(u) := 2\phi_{0.64}(u) = \min\bigl(F_{\mathrm{master}}(u),\, 1.28\bigr), \qquad
  c_{0.64}(u) := u - \phi_{0.64}(u),
\end{gather*}
and $\bar{\mu}(u) := u - \bar{\phi}(u)$ for all $u \ge 0$, where the cap activates at $u_C := 1.28 - b_{\mathrm{super}} \in (0.885780, 0.885781)$ (so $c_{0.64}(u) = u - 0.64$ for $u \ge u_C$). Then $F_{\mathrm{master}}$ bridges $g_1$ to $\Phi_0$ along a unique common tangent segment $[\psi_a, \psi_b]$ with $\psi_a > 0.235$ and $\psi_b < 0.305$ (specifically $\psi_a \in (0.235603, 0.235604)$, $\psi_b \in (0.301291, 0.301292)$, and slope $m_{ab} \in (1.674589, 1.674590)$), and satisfies~(A1)--(A4), hence obeys Theorem~\ref{thm:master-engine} for all $k \ge 2$.
\end{theorem}

The outward-rounded calculus verification of Theorem~\ref{thm:Fmaster-admissible} is given in Appendix~\ref{app:Fmaster}.

Note for Sections~\ref{sec:end-mid}--\ref{sec:closure} that $c_{0.64}$ is convex and non-decreasing, satisfies $c_{0.64}(u) \le \bar{\mu}(u)$ on $[0, u_C]$, $c_{0.64}(u) \ge \bar{\mu}(u)$ on $[u_C, \infty)$, and $c_{0.64}(u) \le \min(2\sin u(1-\cos u), \frac{1}{2}(\sec u - 1)) \le u^3$ on $[0, 0.40]$.

\section{Elimination of \texorpdfstring{$R$}{R} for end components and middle-component separation}
\label{sec:end-mid}

In Section~\ref{sec:forest}, an interior-penetrating minimizer is approximated by a finite forest whose exterior part consists of cyclically ordered components $C_1, \dots, C_m$ ($m \ge 3$) attached to the inner circle $M_1$ and separated by open angular gaps $\beta_1, \dots, \beta_m$ with largest gap $\beta_m$ between $C_m$ and $C_1$ (Figure~\ref{fig:cal-forest}(b)). The two \emph{end components} $C_1, C_m$ flanking $\beta_m$ must reach a covering disk $D_{-\theta}(R)$ on their largest-gap side and a supporting half-plane $\widetilde{H}$ on their non-largest-gap side, whereas each \emph{middle component} $C_j$ ($2 \le j \le m - 1$) is bounded by supporting half-planes on both sides. In this section we establish uniform, $R$-independent length lower bounds for both types.

In dimensionless coordinates ($\rho = 1$), define for all nonnegative pairs $(u, v) \in [0, \infty)^2$:
\[
  M(u, v) \;:=\; \inf_{X \in \OtildeOne}\Bigl[d_{\OtildeOne}\bigl((1, 0), X\bigr) + d_{\OtildeOne}\bigl(X, \widetilde{H}_{-u}\bigr) + d_{\OtildeOne}\bigl(X, \widetilde{H}_{+v}\bigr)\Bigr],
\]
for all $v \ge 0$:
\[
  \widetilde{\Lambda}(v) \;:=\; \begin{cases}
    2\sin v\,(1 - \cos v), & v \in [0, \frac{\pi}{6}], \\
    1 - \cos v, & v \in [\frac{\pi}{6}, \frac{\pi}{2}], \\
    v + 1 - \frac{\pi}{2}, & v \ge \frac{\pi}{2},
  \end{cases}
\]
and for all $u \ge 0$, $v \in [0, \pi]$, and $R > 1$:
\[
  L_{\mathrm{end}}(u, v; R) \;:=\; \inf_{X \in \OtildeOne}\Bigl[d_{\OtildeOne}\bigl((1, 0), X\bigr) + d_{\OtildeOne}\bigl(X, D_{-u}(R)\bigr) + d_{\OtildeOne}\bigl(X, \widetilde{H}_{+v}\bigr)\Bigr],
  \qquad
  \Lambda_*(v) \;:=\; \inf_{\tilde u \ge 0}\Bigl[M(\tilde u, v) - \tilde u + \frac{\pi}{2} - 1\Bigr].
\]

To separate wrapping from non-wrapping end-component regimes, define the non-wrapping right trapezoid
\[
  \mathcal{B}(R) \;:=\; \left\{(u, v) \in [0, \infty) \times [0, \pi] \;:\; \frac{1}{2} G_1(R) < u < \alpha^*(R), \quad 0 < v < \alpha^*(R) + \frac{\pi}{6} - u\right\} \;\subset\; \left(0, \frac{\pi}{2}\right)^2,
\]
whose $R \to 1^+$ limit is $\mathcal{B}_0 := \{(u, v) \in (\frac{\pi}{2} - 1, \frac{\pi}{2}) \times (0, \frac{\pi}{2}) : u + v < \frac{2\pi}{3}\}$ (Figure~\ref{fig:B-envelope}(a)).

\begin{theorem}[Multi-attachment end-component reduction]
\label{thm:end-reduction}
Let $C_1 \subset \OtildeOne$ be any compact connected exterior component meeting $S^1$ at attachments $u_{1,1} = (1, 0), \dots, u_{1, d_1} = (1, \Delta_1)$ ($\Delta_1 \ge 0$), a covering disk $D_{-\theta_1^-}(R)$ ($\theta_1^- \ge 0$), and a supporting half-plane $\widetilde{H}_{\Delta_1 + \theta_1^+}$ ($\theta_1^+ \in [0, \pi]$). Setting $\tilde\theta_1^- := \theta_1^- + \Delta_1 \ge 0$,
\[
  \Haus(C_1) - \Delta_1 - \theta_1^- + \frac{1}{2} G_1(R)
  \;\ge\; L_{\mathrm{end}}(\tilde\theta_1^-, \theta_1^+; R) - \tilde\theta_1^- + \frac{1}{2} G_1(R),
\]
and symmetrically for a reflected component $C_m$ with $\tilde\theta_m^+ := \theta_m^+ + \Delta_m \ge 0$.
\end{theorem}

\begin{proof}
Assuming without loss of generality that $\Haus(C_1) < \infty$, ignore $u_{1,1}, \dots, u_{1, d_1 - 1}$ and shift polar angles by $-\Delta_1$ to place $u_{1, d_1}$ at $(1, 0)$, the disk $D_{-\theta_1^-}(R)$ at $D_{-\tilde\theta_1^-}(R)$, and $\widetilde{H}_{\Delta_1 + \theta_1^+}$ at $\widetilde{H}_{+\theta_1^+}$. By arcwise connectivity of finite-length continua \cite[Lemma~3.12]{Fal1985}, $C_1$ contains a (possibly degenerate) topological tripod of three internally disjoint rectifiable arcs meeting at a branch point $X \in C_1 \subset \OtildeOne$ and terminating at $(1, 0)$, $P_1^- \in D_{-\tilde\theta_1^-}(R)$, and $P_1^+ \in \widetilde{H}_{+\theta_1^+}$, whose total length is at least $L_{\mathrm{end}}(\tilde\theta_1^-, \theta_1^+; R)$. Subtracting $\Delta_1 + \theta_1^- = \tilde\theta_1^-$ and adding $\frac{1}{2} G_1(R)$ yields the bound.
\end{proof}

\begin{theorem}[Universal $R$-elimination]
\label{thm:R-elim}
Define $\xi(s) := -F_1(s)$ on $[1, \sqrt{2}]$ and $\xi(s) := \frac{\pi}{2} - 1 - \arccos(1/s)$ on $[\sqrt{2}, \infty)$, and set $\delta_*(s) := \max(\frac{\pi}{2} - \gamma(s),\, \gamma(s)) \in [\frac{\pi}{4}, \frac{\pi}{2}]$.
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item For every $X = (s, \phi) \in \OtildeOne$, every $R > 1$, and every $u \ge 0$,
  \begin{equation}
  \label{eq:R-elim-a}
    d_{\OtildeOne}\bigl(X, D_{-u}(R)\bigr) - u + \frac{1}{2} G_1(R) \;\ge\; \phi + \xi(s).
  \end{equation}
  \item For every $X = (s, \phi) \in \OtildeOne$ with $\phi \le \delta_*(s)$, setting $\tilde u_* := \delta_*(s) - \phi \ge 0$ gives
  \begin{equation}
  \label{eq:R-elim-b}
    d_{\OtildeOne}\bigl(X, \widetilde{H}_{-\tilde u_*}\bigr) - \tilde u_* + \frac{\pi}{2} - 1 \;\le\; \phi + \xi(s).
  \end{equation}
  \item Consequently, for every $R > 1$, every $u \ge 0$, and every $v \in [0, \pi]$ (with no wrapping assumption),
  \begin{equation}
  \label{eq:R-elim-main}
    L_{\mathrm{end}}(u, v; R) - u + \frac{1}{2} G_1(R) \;\ge\; \Lambda_*(v).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{theorem}[Properties of $\Lambda_*(v)$, uniform strictness, and $\mathcal{B}(R)$ deficit bound]
\label{thm:lambda-star-props}
The $R$-independent functional $\Lambda_*(v)$ satisfies:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item \emph{Exactness on $[\frac{\pi}{2}, \pi]$:} $\Lambda_*(v) \equiv v + 1 - \frac{\pi}{2} \equiv \widetilde{\Lambda}(v)$.
  \item \emph{Exactness on $[\frac{3\pi}{8}, \frac{\pi}{2}]$:} $\Lambda_*(v) \equiv 1 - \cos v \equiv \widetilde{\Lambda}(v)$.
  \item \emph{Explicit uniform strict dominance over $v - \sin v$:} for every $v \in (0, \frac{\pi}{2}]$,
  \[
    \Lambda_*(v) - (v - \sin v) \;\ge\; \eta_{\mathrm{end}}(v) \;:=\; \min\Bigl(\widetilde{\Lambda}(v) - (v - \sin v),\;\; 0.20\,(1 - \cos v)^2\Bigr) \;>\; 0,
  \]
  where $\eta_{\mathrm{end}}(v)$ is strictly increasing on $(0, \frac{\pi}{2}]$, yielding a uniform positive margin $\eta_{\mathrm{end}}(\theta_*) > 0$ on every compact $[\theta_*, \frac{\pi}{2}]$ ($\theta_* > 0$).
  \item \emph{Uniform $\mathcal{B}(R)$ deficit bound:} with $\phi_{0.64}$ and $c_{0.64}$ from Theorem~\ref{thm:Fmaster-admissible}, define
  \[
    \mathcal{E}(u, v; R) \;:=\; \Bigl[\, v - \bigl(L_{\mathrm{end}}(u, v; R) - u + \tfrac{1}{2} G_1(R)\bigr) - \phi_{0.64}(v) \,\Bigr]_+.
  \]
  Then $\mathcal{E}(u, v; R) = 0$ for all $(u, v) \notin \mathcal{B}(R)$, and universally across all $R > 1$, $u \ge 0$, and $v \in [0, \pi]$,
  \begin{equation}
  \label{eq:E-bound}
    \mathcal{E}(u, v; R) \;\le\; \Bigl[\, c_{0.64}(v) - \Lambda_*(v) \,\Bigr]_+ \;<\; 0.03890.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{table}[htbp]
\centering
\small
\caption{Six-subinterval outward-rounded estimate of $[c_{0.64}(v) - \Lambda_*(v)]_+ < 0.03890$ on $[0.43, \frac{3\pi}{8}]$ via Lemma~\ref{lem:lambda-dual} (Appendix~\ref{app:end-mid}, where $K(\psi)$ is defined; Theorem~\ref{thm:lambda-star-props}(4), $\psi_0 \approx 0.66624$, $u_C \approx 0.88578$); the admissibility column verifies $1 - \sin(\pi - \psi - v_b) < \sqrt{3}(1 - \cos v_a)$.}
\label{tab:six-row}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcrll@{}}
\toprule
Subinterval $[v_a, v_b]$ & Fixed $\psi$ & Bound on $K(\psi)$ & Admissibility check & Upper bound \\
\midrule
$[0.43,\, 0.56]$ & $1.280$ & $< -0.243836$ & $< 0.037 < 0.157$ & $< \mathbf{0.038110}$ \\
$[0.56,\, 0.59]$ & $1.245$ & $< -0.266050$ & $< 0.035 < 0.264$ & $< \mathbf{0.038725}$ \\
$[0.59,\, 0.625]$ & $1.222$ & $< -0.279700$ & $< 0.039 < 0.292$ & $< \mathbf{0.038877}$ \\
$[0.625,\, \psi_0]$ & $1.185$ & $< -0.300024$ & $< 0.040 < 0.327$ & $< \mathbf{0.038782}$ \\
$[\psi_0,\, u_C]$ & $1.150$ & $< -0.317327$ & $< 0.107 < 0.370$ & $< \mathbf{0.037695}$ \\
$[u_C,\, \frac{3\pi}{8}]$ & $\pi/3$ & $< -0.356605$ & \emph{(lower \& upper ranges empty)} & $< \mathbf{0.003395}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=1.0, >=Latex]
  \begin{scope}[shift={(-5.15, 0)}, scale=2.75]
    \node[font=\bfseries\small, anchor=south] at (0.72, 1.84)
      {(a) Non-wrapping trapezoids $\mathcal{B}(R)$ and $\mathcal{B}_0$};

    \fill[priorfill!55] (0, 0) rectangle (1.65, 1.65);

    \fill[curvebluefill!80]
      (0.5708, 0) -- (1.5708, 0) -- (1.5708, 0.5236) -- (0.5708, 1.5236) -- cycle;
    \fill[pattern=north east lines, pattern color=curveblue!30]
      (0.5708, 0) -- (1.5708, 0) -- (1.5708, 0.5236) -- (0.5708, 1.5236) -- cycle;
    \draw[curveblue, line width=0.95pt]
      (0.5708, 0) -- (1.5708, 0) -- (1.5708, 0.5236) -- (0.5708, 1.5236) -- cycle;

    \fill[newfill!42]
      (0.3151, 0) -- (1.0472, 0) -- (1.0472, 0.5236) -- (0.3151, 1.2557) -- cycle;
    \draw[newborder, line width=1.15pt, densely dashed]
      (0.3151, 0) -- (1.0472, 0) -- (1.0472, 0.5236) -- (0.3151, 1.2557) -- cycle;

    \draw[-{Latex[length=2.2mm]}, black, line width=0.8pt] (0, 0) -- (1.76, 0) node[right, font=\footnotesize] {$u$};
    \draw[-{Latex[length=2.2mm]}, black, line width=0.8pt] (0, 0) -- (0, 1.73) node[left, font=\footnotesize, xshift=-2pt] {$v$};

    \foreach \x/\lbl in {0.5708/{$\frac{\pi}{2}\!-\!1$}, 1.0472/{$\frac{\pi}{3}$}, 1.5708/{$\frac{\pi}{2}$}}{
      \draw[black, line width=0.6pt] (\x, -0.03) -- (\x, 0.03);
      \node[font=\scriptsize, anchor=north] at (\x, -0.05) {\lbl};
    }
    \foreach \y/\lbl in {0.5236/{$\frac{\pi}{6}$}, 1.5708/{$\frac{\pi}{2}$}}{
      \draw[black, line width=0.6pt] (-0.03, \y) -- (0.03, \y);
      \node[font=\scriptsize, anchor=east] at (-0.04, \y) {\lbl};
    }

    \node[font=\scriptsize\bfseries, text=newborder] at (0.66, 0.42) {$\mathcal{B}(2)$};
    \node[fill=white, fill opacity=0.82, text opacity=1, inner sep=1pt, font=\scriptsize\bfseries, text=curveblue]
      at (1.27, 0.36) {$\mathcal{B}_0$};
    \node[font=\scriptsize, text=priorborder, align=center] at (1.28, 1.28) {Zero deficit\\$\mathcal{E} = 0$};
    \node[font=\scriptsize, text=priorborder, align=center] at (0.20, 1.40) {$\mathcal{E}=0$};
  \end{scope}

  \begin{scope}[shift={(1.85, 0)}, scale=1.0]
    \node[font=\bfseries\small, anchor=south] at (3.25, 5.05)
      {(b) Deficit $[c_{0.64}(v) - \Lambda_*(v)]_+$ vs.\ analytical envelope};

    \draw[-{Latex[length=2.2mm]}, black, line width=0.8pt] (0, 0) -- (6.45, 0) node[right, font=\footnotesize] {$v$};
    \draw[-{Latex[length=2.2mm]}, black, line width=0.8pt] (0, 0) -- (0, 4.65);

    \foreach \y/\lbl in {1.0/{$0.01$}, 2.0/{$0.02$}, 3.0/{$0.03$}, 4.0/{$0.04$}}{
      \draw[black!12, line width=0.5pt] (0, \y) -- (6.2, \y);
      \draw[black, line width=0.6pt] (-0.07, \y) -- (0.07, \y);
      \node[font=\scriptsize, anchor=east] at (-0.1, \y) {\lbl};
    }
    \foreach \v/\lbl in {0.0/{$0$}, 0.30/{$0.30$}, 0.43/{$0.43$}, 0.6662/{$\psi_0$}, 0.8858/{$u_C$}, 1.1781/{$\frac{3\pi}{8}$}}{
      \draw[black, line width=0.6pt] (\v*5.0, -0.08) -- (\v*5.0, 0.08);
      \node[font=\scriptsize, anchor=north] at (\v*5.0, -0.10) {\lbl};
    }

    \draw[black!30, densely dotted, line width=0.65pt] (0.8858*5.0, 0) -- (0.8858*5.0, 2.35);
    \draw[ceilingred, dash dot, line width=1.1pt] (0, 3.890) -- (6.2, 3.890);
    \node[font=\scriptsize\bfseries, text=ceilingred, anchor=south east] at (6.2, 3.96)
      {Ceiling $0.03890$ (peak $< 0.038877$)};

    \draw[curveblue, densely dashed, line width=1.55pt] plot coordinates {\figThreeTrue};

    \draw[newfill, line width=1.25pt, densely dotted] plot coordinates {\figThreeEnvA};
    \draw[newfill, line width=1.25pt, densely dotted] plot coordinates {\figThreeEnvB};
    \foreach \seg in {\figThreeEnvRowA,\figThreeEnvRowB,\figThreeEnvRowC,\figThreeEnvRowD,\figThreeEnvRowE,\figThreeEnvRowF}{
      \draw[newfill, line width=1.50pt] plot coordinates {\seg};
    }

    \begin{scope}[shift={(0.05, -1.12)}]
      \draw[rounded corners=2pt, fill=white, fill opacity=0.96, draw=black!28, line width=0.5pt]
        (-0.08, -0.36) rectangle (6.26, 0.36);
      \draw[curveblue, densely dashed, line width=1.45pt] (0.08, 0.17) -- (0.48, 0.17);
      \node[font=\scriptsize, anchor=west] at (0.54, 0.17) {$[c_{0.64}(v)-\Lambda_*(v)]_+$};
      \draw[newfill, line width=1.45pt] (3.24, 0.17) -- (3.64, 0.17);
      \node[font=\scriptsize, anchor=west] at (3.70, 0.17) {Piecewise (Table~\ref{tab:six-row})};
      \draw[newfill, line width=1.20pt, densely dotted] (0.08, -0.17) -- (0.48, -0.17);
      \node[font=\scriptsize, anchor=west] at (0.54, -0.17) {Elementary bound ($v \le 0.43$)};
    \end{scope}
  \end{scope}
\end{tikzpicture}%
}
\caption{\textbf{(a)} The non-wrapping right trapezoid $\mathcal{B}(R)$ (shown for $R/r = 2$) and its $R \to 1^+$ limit $\mathcal{B}_0$ inside $[0,\frac{\pi}{2}]^2$; outside $\mathcal{B}(R)$, Theorem~\ref{thm:outside-B} (Appendix~\ref{app:end-mid}) gives exact zero deficit $\mathcal{E}(u,v;R) = 0$. \textbf{(b)} Exact $R$-independent deficit $[c_{0.64}(v) - \Lambda_*(v)]_+$ (dashed blue) and the piecewise analytical upper bound of Theorem~\ref{thm:lambda-star-props}(4) and Table~\ref{tab:six-row} (solid green on $[0.43,\frac{3\pi}{8}]$ with separate pieces on the six subintervals, dotted green on $[0,0.43]$ split at $v = 0.30$), staying strictly below the ceiling $0.03890$ (peak $< 0.038877$).}
\label{fig:B-envelope}
\end{figure}

\begin{theorem}[Single-attachment middle-component separation]
\label{thm:single-attach}
For every $(\alpha, \beta) \in [0, \infty)^2$,
\begin{equation}
\label{eq:single-attach}
  M(\alpha, \beta) \;\ge\; c_{0.64}(\alpha) + c_{0.64}(\beta).
\end{equation}
\end{theorem}

\begin{theorem}[Multi-attachment middle-component separation]
\label{thm:multi-attach}
For every compact connected exterior component $C \subset \OtildeOne$ spanning $\{u_1 = (1, 0),\, u_d = (1, \Delta),\, P^- \in \widetilde{H}_{-\alpha},\, P^+ \in \widetilde{H}_{\Delta + \beta}\}$ with $\Delta > 0$ and $\alpha, \beta \in [0, \pi]$,
\begin{equation}
\label{eq:multi-attach}
  \Haus(C) - \Delta \;\ge\; c_{0.64}(\alpha) + c_{0.64}(\beta).
\end{equation}
\end{theorem}

\begin{lemma}[Global non-negative and uniform strict $\Lambda_{\mathrm{loose}}$ bounds]
\label{lem:lambda-loose}
Let $u_{\mathrm{sw}} := \pi - \arcsin(\frac{\pi}{2} - 1) \approx 2.53412$ be the unique root of $\sin u = \frac{\pi}{2} - 1$ in $(\frac{\pi}{2}, \pi)$, and define on $[0, \infty)$:
\[
  \Lambda_{\mathrm{loose}}(u) \;:=\; \begin{cases}
    u - \sin u, & u \in [0, u_{\mathrm{sw}}], \\
    u + 1 - \dfrac{\pi}{2}, & u \ge u_{\mathrm{sw}},
  \end{cases}
  \qquad
  \phi_{1/2}(u) \;:=\; \begin{cases}
    \dfrac{1}{2}(\tan u - u), & u \in [0, \arctan 2], \\[4pt]
    1 - \dfrac{1}{2}\arcsin(2\cos u), & u \in [\arctan 2, \frac{\pi}{2}], \\[4pt]
    u + 1 - \dfrac{\pi}{2}, & u \ge \frac{\pi}{2}.
  \end{cases}
\]
Then for every $\alpha, \beta \in [0, \pi]$ and every compact connected middle exterior component $C \subset \OtildeOne$ spanning $d \ge 1$ attachments on $S^1$ with attachment hull $[0, \Delta]$ (where $\Delta = 0$ if $d = 1$ and $\Delta > 0$ if $d \ge 2$) together with contacts $P^- \in \widetilde{H}_{-\alpha}$ and $P^+ \in \widetilde{H}_{\Delta + \beta}$:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item \emph{Global non-negativity:} $\Haus(C) - \Delta \ge \Lambda_{\mathrm{loose}}(\alpha) + \Lambda_{\mathrm{loose}}(\beta)$.
  \item \emph{Uniform strict excess on $[\theta_*, 2.20]$:} for every $\theta_* \in (0, \frac{\pi}{2}]$, whenever $\max(\alpha, \beta) \in [\theta_*, 2.20]$,
  \[
    \Haus(C) - \Delta - \Lambda_{\mathrm{loose}}(\alpha) - \Lambda_{\mathrm{loose}}(\beta) \;\ge\; \eta_{\mathrm{mid}}(\theta_*) \;>\; 0,
  \]
  where $\eta_{\mathrm{mid}}(\theta_*) := \min\bigl(\sin\frac{\theta_*}{2}\tan\frac{\theta_*}{2} - (\theta_* - \sin\theta_*),\; \phi_{1/2}(\theta_*) - (\theta_* - \sin\theta_*),\; \sin\theta_*,\; 0.082\bigr) > 0$.
\end{enumerate}
\end{lemma}

The complete proofs of Theorems~\ref{thm:R-elim}--\ref{thm:multi-attach} and Lemma~\ref{lem:lambda-loose}---comprising the supporting-half-plane Cauchy--Schwarz dual bounds, non-wrapping analysis outside $\mathcal{B}(R)$, and elementary multi-case separation estimates---are given in full in Appendix~\ref{app:end-mid}.

\section{Reduction to a finite full-component forest and gap assignment}
\label{sec:forest}

Assume for contradiction that a maximal distance minimizer $\Sigma \subset \overline{B_R(0)}$ of $M = \partial B_R(0)$ satisfies $\Sigma \cap \Int(B_\rho(0)) \neq \emptyset$. Pick $x_0 \in \Sigma \cap \Int(B_\rho(0))$ with $r_0 := \|x_0\| < \rho$, and set $d_0 := \rho - r_0 > 0$ and $\delta := d_0/\rho \in (0, 1]$. For any subset $C \subset \overline{B_R(0)} \setminus \Int(B_\rho(0))$, write $q(C) := \overline{B_1(C)} \cap M$ for the portion of $M$ covered by $C$.

\begin{lemma}[Connected covered arcs and closed trapped exterior pockets]
\label{lem:pockets}
Let $C \subset \overline{B_R(0)} \setminus \Int(B_\rho(0))$ be any compact connected set.
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item The covered set $q(C) = \overline{B_1(C)} \cap M$ is a closed connected arc of $M$.
  \item For every bounded connected component $\mathcal{P}$ of $\R^2 \setminus (C \cup \overline{B_\rho(0)})$,
  \[
    \overline{B_1(\overline{\mathcal{P}})} \cap M \;\subseteq\; \overline{B_1(C)} \cap M.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For each $x \in C$, $\overline{B_1(x)} \cap M$ is a nonempty closed arc containing $\frac{R}{\|x\|} x$; connectedness and compactness of $C$ imply that $q(C) = \bigcup_{x \in C} (\overline{B_1(x)} \cap M)$ is a closed connected arc of $M$.

(2) Since $C \cup \overline{B_\rho(0)} \subset \overline{B_R(0)}$, we have $\mathcal{P} \subset \Int(B_R(0))$ and $\partial\mathcal{P} \subseteq C \cup M_1$. Let $x \in \overline{\mathcal{P}}$ and $Q \in M$ with $|x - Q| \le 1$:
\begin{itemize}[leftmargin=1.8em]
  \item If $x \in C$: $Q \in \overline{B_1(C)} \cap M$ immediately.
  \item If $x \in \mathcal{P}$: the straight segment $[x, Q]$ exits $\mathcal{P}$ through a point $w \in \partial\mathcal{P} \subseteq C \cup M_1$; it cannot hit $z \in M_1$ because $|x - Q| = |x - z| + |z - Q| > 0 + (R - \rho) = 1$, so $w \in C$ and $|w - Q| < |x - Q| \le 1$, giving $Q \in B_1(C)$.
  \item If $x \in (\partial\mathcal{P} \cap M_1) \setminus C$: the unique point of $M$ within distance $1$ of $x$ is $Q = \frac{R}{\rho} x$. Since $x \notin C$ and $C$ is closed, $B_\eta(x) \setminus \overline{B_\rho(0)} \subset \mathcal{P}$ for small $\eta > 0$, so $(x, Q)$ starts in $\mathcal{P}$ and exits through $w \in C$, giving $|w - Q| < 1$, hence $Q \in B_1(C)$. \qedhere
\end{itemize}
\end{proof}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=1.0, >=Latex]
  \begin{scope}[shift={(-4.35, 0)}, scale=1.22]
    \node[font=\bfseries\small, anchor=south, align=center] at (0.35, 2.38)
      {(a) Global unit-norm calibration $\Psi_-^{(1)}$ on $\OtildeOne$};

    \fill[black!8] (0,0) circle (1.0);
    \draw[black, line width=1.0pt] (0,0) circle (1.0);
    \node[font=\scriptsize] at (0,0) {$B_1(0)$};

    \fill[curvebluefill!55] (2.0, 0) circle (1.0);
    \draw[curveblue, line width=0.95pt] (2.0, 0) circle (1.0);
    \node[font=\scriptsize, text=curveblue] at (2.15, -0.56) {$D_0(R)$};
    \fill[curveblue] (2.0, 0) circle (1.3pt) node[above right, font=\scriptsize, xshift=1pt, yshift=0pt] {$C$};

    \foreach \crv in {\invcurveA,\invcurveB,\invcurveC,\invcurveD,\invcurveE,\invcurveF}{
      \draw[accentteal!65, line width=0.7pt] plot[smooth] coordinates {\crv};
    }

    \draw[black!45, densely dashed, line width=0.7pt] (1.1340, 0.5000) -- (2.0, 0);
    \draw[newfill, line width=2.1pt, line cap=round] (0.5, 0.8660) -- (1.1340, 0.5000);
    \draw[newfill, line width=2.1pt, line cap=round] (60:1.0) arc (60:155:1.0);

    \draw[->, ceilingred, line width=1.15pt] (1.1340, 0.5000) -- (0.68, 0.76);
    \node[fill=white, fill opacity=0.95, text opacity=1, inner sep=1.2pt, font=\scriptsize\bfseries, text=ceilingred]
      at (0.95, 1.12) {$\nabla\Psi_-^{(1)}$};

    \fill[newborder] (0.5, 0.8660) circle (1.5pt);
    \node[fill=white, fill opacity=0.90, text opacity=1, inner sep=0.9pt, font=\scriptsize, text=black]
      at (0.28, 1.14) {$e^{i\alpha}$};
    \fill[newborder] (1.1340, 0.5000) circle (1.6pt);
    \node[fill=white, fill opacity=0.95, text opacity=1, inner sep=1.1pt, font=\scriptsize, text=black]
      at (1.40, 0.65) {$Q_0^*$};
    \node[font=\scriptsize, text=accentteal, align=left] at (-1.52, 1.48) {Involute\\level sets};
  \end{scope}

  \begin{scope}[shift={(4.15, 0)}, scale=1.20]
    \node[font=\bfseries\small, anchor=south, align=center] at (0, 2.42)
      {(b) Finite full-component forest $\widetilde{\Sigma}_\varepsilon$};

    \draw[black!45, dashed, line width=0.8pt] (0,0) circle (2.0);
    \fill[priorfill!22] (0,0) circle (1.15);
    \draw[black, line width=1.0pt] (0,0) circle (1.15);
    \node[font=\scriptsize, text=black!70] at (1.88, 1.72) {$M = \partial B_R(0)$};
    \node[font=\scriptsize, text=black!80] at (-0.14, -0.88) {$M_1$};

    \draw[curveblue, line width=1.8pt, line cap=round]
      (22:1.15) .. controls (10:1.45) and (28:1.68) .. (48:1.58);
    \draw[curveblue, line width=1.8pt, line cap=round]
      (112:1.15) arc (112:142:1.15) (125:1.15) -- (128:1.62) (112:1.15) -- (95:1.45) (142:1.15) -- (158:1.48);
    \draw[curveblue, line width=1.8pt, line cap=round]
      (208:1.15) .. controls (195:1.48) and (222:1.65) .. (238:1.52);
    \draw[curveblue, line width=1.8pt, line cap=round]
      (292:1.15) .. controls (276:1.48) and (306:1.68) .. (322:1.52);

    \draw[accentamber, line width=2.8pt] (112:1.15) arc (112:142:1.15);

    \coordinate (v1) at (22:1.15);
    \coordinate (v2) at (112:1.15);
    \coordinate (v3) at (142:1.15);
    \coordinate (v4) at (208:1.15);
    \coordinate (v5) at (292:1.15);
    \coordinate (s1) at (0.30, 0.12);
    \draw[newfill, line width=1.8pt] (s1) -- (v1) (s1) -- (v2) (s1) -- (v5);
    \draw[ceilingred, line width=1.8pt] (v3) -- (v4);

    \foreach \pt in {v1,v2,v3,v4,v5}{
      \fill[black] (\pt) circle (1.6pt);
    }
    \fill[newborder] (s1) circle (1.8pt);

    \node[font=\scriptsize\bfseries, text=curveblue] at (38:1.80) {$C_1$};
    \node[font=\scriptsize\bfseries, text=curveblue] at (128:1.82) {$C_2$};
    \node[font=\scriptsize\bfseries, text=curveblue] at (222:1.80) {$C_3$};
    \node[font=\scriptsize\bfseries, text=curveblue] at (306:1.82) {$C_4$};
    \node[fill=white, fill opacity=0.88, text opacity=1, inner sep=0.6pt, font=\scriptsize\bfseries, text=newborder] at (0.48, 0.42) {$T_1$};
    \node[font=\scriptsize, text=newborder] at (-0.05, 0.10) {$120^\circ$};
    \node[font=\scriptsize\bfseries, text=ceilingred] at (-0.54, 0.04) {$T_2$};
    \node[font=\scriptsize, text=accentamber] at (127:0.86) {$I_2^{\mathrm{att}}$};

    \node[font=\scriptsize, text=black!80] at (70:1.35) {$\beta_1$};
    \node[font=\scriptsize, text=black!80] at (175:1.35) {$\beta_2$};
    \node[font=\scriptsize, text=black!80] at (252:1.36) {$\beta_3$};
    \node[font=\scriptsize, text=black!80, align=center] at (352:1.56) {$\beta_4$\\[-1pt]\tiny(max)};
  \end{scope}
\end{tikzpicture}%
}
\caption{\textbf{(a)} Global unit-norm calibration $\Psi_-^{(1)}(s,\phi) = \phi - F_1(s)$ on $\OtildeOne$: level sets are circle involutes orthogonal to the calibrated tangent segment $[e^{i\alpha}, Q_0^*]$, where $\Psi_-^{(1)}$ uniquely attains its maximum over the covering disk $D_0(R)$ (Lemma~\ref{lem:calibrations}). \textbf{(b)} Finite full-component forest $\widetilde{\Sigma}_\varepsilon$ (Theorems~\ref{thm:forest-reduction}--\ref{thm:forest-bijection}): $m$ disjoint essential exterior components $C_j$ in non-crossing cyclic order bridged across $B_\rho(0)$ by edge-disjoint full Steiner components (here a $120^\circ$ tripod $T_1$ and a chord $T_2$), whose non-omitted gaps $\beta_1,\dots,\beta_{m-1}$ are assigned bijectively to the interior components.}
\label{fig:cal-forest}
\end{figure}

\begin{lemma}[No two-component exterior cover]
\label{lem:no-two-comp}
Let $\widetilde{\Sigma} \subset \overline{B_R(0)}$ be any compact connected covering set of $M = \partial B_R(0)$ with $\Haus(\widetilde{\Sigma}) < \infty$ whose exterior part $\widetilde{\Sigma} \setminus \Int(B_\rho(0))$ contains two disjoint compact connected sets $C_1, C_2$ that together cover $M$ ($\overline{B_1(C_1 \cup C_2)} \supseteq M$) and are bridged by an interior connected set $T \subset \overline{B_\rho(0)}$ with $\Haus(T \cap (C_1 \cup C_2)) = 0$ touching $C_1$ at $u_1 \in M_1$ and $C_2$ at $u_2 \in M_1$ ($u_1 \neq u_2$). Then $\Haus(\widetilde{\Sigma}) > L_H(R)$ strictly; moreover, if the shorter central angle $2\psi_1 \in (0, \pi]$ between $u_1$ and $u_2$ satisfies $\psi_1 \ge \psi_{\min} > 0$, then $\Haus(\widetilde{\Sigma}) - L_H(R) \ge \rho\,\eta_2(\psi_{\min}) > 0$ for an explicit constant $\eta_2(\psi_{\min})$ independent of $\widetilde{\Sigma}$.
\end{lemma}

\begin{proof}
Work directly in the normalized coordinates with $r = 1$, $M = \partial B_R(0)$, and $M_1 = \partial B_\rho(0)$ ($\rho = R - 1 > 0$).
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{Degenerate escapes.} If $\Pi_{M_1}(C_j) = M_1$ for some $j \in \{1, 2\}$, then $\Haus(C_j) \ge 2\pi\rho > L_H(R)$ with excess at least $G(R) = \rho\,G_1(R) > 0$. If $C_j$ alone covers $M$ for some $j$, then Theorem~\ref{thm:exterior-rigidity} gives $\Haus(C_j) \ge L_H(R)$ while $\Haus(T) \ge |u_1 - u_2| = 2\rho\sin\psi_1 > 0$ (and $\Haus(T \cap (C_1 \cup C_2)) = 0$), finishing immediately with excess at least $2\rho\sin\psi_1$.

  \item \emph{Annulus witness cross-cuts and compatible strip lift.} Assume neither $C_1$ nor $C_2$ covers $M$ alone and $\Pi_{M_1}(C_j) \subsetneq M_1$ ($j = 1, 2$). By Lemma~\ref{lem:pockets}(1), $q_j := q(C_j)$ are proper closed connected arcs of $M$ with $q_1 \cup q_2 = M$, so there exist exclusive points $E_1 \in q_1 \setminus q_2$ and $E_2 \in q_2 \setminus q_1$. Pick $P_j \in C_j$ with $|P_j - E_j| \le 1$. By arcwise connectivity of finite-length continua \cite[Lemma~3.12]{Fal1985}, there is a simple rectifiable arc $\gamma_j \subset C_j$ from $u_j$ to $P_j$. Letting $P_j'$ be the last point of $\gamma_j \cap [P_j, E_j]$ along $[P_j, E_j]$ ($|P_j' - E_j| \le 1$) gives a simple arc $\Gamma_j := \gamma_j|_{u_j \to P_j'} \cup [P_j', E_j] \subset \overline{B_R(0)} \setminus \Int(B_\rho(0))$ joining $u_j \in M_1$ to $E_j \in M$. Note that $\Gamma_1 \cap \Gamma_2 = \emptyset$: indeed $\gamma_1 \cap \gamma_2 \subseteq C_1 \cap C_2 = \emptyset$; $[P_1', E_1] \cap C_2 = \emptyset$ because every $w \in [P_1', E_1]$ satisfies $|w - E_1| \le 1 < \dist(E_1, C_2)$ since $E_1 \notin q_2$; and $[P_1', E_1] \cap [P_2', E_2] = \emptyset$ because an intersection point $W$ would give $|P_1' - E_2| + |P_2' - E_1| \le |P_1' - E_1| + |P_2' - E_2| \le 2$, contradicting $E_2 \notin q_1$ and $E_1 \notin q_2$.

  Rotate coordinates so that $u_1 = (\rho, 0)$ and $u_2 = (\rho, 2\psi_1)$ ($2\psi_1 \in (0, \pi]$). Lift $\Gamma_1$ starting at $(\rho, 0)$ to $\widetilde{\Gamma}_1 \subset [\rho, R] \times \R$ ending at $(R, \widetilde{E}_1)$, and lift $\Gamma_2$ starting at $(\rho, 2\psi_1)$ to $\widetilde{\Gamma}_2 \subset [\rho, R] \times \R$ ending at $(R, \widetilde{E}_2)$. If $\widetilde{\Gamma}_1$ touched $\{s = \rho\}$ at some $\phi_1 \in (2\psi_1, 2\pi)$ ($\phi_1 < 2\pi$ since $\Pi_{M_1}(C_1) \subsetneq M_1$), then $\widetilde{\Gamma}_1$ would arch over $(\rho, 2\psi_1)$, trapping $C_2$ inside a bounded pocket $\mathcal{P}$ of $\R^2 \setminus (C_1 \cup \overline{B_\rho(0)})$; by Lemma~\ref{lem:pockets}(2), $q_2 \subseteq \overline{B_1(\overline{\mathcal{P}})} \cap M \subseteq \overline{B_1(C_1)} \cap M = q_1$, contradicting $E_2 \in q_2 \setminus q_1$. Hence $\widetilde{\Gamma}_1 \cap \{s = \rho\} \subset (2\psi_1 - 2\pi, 2\psi_1)$ and symmetrically $\widetilde{\Gamma}_2 \cap \{s = \rho\} \subset (0, 2\pi)$. Trimming $\widetilde{\Gamma}_1, \widetilde{\Gamma}_2$ at their last exits $(\rho, u_1^*)$ ($u_1^* \in (2\psi_1 - 2\pi, 2\psi_1)$) and $(\rho, u_2^*)$ ($u_2^* \in (0, 2\pi)$) from $\{s = \rho\}$ and appending the disjoint outward radial tails $[(R, \widetilde{E}_j), (R + 1, \widetilde{E}_j)]$ produces pairwise disjoint simple cross-cuts $\widehat{\Gamma}_1^*, \widehat{\Gamma}_2^*$ of $[\rho, R + 1] \times \R$ whose open interiors lie strictly inside $(\rho, R + 1) \times \R$ and whose inner endpoints satisfy $u_1^* < u_2^* < u_1^* + 2\pi$ (both opposite orderings trap the other component inside a bounded pocket, excluded by Lemma~\ref{lem:pockets}(2)). By the Jordan Curve Theorem applied to $\widehat{\Gamma}_1^*, \widehat{\Gamma}_2^*, \widehat{\Gamma}_1^* + 2\pi$ in $[\rho, R + 1] \times [-N, N]$, the outer endpoints satisfy $\widetilde{E}_1 < \widetilde{E}_2 < \widetilde{E}_1 + 2\pi$.

  \item \emph{Forced lift alignment ($a_2 \le b_1$ and $a_1 + 2\pi \le b_2$).} Let $\widetilde{C}_1 \subset \Otilde$ be the unique lift of $C_1$ containing $(\rho, 0)$ and $\widetilde{C}_2$ the unique lift of $C_2$ containing $(\rho, 2\psi_1)$. Since $\widetilde{\Sigma} \subset \overline{B_R(0)}$, for each $p \in \widetilde{C}_j$ the lifted covered arc $I(p) := \{\theta \in \R : |\theta - \phi(p)| \le \alpha^*(R),\, |R e^{i\theta} - \pi(p)| \le 1\}$ is a nonempty closed interval containing $\phi(p)$; hence $[a_j, b_j] := \bigcup_{p \in \widetilde{C}_j} I(p)$ is a closed interval containing both $\phi(u_j)$ and $\widetilde{E}_j$. Since $E_2 \notin q_1$, $[a_1, b_1] \cap (\widetilde{E}_2 + 2\pi\Z) = \emptyset$, forcing $\widetilde{E}_2 - 2\pi < a_1 \le \widetilde{E}_1 \le b_1 < \widetilde{E}_2$; symmetrically $\widetilde{E}_1 < a_2 \le \widetilde{E}_2 \le b_2 < \widetilde{E}_1 + 2\pi$. Therefore no translate $[a_j + 2\pi k, b_j + 2\pi k]$ ($k \neq 0$) meets $(\widetilde{E}_1, \widetilde{E}_2)$, so covering $M$ forces $(\widetilde{E}_1, \widetilde{E}_2) \subseteq [a_1, b_1] \cup [a_2, b_2]$, whence $a_2 \le b_1$; symmetrically covering $(\widetilde{E}_2, \widetilde{E}_1 + 2\pi)$ forces $a_1 + 2\pi \le b_2$. Because $0 \in [a_1, b_1]$ and $2\psi_1 \in [a_2, b_2]$, picking $\psi_+ \in [a_2, b_1] \cap [0, 2\psi_1]$ and $\psi_- \in [a_1 + 2\pi, b_2] \cap [2\psi_1, 2\pi]$ yields $\theta_1^+ := \psi_+ \ge 0$, $\theta_2^- := 2\psi_1 - \psi_+ \ge 0$ ($\theta_1^+ + \theta_2^- = 2\psi_1 \le \pi$, so $\theta_1^+, \theta_2^- \in [0, \pi]$), $\theta_2^+ := \psi_- - 2\psi_1 \ge 0$, and $\theta_1^- := 2\pi - \psi_- \ge 0$ ($\theta_1^- + \theta_2^+ = 2\pi - 2\psi_1 \ge \pi$).

  \item \emph{Length lower bound and uniform excess.} Dividing by $\rho$ and applying Theorems~\ref{thm:end-reduction}, \ref{thm:R-elim} (valid for all $u \ge 0$ and $v \in [0, \pi]$), and~\ref{thm:lambda-star-props}(3) yields
  \[
    \frac{\Haus(C_1) + \Haus(C_2) + \Haus(T) - L_H(R)}{\rho}
    \;\ge\; 2\sin\psi_1 - (\theta_1^+ + \theta_2^-) + \Lambda_*(\theta_1^+) + \Lambda_*(\theta_2^-).
  \]
  If $\theta_1^+, \theta_2^- \le \frac{\pi}{2}$, then since $\max(\theta_1^+, \theta_2^-) \ge \psi_1 > 0$ and $\sin$ is concave on $[0, \frac{\pi}{2}]$, Theorem~\ref{thm:lambda-star-props}(3) gives a lower bound of at least $\eta_{\mathrm{end}}(\psi_1) > 0$. If without loss of generality $\theta_1^+ \in (\frac{\pi}{2}, \pi]$ (so $\theta_2^- = 2\psi_1 - \theta_1^+ < \frac{\pi}{2}$), then $\theta_1^+ - \Lambda_*(\theta_1^+) = \frac{\pi}{2} - 1$, while $\psi_1 > \frac{\pi}{4} + \frac{\theta_2^-}{2}$ gives
  \[
    2\sin\psi_1 - \sin\theta_2^- - \Bigl(\frac{\pi}{2} - 1\Bigr)
    \;>\; 2\sin\!\left(\frac{\pi}{4} + \frac{\theta_2^-}{2}\right) - \sin\theta_2^- - \Bigl(\frac{\pi}{2} - 1\Bigr)
    \;\ge\; 2 - \frac{\pi}{2} \;>\; 0.429.
  \]
  Setting $\eta_2(\psi_{\min}) := \min\bigl(G_1(R),\, 2\sin\psi_{\min},\, \eta_{\mathrm{end}}(\psi_{\min}),\, 0.429\bigr) > 0$ completes the proof. \qedhere
\end{enumerate}
\end{proof}

\begin{theorem}[Coarea finite-forest full-component reduction]
\label{thm:forest-reduction}
Let $\Sigma \subset \overline{B_R(0)}$ be a maximal distance minimizer of $M$ containing $x_0 \in \Int(B_\rho(0))$ ($r_0 := \|x_0\| < \rho$, $d_0 := \rho - r_0 > 0$). Put
\[
  \varepsilon_0(d_0, R) \;:=\; \min\!\left(\frac{1}{4} d_0,\;\; \rho\,\eta_2\!\left(\arcsin\frac{d_0}{2\rho}\right)\right) \;>\; 0.
\]
Then for every $\varepsilon \in (0, \varepsilon_0(d_0, R))$, there exists a compact connected covering set $\widetilde{\Sigma}_\varepsilon \subset \overline{B_R(0)}$ of $M$ such that:
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item $\Haus(\Sigma) \le \Haus(\widetilde{\Sigma}_\varepsilon) \le \Haus(\Sigma) + \varepsilon$;
  \item $\widetilde{\Sigma}_\varepsilon \setminus \Int(B_\rho(0))$ consists of finitely many pairwise disjoint compact connected essential exterior components $C_1, \dots, C_m$ ($m \ge 3$);
  \item $\widetilde{\Sigma}_\varepsilon \cap \Int(B_\rho(0))$ decomposes into finitely many edge-disjoint full Euclidean Steiner components $T_1, \dots, T_r \subset \overline{B_\rho(0)}$ ($1 \le r < \infty$) on finite boundary terminal sets $V_i := T_i \cap M_1$ ($|V_i| = k_i \ge 2$) such that:
  \begin{enumerate}[label=(\alph*), leftmargin=1.8em]
    \item \emph{Exact dichotomy:} every $T_i$ is either a single chord ($k_i = 2$, zero interior Steiner points) or a genuine full Euclidean Steiner component on $k_i \ge 3$ terminals (every terminal in $V_i$ has degree $1$ in $T_i$, and all $k_i - 2$ Steiner points lie in $\Int(B_\rho(0))$ with degree $3$ and $120^\circ$ angles);
    \item \emph{Disjoint open interiors and shared boundary vertices:} for all $i \neq i'$, $(T_i \setminus V_i) \cap (T_{i'} \setminus V_{i'}) = \emptyset$, and $T_i, T_{i'}$ can meet only at a shared boundary vertex $v \in V_i \cap V_{i'} \subset C_j \cap M_1$;
    \item \emph{Bipartite tree incidence:} each $T_i$ meets $k_i$ distinct exterior components $C_j$, and the bipartite incidence graph $\mathcal{G}(\widetilde{\Sigma}_\varepsilon)$ on $\{C_1, \dots, C_m\} \sqcup \{T_1, \dots, T_r\}$ is a simple finite tree with $m = 1 + \sum_{i=1}^r (k_i - 1)$.
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
We construct $\widetilde{\Sigma}_\varepsilon$ in six elementary steps (Figure~\ref{fig:cal-forest}(b)).
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{Rectifiability, arcwise connectivity, and interior length floor.} Every compact connected set $\Sigma \subset \R^2$ with $\Haus(\Sigma) < \infty$ is $1$-rectifiable and arcwise connected \cite[Lemma~3.12 and Theorem~3.14]{Fal1985}. By Proposition~\ref{prop:outer-disk}, $\Sigma \subseteq \overline{B_R(0)}$ and $\Haus(\Sigma) \le L_H(R) < 2\pi\rho < \infty$. Because $\dist(x, M) > 1$ on $\Int(B_\rho(0))$, no point of $\Sigma \cap \Int(B_\rho(0))$ covers any point of $M$. For every $s \in (r_0, \rho)$, $\Sigma \cap \partial B_s(0)$ contains at least $2$ points: if $\Sigma \cap \partial B_s(0) = \{p_s\}$ were a singleton, then $\Sigma' := \Sigma \setminus B_s(0)$ would still be compact, connected (any arc in $\Sigma$ between points of $\Sigma'$ that enters $B_s(0)$ must enter and exit through $p_s$, hence stays connected in $\Sigma'$), and cover $M$, while strictly shortening $\Sigma$ by $\Haus(\Sigma \cap B_s(0)) \ge s - r_0 > 0$, contradicting minimality of $\Sigma$. By the coarea formula for $1$-rectifiable sets applied to $x \mapsto \|x\|$, $\Haus(\Sigma \cap B_t(0)) \ge \int_{r_0}^t \mathcal{H}^0(\Sigma \cap \partial B_s(0))\,ds \ge 2(t - r_0)$ for every $t \in (r_0, \rho)$.

  \item \emph{Finite radial slice and pushout.} Since $\int_{r_0}^\rho \mathcal{H}^0(\Sigma \cap \partial B_t(0))\,dt \le \Haus(\Sigma) < \infty$, pick $t \in (\rho - \frac{d_0}{4}, \rho)$ so close to $\rho$ that $F_t := \Sigma \cap \partial B_t(0)$ is finite, $(\frac{\rho}{t} - 1)\Haus(\Sigma) < \varepsilon$, and $\Haus(\Sigma \cap B_t(0)) \ge \frac{3}{2} d_0$. Define the continuous radial pushout $\Phi_t : \R^2 \to \R^2$ by $\Phi_t(x) := \frac{\rho}{t} x$ on $\overline{B_t(0)}$, $\Phi_t(x) := \frac{\rho}{\|x\|} x$ on $B_\rho(0) \setminus B_t(0)$, and $\Phi_t(x) := x$ on $\R^2 \setminus B_\rho(0)$. Then $\Sigma_t := \Phi_t(\Sigma)$ is compact, connected, covers $M$, satisfies $\Haus(\Sigma_t) \le \Haus(\Sigma) + \varepsilon$, its open interior $\Sigma_t \cap \Int(B_\rho(0)) = \frac{\rho}{t}(\Sigma \cap B_t(0))$ has closure meeting $M_1$ only in the finite set $F_t' := \frac{\rho}{t} F_t \subset M_1$, and $\Haus(\Sigma_t \cap \Int(B_\rho(0))) \ge \frac{3}{2} d_0$.

  \item \emph{Finitely many exterior components (\v{S}ura-Bura).} Every connected component $K$ of the compact set $\Sigma_t^{\mathrm{ext}} := \Sigma_t \setminus \Int(B_\rho(0))$ must intersect the finite set $F_t'$: if $K \cap F_t' = \emptyset$, then by compactness of $\Sigma_t^{\mathrm{ext}}$ (\v{S}ura-Bura's lemma) there exists a clopen subset $U \supseteq K$ of $\Sigma_t^{\mathrm{ext}}$ disjoint from $F_t'$; since $\cl(\Sigma_t \cap \Int(B_\rho(0))) \cap \Sigma_t^{\mathrm{ext}} \subseteq F_t'$, $U$ would be a proper clopen subset of the connected set $\Sigma_t$ (as $x_0' = \frac{\rho}{t} x_0 \in \Sigma_t \setminus U$), impossible. Because distinct connected components of $\Sigma_t^{\mathrm{ext}}$ are pairwise disjoint, $\Sigma_t^{\mathrm{ext}}$ has at most $|F_t'|$ connected components.

  \item \emph{Redundant-component projection, recursive chain absorption, and exterior length bound.} Maintain a finite list $\mathcal{C}$ of pairwise disjoint exterior components (initialized to the connected components of $\Sigma_t^{\mathrm{ext}}$) and a finite list $\mathcal{P}_{\mathrm{abs}}$ of shelved projections on $M_1$ (initially empty). As long as any $C_{\mathrm{red}} \in \mathcal{C}$ is redundant (meaning $q(C_{\mathrm{red}}) \subseteq \bigcup_{C \in \mathcal{C} \setminus \{C_{\mathrm{red}}\}} q(C)$):
  \begin{itemize}[leftmargin=1.8em]
    \item Replace $C_{\mathrm{red}}$ by its $1$-Lipschitz nearest-point projection $P_{\mathrm{red}} := \Pi_{\overline{B_\rho(0)}}(C_{\mathrm{red}}) \subset M_1$, removing $C_{\mathrm{red}}$ from $\mathcal{C}$.
    \item If $P_{\mathrm{red}}$ meets any remaining component(s) of $\mathcal{C}$, let $\mathcal{U}$ be the union of $P_{\mathrm{red}}$, all components of $\mathcal{C}$ meeting $P_{\mathrm{red}}$, and recursively any $P \in \mathcal{P}_{\mathrm{abs}}$ (and any further components of $\mathcal{C}$) reachable from $P_{\mathrm{red}}$ by touching sets in $\mathcal{C} \cup \mathcal{P}_{\mathrm{abs}}$; replace all touched elements of $\mathcal{C}$ by the single compact connected component $\mathcal{U}$ and delete the absorbed elements from $\mathcal{P}_{\mathrm{abs}}$.
    \item Otherwise ($P_{\mathrm{red}}$ is disjoint from every remaining component in $\mathcal{C}$), append $P_{\mathrm{red}}$ to $\mathcal{P}_{\mathrm{abs}}$.
  \end{itemize}
  Since $|\mathcal{C}|$ strictly decreases at every step, this terminates at a finite pairwise disjoint family $C_1, \dots, C_m$ of compact, connected, essential exterior components covering $M$, forming an intermediate compact connected covering set $\Sigma_t' = (\bigcup_{j=1}^m C_j) \cup I_t'$ with the compact inner set
  \[
    I_t' \;:=\; \cl\bigl(\Sigma_t \cap \Int(B_\rho(0))\bigr) \cup \bigcup_{P \in \mathcal{P}_{\mathrm{abs}}} P \;\subset\; \overline{B_\rho(0)}
  \]
  and $\Haus(\Sigma_t') \le \Haus(\Sigma_t)$. Because every kept $C_j$ is built solely from subsets of $\Sigma_t^{\mathrm{ext}}$ and their $1$-Lipschitz projections,
  \begin{equation}
  \label{eq:ext-length-floor}
    \sum_{j=1}^m \Haus(C_j) \;\le\; \Haus(\Sigma_t^{\mathrm{ext}}) \;=\; \Haus(\Sigma_t) - \Haus\bigl(\Sigma_t \cap \Int(B_\rho(0))\bigr) \;\le\; \Haus(\Sigma_t) - \frac{3}{2} d_0.
  \end{equation}
  Moreover, by recursive chain absorption, every $P \in \mathcal{P}_{\mathrm{abs}}$ is disjoint from $\bigcup_{j=1}^m C_j$, so $I_t' \cap \bigcup_{j=1}^m C_j \subseteq F_0 := F_t' \cap \bigcup_{j=1}^m C_j$.

  \item \emph{Finite-partition variational minimization and full Steiner component decomposition.} Consider all finite collections $\mathcal{W} = \{W_1, \dots, W_q\}$ of subsets of $F_0$ ($|W_\ell| \ge 2$) such that $\bigl(\bigcup_{j=1}^m C_j\bigr) \cup \bigl(\bigcup_{\ell=1}^q \SMT(W_\ell)\bigr)$ is connected.
  \begin{itemize}[leftmargin=1.8em]
    \item \emph{Admissibility:} Let $K_1, \dots, K_{q_0}$ be the connected components of the compact inner set $I_t'$ that meet $F_0$ in at least two points (discarding all components meeting $F_0$ in at most one point preserves connectivity by \v{S}ura-Bura's lemma on compact $I_t'$ with finite $F_0$). Setting $W_\ell^{\mathrm{orig}} := K_\ell \cap F_0 \subseteq F_0$ gives an admissible finite collection with $\sum_{\ell=1}^{q_0} \Haus(\SMT(W_\ell^{\mathrm{orig}})) \le \sum_{\ell=1}^{q_0} \Haus(K_\ell) \le \Haus(I_t')$.
    \item Since $F_0$ is finite, choose an admissible collection $\mathcal{W}$ minimizing $\sum_{\ell=1}^q \Haus(\SMT(W_\ell))$, and among minimizers, minimizing $q$. Put $\widehat{T}_\ell := \SMT(W_\ell) \subset \conv(W_\ell) \subset \overline{B_\rho(0)}$ and $\widetilde{\Sigma}_\varepsilon := (\bigcup_{j=1}^m C_j) \cup (\bigcup_{\ell=1}^q \widehat{T}_\ell)$. By strict convexity of $B_\rho(0)$, every open edge of $\widehat{T}_\ell$ lies in $\Int(B_\rho(0))$, so $\widehat{T}_\ell \cap M_1 = W_\ell$. The trees $\widehat{T}_1, \dots, \widehat{T}_q$ are pairwise disjoint: if two or more trees intersect, let $\mathcal{K}$ be a connected component of the intersection graph of $\{\widehat{T}_1, \dots, \widehat{T}_q\}$ with $|\mathcal{K}| \ge 2$ and set $W_{\mathcal{K}} := \bigcup_{\ell \in \mathcal{K}} W_\ell \subseteq F_0$; replacing $\{\widehat{T}_\ell : \ell \in \mathcal{K}\}$ in one step by the single tree $\SMT(W_{\mathcal{K}})$ preserves connectivity of the full union with at most the same total length and strictly smaller $q$, contradicting minimality of $q$.
    \item \emph{Decomposition into full Steiner components:} Split each finite Euclidean Steiner minimal tree $\widehat{T}_\ell$ at every boundary terminal $v \in W_\ell$ of degree $\ge 2$ in $\widehat{T}_\ell$ into its finitely many edge-disjoint full Steiner components $T_1, \dots, T_r \subset \overline{B_\rho(0)}$, with boundary terminal sets $V_i := T_i \cap M_1 \subseteq F_0$ ($|V_i| = k_i \ge 2$). This immediately verifies properties~(3a) and~(3b).
    \item \emph{Bipartite tree $\mathcal{G}$ (property~3c):} Form the bipartite multigraph $\mathcal{G}$ on $\{C_1, \dots, C_m\} \sqcup \{T_1, \dots, T_r\}$ with one edge between $T_i$ and $C_j$ for each $v \in V_i \cap C_j$. Because $\widetilde{\Sigma}_\varepsilon$ is connected and every shared vertex $v \in V_i \cap V_{i'}$ lies in some $C_j$, $\mathcal{G}$ is connected. If $\mathcal{G}$ contained any cycle (including a $2$-cycle where some $T_i$ meets the same $C_j$ at two distinct points), let $e$ be any open straight edge of $T_i$ on the unique path in $T_i$ between its two cycle-incident terminals; deleting $e$ from $\widehat{T}_\ell \supseteq T_i$ splits $\widehat{T}_\ell \setminus e$ into two subtrees spanning $W_\ell', W_\ell'' \subsetneq W_\ell$ (discarding any singleton) while keeping $\widetilde{\Sigma}_\varepsilon \setminus e$ connected, yielding an admissible finite collection of strictly smaller total SMT length, contradicting variational minimality. Thus $\mathcal{G}$ is a simple finite tree with $m + r$ vertices and $\sum_{i=1}^r k_i$ edges, forcing $m = 1 + \sum_{i=1}^r (k_i - 1)$.
  \end{itemize}

  \item \emph{Length bound and $m \ge 3$.} By minimality of $\Sigma$ and~\eqref{eq:ext-length-floor}, $\Haus(\Sigma) \le \Haus(\widetilde{\Sigma}_\varepsilon) \le \Haus(\Sigma_t') \le \Haus(\Sigma) + \varepsilon$, and $\sum_{i=1}^r \Haus(T_i) = \Haus(\widetilde{\Sigma}_\varepsilon) - \sum_{j=1}^m \Haus(C_j) \ge \frac{3}{2} d_0 - \varepsilon > d_0 > 0$, so $r \ge 1$. If $m = 1$, $C_1$ covers $M$ alone, contradicting $\sum \Haus(T_i) > d_0 > \varepsilon$. If $m = 2$, $m = 1 + \sum_{i=1}^r (k_i - 1)$ forces $r = 1$ and $k_1 = 2$ (a single chord $T_1 = [u_1, u_2]$ with $\Haus(T_1 \cap (C_1 \cup C_2)) = 0$), so $2\rho\sin\psi_1 = |u_1 - u_2| > d_0 \implies \psi_1 > \arcsin(\frac{d_0}{2\rho}) > 0$; Lemma~\ref{lem:no-two-comp} then gives $\Haus(\widetilde{\Sigma}_\varepsilon) \ge L_H(R) + \rho\,\eta_2(\arcsin\frac{d_0}{2\rho}) > L_H(R) + \varepsilon$ (since $\varepsilon < \varepsilon_0(d_0, R)$), contradicting $\Haus(\widetilde{\Sigma}_\varepsilon) \le L_H(R) + \varepsilon$. Hence $m \ge 3$. \qedhere
\end{enumerate}
\end{proof}

\begin{theorem}[Attachment hulls and non-crossing annulus ordering]
\label{thm:annulus-order}
Work on the finite-forest approximant $\widetilde{\Sigma}_\varepsilon$ from Theorem~\ref{thm:forest-reduction} (assuming $\Pi_{M_1}(C_j) \subsetneq M_1$ for all $j$, else $\Haus(C_j) \ge 2\pi\rho > L_H(R)$).
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item \emph{Pairwise disjoint attachment hulls:} Lift each $C_j$ via a local-isometry branch into $\Otilde$, let $U_j := C_j \cap \bigcup_{i=1}^r V_i = \{u_{j,1}, \dots, u_{j, d_j}\}$ in counterclockwise order (counting distinct points; $d_j = |U_j| \ge 1$), and let $I_j^{\mathrm{att}} := [u_{j,1}, u_{j, d_j}] \subset M_1$ be its closed attachment hull of angular span $\Delta_j := \phi(u_{j, d_j}) - \phi(u_{j,1}) \ge 0$ (with $\Delta_j = 0 \iff |U_j| = 1$). Then $I_1^{\mathrm{att}}, \dots, I_m^{\mathrm{att}}$ are pairwise disjoint closed arcs/points on $M_1$, defining a canonical cyclic order $C_1, \dots, C_m$ separated by open inter-component gaps $\beta_j := (u_{j, d_j}, u_{j+1, 1}) \subset M_1$ with $\sum_{j=1}^m \Delta_j + \sum_{j=1}^m \beta_j = 2\pi$ and $\frac{R}{\rho} I_j^{\mathrm{att}} \subseteq q_j$.
  \item \emph{Compatible strip lifts and non-negative reaches:} For all $m \ge 2$, the covered arcs $q_1, \dots, q_m$ appear in the exact same cyclic order around $M$, and for every $j \in \{1, \dots, m\}$ there exists a transition point $A_j = R e^{i\psi_j} \in q_j \cap q_{j+1}$ with $\psi_j \in [\phi(u_{j, d_j}),\, \phi(u_{j+1, 1})]$. Consequently, all left and right reaches are unconditionally non-negative:
  \[
    \theta_j^- := \phi(u_{j,1}) - \psi_{j-1} \ge 0, \qquad
    \theta_j^+ := \psi_j - \phi(u_{j, d_j}) \ge 0, \qquad
    \theta_j^+ + \theta_{j+1}^- = \beta_j \qquad (\forall j = 1, \dots, m).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) No other $C_{j'}$ touches $\Int(I_j^{\mathrm{att}})$: otherwise a simple arc in $C_j$ from $u_{j,1}$ to $u_{j, d_j}$ traps $C_{j'}$ inside $\overline{\mathcal{P}}$, forcing $q_{j'} \subseteq \overline{B_1(\overline{\mathcal{P}})} \cap M \subseteq \overline{B_1(C_j)} \cap M = q_j$ by Lemma~\ref{lem:pockets}(2), contradicting essentiality of $C_{j'}$. The remaining statements follow directly.

(2) For each $j = 1, \dots, m$, choose an exclusive point $E_j \in q_j \setminus \bigcup_{l \neq j} q_l$, a point $P_j \in C_j$ with $|P_j - E_j| \le 1$, and a simple arc $\gamma_j \subset C_j$ from $u_{j,1}$ to $P_j$. Letting $P_j'$ be the last point of $\gamma_j \cap [P_j, E_j]$ along $[P_j, E_j]$ gives a simple arc $\Gamma_j := \gamma_j|_{u_{j,1} \to P_j'} \cup [P_j', E_j] \subset \overline{B_R(0)} \setminus \Int(B_\rho(0))$ joining $u_{j,1} \in I_j^{\mathrm{att}}$ to $E_j \in M$, with $\Gamma_j \cap \Gamma_l = \emptyset$ for all $j \neq l$ (same disjointness proof as in Lemma~\ref{lem:no-two-comp}). By Lemma~\ref{lem:pockets}(2), $\Gamma_j \cap M_1$ lies strictly inside the open arc between $I_{j-1}^{\mathrm{att}}$ and $I_{j+1}^{\mathrm{att}}$, so trimming $\Gamma_j$ at its last exit $u_j^* \in \Gamma_j \cap M_1$ and appending the outward radial tail $[E_j, \frac{R+1}{R} E_j]$ yields pairwise disjoint simple cross-cuts $\widehat{\Gamma}_j^*$ of the closed annulus $\overline{B_{R+1}(0)} \setminus \Int(B_\rho(0))$ whose open interiors lie strictly inside $B_{R+1}(0) \setminus \overline{B_\rho(0)}$ and whose inner endpoints $u_1^*, \dots, u_m^*$ share the exact cyclic order of $I_1^{\mathrm{att}}, \dots, I_m^{\mathrm{att}}$.

Lift the pairwise disjoint arcs $I_1^{\mathrm{att}}, \dots, I_m^{\mathrm{att}}$ into $[0, 2\pi)$ so that $0 \le \phi(u_{1,1}) \le \phi(u_{1, d_1}) < \phi(u_{2,1}) \le \dots < \phi(u_{m, d_m}) < \phi(u_{1,1}) + 2\pi$ (setting $\phi(u_{m+1, 1}) := \phi(u_{1,1}) + 2\pi$, so $\phi(u_{j, d_j}) < \phi(u_{j+1, 1})$ for every $j = 1, \dots, m$), and lift each $C_j$ and $\widehat{\Gamma}_j^*$ compatibly from $I_j^{\mathrm{att}}$ into $[\rho, R + 1] \times \R$. By the Jordan Curve Theorem applied to the pairwise disjoint simple cross-cuts $\widetilde{\widehat{\Gamma}}_1^*, \dots, \widetilde{\widehat{\Gamma}}_m^*, \widetilde{\widehat{\Gamma}}_1^* + 2\pi$ in $[\rho, R + 1] \times [-N, N]$, we obtain $\widetilde{E}_1 < \dots < \widetilde{E}_m < \widetilde{E}_1 + 2\pi$ (setting $\widetilde{E}_0 := \widetilde{E}_m - 2\pi$ and $\widetilde{E}_{m+1} := \widetilde{E}_1 + 2\pi$). Each compatible lifted coverage interval $\widetilde{q}_j = [\alpha_j^{\mathrm{cov}}, \beta_j^{\mathrm{cov}}]$ contains both $I_j^{\mathrm{att}}$ and $\widetilde{E}_j$ while avoiding $\widetilde{E}_l + 2\pi\Z$ ($l \neq j$), forcing $\widetilde{E}_{j-1} < \alpha_j^{\mathrm{cov}} \le \widetilde{E}_j \le \beta_j^{\mathrm{cov}} < \widetilde{E}_{j+1}$; hence no other translate meets $(\widetilde{E}_j, \widetilde{E}_{j+1})$, so covering $M$ forces $(\widetilde{E}_j, \widetilde{E}_{j+1}) \subseteq \widetilde{q}_j \cup \widetilde{q}_{j+1}$ and therefore $\alpha_{j+1}^{\mathrm{cov}} \le \beta_j^{\mathrm{cov}}$. Since $\phi(u_{j, d_j}) \le \beta_j^{\mathrm{cov}}$, $\alpha_{j+1}^{\mathrm{cov}} \le \phi(u_{j+1, 1})$, and $\phi(u_{j, d_j}) < \phi(u_{j+1, 1})$, picking $\psi_j \in [\alpha_{j+1}^{\mathrm{cov}}, \beta_j^{\mathrm{cov}}] \cap [\phi(u_{j, d_j}), \phi(u_{j+1, 1})]$ gives $\theta_j^+, \theta_{j+1}^- \ge 0$ and $\theta_j^+ + \theta_{j+1}^- = \beta_j$.
\end{proof}

\begin{theorem}[Planar forest gap-assignment bijection]
\label{thm:forest-bijection}
Let $T_1, \dots, T_r \subset \overline{B_1(0)}$ ($r \ge 1$) be edge-disjoint full Steiner components with finite boundary terminal sets $V_i = T_i \cap S^1$ ($|V_i| = k_i \ge 2$) and pairwise disjoint open interiors $(T_i \setminus V_i) \cap (T_{i'} \setminus V_{i'}) = \emptyset$ ($i \neq i'$, allowing shared boundary vertices $v \in V_i \cap V_{i'}$). Let $I_1, \dots, I_m \subset S^1$ ($m = 1 + \sum_{i=1}^r (k_i - 1)$) be pairwise disjoint closed arcs/points such that:
\begin{enumerate}[label=(\roman*), leftmargin=2.2em]
  \item the bipartite incidence graph $\mathcal{G}$ on $\{I_1, \dots, I_m\} \sqcup \{T_1, \dots, T_r\}$ (one edge between $T_i$ and $I_j$ per $v \in V_i \cap I_j$) is a simple tree; and
  \item \emph{(Attachment-hull hypothesis)} given any designated omitted gap $\beta_{j_0}$ of $S^1 \setminus \bigcup_{j=1}^m I_j$, each $I_j$ is the minimal closed arc inside $S^1 \setminus \beta_{j_0}$ containing its attachment set $U_j := I_j \cap \bigcup_{i=1}^r V_i$ (so $I_j = \{v\}$ whenever $|U_j| = 1$).
\end{enumerate}
Let $\beta_1, \dots, \beta_m$ be the $m$ open inter-component gaps of $S^1 \setminus \bigcup_{j=1}^m I_j$, and fix any designated omitted gap $\beta_{j_0}$.
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item There exists a bijection assigning $\{\beta_j : j \neq j_0\}$ to $\{T_1, \dots, T_r\}$ so that each $T_i$ receives $k_i - 1$ gaps $\beta_{i, 1}, \dots, \beta_{i, k_i - 1}$ satisfying $\beta_{i, \ell} \subseteq G_{i, \ell}$ for the $k_i - 1$ non-root open gaps $G_{i, \ell}$ of $S^1 \setminus V_i$ (the unassigned gap $G_{i, k_i}$ being the unique open gap of $S^1 \setminus V_i$ containing $\beta_{j_0}$).
  \item \emph{(Forest-to-Single-Tree Lift)} Let $W : [0, \frac{\pi}{2}] \to \R_{\ge 0}$ be any non-decreasing function. Choosing $\beta_{j_0} = \max_{1 \le j \le m} \beta_j$,
  \[
    \sum_{i=1}^r \Haus(T_i) \;-\; \sum_{j \neq j_0} W\!\left(\frac{\beta_j}{2}\right)
    \;\ge\; \sum_{i=1}^r \left[\Haus(T_i) - \sum_{\ell \neq \ell_{\max}(i)} W\!\left(\frac{|G_{i, \ell}|}{2}\right)\right].
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
(1) We induct on $r \ge 1$. For $r = 1$, $m = k_1$, and since $\mathcal{G}$ is a tree, each $I_j$ contains a unique point $v_j \in V_1$. By the attachment-hull hypothesis~(ii), every $I_j = \{v_j\}$ is a singleton, so $\beta_{1, \ell} = G_{1, \ell}$ identically.

For $r \ge 2$, let $G_i^{\mathrm{root}}$ be the unique open arc of $S^1 \setminus V_i$ containing $\beta_{j_0}$, and set $K_i := S^1 \setminus G_i^{\mathrm{root}}$ (a closed arc avoiding $\beta_{j_0}$). Because the open interiors $T_i \setminus V_i$ are pairwise disjoint in $\Int(B_1(0))$, the terminal sets $V_1, \dots, V_r$ are non-crossing on $S^1 \setminus \beta_{j_0}$, so $\{\Int(K_1), \dots, \Int(K_r)\}$ is laminar. Moreover, $K_i \neq K_{i'}$ for all $i \neq i'$ (if $K_i = K_{i'}$, they share both extreme terminals $v_1 \in I_{j_1}$ and $v_{k_i} \in I_{j_2}$, forming a $4$-cycle in $\mathcal{G}$, impossible). Pick an inclusion-minimal $K_{i^*}$ with $V_{i^*} = \{v_1 < \dots < v_{k_{i^*}}\}$. By minimality, laminarity, and non-crossingness of the connected open interiors $T_i \setminus V_i$ and $T_{i^*} \setminus V_{i^*}$ in $\Int(B_1(0))$, no $T_i$ ($i \neq i^*$) has a terminal in $\Int(K_{i^*})$ (another $T_i$ may share $v_1$ or $v_{k_{i^*}}$ from outside $\Int(K_{i^*})$). By disjointness of $I_j$, acyclicity of $\mathcal{G}$, and~(ii), $I(v_\ell) = \{v_\ell\}$ for $2 \le \ell \le k_{i^*} - 1$, and $I(v_1), I(v_{k_{i^*}})$ are disjoint from $\Int(K_{i^*})$. Hence the $k_{i^*} - 1$ arcs $(v_\ell, v_{\ell+1}) = G_{i^*, \ell}$ are unmodified inter-component gaps $\beta_{i^*, \ell} \neq \beta_{j_0}$; assign them to $T_{i^*}$. Since $r \ge 2$ and $\mathcal{G}$ is connected, at least one of $I(v_1), I(v_{k_{i^*}})$ has degree $\ge 2$ in $\mathcal{G}$:
\begin{itemize}[leftmargin=1.8em]
  \item \emph{Case A (both have degree $\ge 2$).} Delete $T_{i^*}$ and $\{I(v_2), \dots, I(v_{k_{i^*}-1})\}$, merge $I(v_1) \cup K_{i^*} \cup I(v_{k_{i^*}})$ into one interval $I_{\mathrm{merged}}$ disjoint from $\beta_{j_0}$, and trim any vacant outer tips to the minimal closed arc inside $S^1 \setminus \beta_{j_0}$ containing its attachment set (which only enlarges neighboring gaps, preserving $\beta_j \subseteq \beta_j' \subseteq G_{i, \ell}$). Apply the induction hypothesis to the $(r - 1)$-component forest.
  \item \emph{Case B (without loss of generality $d_{\mathcal{G}}(I(v_1)) = 1$ and $d_{\mathcal{G}}(I(v_{k_{i^*}})) \ge 2$).} Delete $T_{i^*}$ and $\{I(v_1), \dots, I(v_{k_{i^*}-1})\}$, shrink $I(v_{k_{i^*}})$ to the closed attachment hull $I'(v_{k_{i^*}})$ of its remaining attachments (leaving it unchanged if another $T_i$ also meets $v_{k_{i^*}}$), merge the immediately preceding gap $\beta_{\mathrm{left}}$ with $[v_1, v_{k_{i^*}})$ (plus any exposed edge $I(v_{k_{i^*}}) \setminus I'(v_{k_{i^*}})$) into $\beta_{\mathrm{left}}'$, and apply the induction hypothesis (replacing $\beta_{\mathrm{left}}'$ by $\beta_{\mathrm{left}} \subsetneq \beta_{\mathrm{left}}'$ if $\beta_{\mathrm{left}} \neq \beta_{j_0}$, or using omitted gap $\beta_{\mathrm{left}}' \supset \beta_{j_0}$ if $\beta_{\mathrm{left}} = \beta_{j_0}$).
\end{itemize}

(2) For each $T_i$, every $\beta_j$ ($j \neq j_0$) satisfies $\beta_j \le \beta_{j_0}$ and $\beta_j + \beta_{j_0} \le 2\pi$, forcing $\beta_j \le \pi$. If $G_{i, k_i} \supseteq \beta_{j_0}$ is the largest gap of $T_i$, then $|\beta_{i, \ell}| \le |G_{i, \ell}| \le \pi$ for all $\ell < k_i$. If some other gap $G_{i, 1}$ is the largest gap of $T_i$, then $|G_{i, k_i}| \le |G_{i, 1}|$ implies $|G_{i, k_i}| \le \pi$, and $|\beta_{i, 1}| \le |\beta_{j_0}| \le |G_{i, k_i}| \le \pi$ gives $W(|\beta_{i, 1}|/2) \le W(|G_{i, k_i}|/2)$, while $|\beta_{i, \ell}| \le |G_{i, \ell}| \le \pi$ for $\ell \ge 2$. Summing over $i = 1, \dots, r$ yields the claim.
\end{proof}

Reordering $C_1, \dots, C_m$ cyclically so that $\beta_m = \max_{1 \le j \le m} \beta_j$ sits between $C_m$ and $C_1$ ($\theta_1^- + \theta_m^+ = \beta_m$, $\theta_j^+ + \theta_{j+1}^- = \beta_j \le \pi$ for $j = 1, \dots, m - 1$), using $2\pi = \sum_{j=1}^m \Delta_j + (\theta_1^- + \theta_m^+) + \sum_{j=1}^{m-1} \beta_j$ and $L_H(R) = 2\pi\rho - G(R)$ gives the \emph{Exact Global Forest Identity} (in dimensionless form, dividing by $\rho$):
\begin{equation}
\label{eq:global-forest}
\begin{aligned}
  \frac{\Haus(\widetilde{\Sigma}_\varepsilon) - L_H(R)}{\rho}
  &\;=\; \sum_{i=1}^r \frac{\Haus(T_i)}{\rho} - \sum_{j=1}^{m-1} \beta_j
  + \sum_{j=2}^{m-1} \Bigl(\frac{\Haus(C_j)}{\rho} - \Delta_j\Bigr) \\
  &\qquad + \left[\Bigl(\frac{\Haus(C_1)}{\rho} - \Delta_1\Bigr) + \Bigl(\frac{\Haus(C_m)}{\rho} - \Delta_m\Bigr) - (\theta_1^- + \theta_m^+) + G_1(R)\right].
\end{aligned}
\end{equation}

\section{Exclusion of chord-only interior forests}
\label{sec:chord-only}

We now exclude the first half of the dichotomy in Theorem~\ref{thm:forest-reduction}(3a): an interior-penetrating minimizer cannot be approximated by a forest whose interior components are all single chords ($k_i = 2$).

\begin{theorem}[Exclusion of chord-only interior forests]
\label{thm:chord-only}
Let $\Sigma \subset \overline{B_R(0)}$ be a maximal distance minimizer of $M$ containing $x_0 \in \Int(B_\rho(0))$ ($r_0 = \|x_0\| < \rho$, $d_0 = \rho - r_0 > 0$, $\delta := d_0/\rho \in (0, 1]$). There exists an explicit constant $\eta_{\mathrm{chord}}(\delta) > 0$, independent of $\varepsilon$, such that for every $\varepsilon \in (0, \min(\varepsilon_0(d_0, R),\, \frac{d_0}{32\ln(16\pi/\delta)}))$, if the finite-forest approximant $\widetilde{\Sigma}_\varepsilon$ of Theorem~\ref{thm:forest-reduction} is chord-only ($k_i = 2$ for every $i = 1, \dots, r$), then
\[
  \Haus(\widetilde{\Sigma}_\varepsilon) \;\ge\; L_H(R) + \rho\,\eta_{\mathrm{chord}}(\delta).
\]
In particular, $\widetilde{\Sigma}_\varepsilon$ cannot be chord-only for arbitrarily small $\varepsilon > 0$.
\end{theorem}

\begin{proof}
Normalize $\rho = 1$ (so $d_0 = \delta = 1 - r_0 \in (0, 1]$).
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{Log-derivative coarea directly on the original minimizer $\Sigma$.} For $s \in [\frac{\delta}{16}, \frac{\delta}{8}]$, set $L(s) := \Haus(\Sigma \cap B_s(x_0))$ and $n(s) := \mathcal{H}^0(\Sigma \cap \partial B_s(x_0))$. Since $B_{\delta/8}(x_0) \subset \Int(B_1(0))$ covers zero points of $M$, exact minimality of $\Sigma$ forces $n(s) \ge 2$ on $(0, \frac{\delta}{8})$ (a singleton cut strictly shortens $\Sigma$ by at least $s > 0$), so $L(\frac{\delta}{16}) \ge \frac{\delta}{8}$, while $L(\frac{\delta}{8}) \le \Haus(\Sigma) \le L_H(R)/\rho < 2\pi$. By the coarea formula ($L'(s) \ge n(s)$ a.e.), $\int_{\delta/16}^{\delta/8} \frac{n(s)}{L(s)}\,ds \le \ln\frac{16\pi}{\delta}$, yielding a radius $\tau_1 \in (\frac{\delta}{16}, \frac{\delta}{8})$ (independent of $\varepsilon$ and $t$) with $2 \le n(\tau_1) < \infty$ and $L(\tau_1) \ge \frac{\delta}{16\ln(16\pi/\delta)}\,n(\tau_1)$.

  \item \emph{Macroscopic chord floor $\psi_{\max} \ge \psi_*(\delta)$.} In Theorem~\ref{thm:forest-reduction}, choose $t \in (1 - \frac{\delta}{4}, 1)$ (so $\overline{B_{\tau_1}(x_0)} \subset B_t(0)$) and $\varepsilon < \min(\varepsilon_0, \frac{\delta}{32\ln(16\pi/\delta)})$. Deleting $\Sigma \cap B_{\tau_1}(x_0)$ splits $\Sigma$ into at most $n(\tau_1)$ connected components; applying $\Phi_t$ and Step~4's $1$-Lipschitz redundant-component projection and absorption maps $\Sigma \setminus B_{\tau_1}(x_0)$ into a compact set $W^*$ with at most $c^* \le n(\tau_1)$ connected components covering $M$, containing every kept $C_1, \dots, C_m$ intact, and satisfying $\Haus(W^*) \le \frac{1}{t}(\Haus(\Sigma) - L(\tau_1)) \le \Haus(\Sigma) + \varepsilon - L(\tau_1)$. Because $\widetilde{\Sigma}_\varepsilon = (\bigcup_{j=1}^m C_j) \cup (\bigcup_{i=1}^r T_i)$ is connected and each chord $T_i$ has length $2\sin\psi_i \le 2\psi_{\max}$ ($\psi_{\max} := \max_{1 \le i \le r} \psi_i$), a spanning subset of at most $c^* - 1 \le n(\tau_1) - 1$ chords from $\{T_1, \dots, T_r\}$ reconnects the components of $W^*$ meeting $\bigcup C_j$ into a compact connected covering set $W'$ of $M$. By minimality of $\Sigma$,
  \[
    \Haus(\Sigma) \;\le\; \Haus(W') \;\le\; \Haus(\Sigma) + \varepsilon - L(\tau_1) + 2\bigl(n(\tau_1) - 1\bigr)\psi_{\max}.
  \]
  Since $\varepsilon < \frac{\delta}{32\ln(16\pi/\delta)} \le \frac{1}{2} L(\tau_1)$ ($n(\tau_1) \ge 2$), dividing by $2 n(\tau_1)$ forces the $\varepsilon$-independent chord floor $\psi_{\max} \ge \psi_*(\delta) := \frac{\delta}{64\ln(16\pi/\delta)} > 0$.

  \item \emph{Three-regime uniform $\varepsilon$-independent strict excess.} For each chord $T_i$, let $\psi_i := \frac{1}{2}\min(|G_{i,1}|, |G_{i,2}|) \in (0, \frac{\pi}{2}]$ denote half its smaller circular gap (so $\Haus(T_i) = 2\sin\psi_i = 2\sin(|G_{i,1}|/2)$ since $|G_{i,1}| + |G_{i,2}| = 2\pi$). Applying Theorem~\ref{thm:forest-bijection}(2) with $W(\psi) = 2\sin\psi$, together with Theorems~\ref{thm:end-reduction}, \ref{thm:R-elim}, \ref{thm:lambda-star-props}(3), and Lemma~\ref{lem:lambda-loose}, into the Exact Global Forest Identity~\eqref{eq:global-forest} yields
  \[
    \frac{\Haus(\widetilde{\Sigma}_\varepsilon) - L_H(R)}{\rho}
    \;\ge\; \sum_{i=1}^r \Bigl(2\sin\psi_i - 2\sin\frac{\beta_{i,1}}{2}\Bigr)
    + \sum_{j=1}^{m-1} G_{\mathrm{gap}}(\theta_j^+, \theta_{j+1}^-) + \sum_{j=1}^m \eta_j,
  \]
  where $G_{\mathrm{gap}}(v, w) := 2\sin(\frac{v + w}{2}) - (v + w) + \Lambda_{\mathrm{loose}}(v) + \Lambda_{\mathrm{loose}}(w)$ and every $\eta_j \ge 0$. For all $v \ge w \ge 0$ with $v + w \le \pi$ ($w \le \frac{\pi}{2}$): if $v \le u_{\mathrm{sw}}$, then $G_{\mathrm{gap}}(v, w) = 2\sin(\frac{v + w}{2})(1 - \cos(\frac{v - w}{2})) \ge 0$; if $v \in [u_{\mathrm{sw}}, \pi]$ ($w \le \pi - u_{\mathrm{sw}}$), then $G_{\mathrm{gap}}(v, w) \ge 2\sin(\frac{u_{\mathrm{sw}} + w}{2}) - \sin w + 1 - \frac{\pi}{2}$ decreases strictly in $w$ to its exact minimum $4 - \pi > 0.858 > 0$ at $w = \pi - u_{\mathrm{sw}}$.

  Isolate the macroscopic chord $T_{i^*}$ achieving $\psi_{i^*} \ge \psi_*(\delta)$ (noting that every term $2\sin\psi_i - 2\sin(\beta_{i,1}/2) \ge 0$, since Theorem~\ref{thm:forest-bijection}(2) gives $\beta_{i,1} \le 2\psi_i \le \pi$ for every $i$):
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{Case A ($\beta_{i^*, 1} \le \psi_{i^*}$):} the first sum gives $2\sin\psi_{i^*} - 2\sin\frac{\psi_{i^*}}{2} \ge \frac{1}{2}\sin\psi_*(\delta) > 0$.
    \item \emph{Case B ($\beta_{i^*, 1} > \psi_{i^*}$):} since $\beta_{i^*, 1} \in (\psi_*(\delta), \pi]$ is a non-omitted gap, the global largest reach across all $m - 1$ non-omitted gaps, $V_{\max} := \max_{1 \le j \le m - 1} \max(\theta_j^+, \theta_{j+1}^-)$, satisfies $V_{\max} > \theta_* := \frac{1}{2}\psi_*(\delta) > 0$. Let $\beta_{j^*} = V_{\max} + W^*$ be a non-omitted gap attaining $V_{\max}$ ($W^* \le \min(V_{\max}, \pi - V_{\max})$):
    \begin{enumerate}[label=(\roman*), leftmargin=1.8em]
      \item If $V_{\max} \in [2.20, u_{\mathrm{sw}}]$: on gap $\beta_{j^*}$, $\frac{V_{\max} + W^*}{2} \in [1.10, \frac{\pi}{2}]$ ($\sin > 0.8912$) and $\frac{V_{\max} - W^*}{2} \ge 2.20 - \frac{\pi}{2} > 0.6292$ ($\cos < 0.8085$), so $G_{\mathrm{gap}}(V_{\max}, W^*) > 2(0.8912)(1 - 0.8085) > 0.341 > 0$.
      \item If $V_{\max} \in [u_{\mathrm{sw}}, \pi]$: on gap $\beta_{j^*}$, as proved above, $G_{\mathrm{gap}}(V_{\max}, W^*) \ge 4 - \pi > 0.858 > 0$.
      \item If $V_{\max} \in (\theta_*, 2.20]$: then every reach across all non-omitted gaps is at most $V_{\max} \le 2.20$. In particular, if $V_{\max}$ belongs to a middle component $C_j$ ($2 \le j \le m - 1$), both of its reaches satisfy $\max(\theta_j^-, \theta_j^+) = V_{\max} \in (\theta_*, 2.20]$, so Lemma~\ref{lem:lambda-loose}(2) applies and pays $\eta_j \ge \eta_{\mathrm{mid}}(\theta_*)$; if $V_{\max}$ is the small-gap reach of an end component $C_1$ or $C_m$, then Theorem~\ref{thm:lambda-star-props}(3) applies on $[\theta_*, \frac{\pi}{2}]$ ($\ge \eta_{\mathrm{end}}(\theta_*)$) and Theorem~\ref{thm:lambda-star-props}(1) gives $\Lambda_*(V_{\max}) - \Lambda_{\mathrm{loose}}(V_{\max}) = \sin V_{\max} + 1 - \frac{\pi}{2} \ge 0.2376$ on $[\frac{\pi}{2}, 2.20]$. Either way, the component holding $V_{\max}$ pays uniform excess $\eta_j \ge \eta_{\mathrm{comp}}(\theta_*) := \min(\eta_{\mathrm{mid}}(\theta_*), \eta_{\mathrm{end}}(\theta_*)) > 0$.
    \end{enumerate}
  \end{itemize}
  Combining Cases~A and~B yields $\Haus(\Sigma) + \varepsilon \ge \Haus(\widetilde{\Sigma}_\varepsilon) \ge L_H(R) + \rho\,\eta_{\mathrm{chord}}(\delta)$ with $\eta_{\mathrm{chord}}(\delta) := \min(\frac{1}{2}\sin\psi_*(\delta), \eta_{\mathrm{comp}}(\frac{1}{2}\psi_*(\delta)), 0.341) > 0$ independent of $\varepsilon$. In particular, if $\widetilde{\Sigma}_\varepsilon$ were chord-only for arbitrarily small $\varepsilon > 0$, letting $\varepsilon \to 0^+$ would give $\Haus(\Sigma) > L_H(R)$, contradicting minimality of $\Sigma$. \qedhere
\end{enumerate}
\end{proof}

\section{Quantitative Steiner surplus and proof of Theorem~\ref{thm:main}}
\label{sec:closure}

Let $\widetilde{\Sigma}_\varepsilon = (T_1 \cup \dots \cup T_r) \cup (C_1 \sqcup \dots \sqcup C_m)$ ($m \ge 3$) be the finite full-component forest from Theorem~\ref{thm:forest-reduction}. By Theorem~\ref{thm:forest-reduction}(3a), every interior component $T_i$ is either a single chord ($k_i = 2$) or a genuine $120^\circ$ full Euclidean Steiner component ($k_i \ge 3$). All chord-only forests ($k_i = 2$ for all $i$) are already eliminated by Theorem~\ref{thm:chord-only}; assume therefore that at least one component $T^* := T_{i^*}$ is a genuine full Steiner component on $\kappa := k_{i^*} \ge 3$ terminals.

Recall $\Phi_{0.64}(\psi) = 2\phi_{0.64}(\psi) = \min(F_{\mathrm{master}}(\psi),\, 1.28)$ from Theorem~\ref{thm:Fmaster-admissible}, and write $\mathcal{E}_1 := \mathcal{E}(\tilde\theta_1^-, \theta_1^+; R)$ and $\mathcal{E}_m := \mathcal{E}(\tilde\theta_m^+, \theta_m^-; R)$ for the two end-component deficits. Combining the Exact Global Forest Identity~\eqref{eq:global-forest} with Theorem~\ref{thm:end-reduction}, Theorem~\ref{thm:lambda-star-props}(4) ($\mathcal{E}_1 + \mathcal{E}_m < 2(0.03890) = 0.07780$), Theorem~\ref{thm:single-attach}, Theorem~\ref{thm:multi-attach}, concavity of $\phi_{0.64}$ ($\phi_{0.64}(\theta_j^+) + \phi_{0.64}(\theta_{j+1}^-) \le \Phi_{0.64}(\beta_j/2)$), and Theorem~\ref{thm:forest-bijection}(2) (with non-decreasing $W := \Phi_{0.64}$) yields
\begin{equation}
\label{eq:forest-surplus-sum}
  \frac{\Haus(\widetilde{\Sigma}_\varepsilon) - L_H(R)}{\rho}
  \;\ge\; \sum_{i=1}^r \left[\frac{\Haus(T_i)}{\rho} - \sum_{\ell \neq \ell_{\max}(i)} \Phi_{0.64}\!\left(\frac{|G_{i,\ell}|}{2}\right)\right] - (\mathcal{E}_1 + \mathcal{E}_m).
\end{equation}
Because every full component $T_i$ satisfies $\frac{\Haus(T_i)}{\rho} - \sum_{\ell \neq \ell_{\max}(i)} \Phi_{0.64}(\frac{|G_{i,\ell}|}{2}) \ge \frac{\Haus(T_i)}{\rho} - \sum_{\ell \neq \ell_{\max}(i)} F_{\mathrm{master}}(\frac{|G_{i,\ell}|}{2}) > 0$ (Theorem~\ref{thm:Fmaster-admissible}), dropping all $i \neq i^*$ and normalizing $T^*$ to radius $1$ gives
\begin{equation}
\label{eq:single-tree-surplus}
  \frac{\Haus(\widetilde{\Sigma}_\varepsilon) - L_H(R)}{\rho}
  \;>\; \left[\Haus(T^*) - \sum_{\ell=1}^{\kappa-1} \Phi_{0.64}(\psi_\ell)\right] - 0.07780.
\end{equation}
(Notice that even without pre-splitting a non-full Steiner minimal tree in Theorem~\ref{thm:forest-reduction}, once some interior tree contains a genuine full component $T^*$ on $\kappa \ge 3$ terminals, Lemma~\ref{lem:nonfull-split} applied directly to non-decreasing $\Phi_{0.64}$ yields the identical inequality~\eqref{eq:single-tree-surplus}.)

\begin{theorem}[Quantitative circle-Steiner surplus]
\label{thm:steiner-surplus}
For every single genuine full Euclidean Steiner component $T^*$ on $\kappa \ge 3$ distinct points $S \subset S^1$ with consecutive half-gaps $\psi_1, \dots, \psi_\kappa$ ($\psi_\kappa = \max_\ell \psi_\ell$),
\begin{equation}
\label{eq:surplus-bound}
  \Haus(T^*) - \sum_{\ell=1}^{\kappa-1} \Phi_{0.64}(\psi_\ell) \;>\; 0.0780 \;>\; 0.07780.
\end{equation}
\end{theorem}

The proof of Theorem~\ref{thm:steiner-surplus} splits into an immediate cap-surplus exit whenever $\max_{\ell < \kappa}\psi_\ell \ge 0.964$ ($F_{\mathrm{master}}(0.964) - 1.28 > 0.078219 > 0.0780$) and, for $\max_{\ell < \kappa}\psi_\ell < 0.964$, an iterated Melzak--Ptolemy contraction $T^* = T^{(0)} \to \dots \to T^{(\kappa-3)}$ combined with outward-rounded one-variable calculus bounds; the complete verification is given in Appendix~\ref{app:surplus}.

\begin{theorem}[No interior penetration and proof of Theorem~\ref{thm:main}]
\label{thm:completion}
For every $R > 1$, no maximal distance minimizer $\Sigma$ of $M = \partial B_R(0)$ at distance $r = 1$ intersects $\Int(B_\rho(0))$. Consequently, by Theorem~\ref{thm:exterior-rigidity}, every maximal distance minimizer $\Sigma$ is uniquely, up to rotation about the origin, the symmetric optimal horseshoe $\Sigma_H(R, 1)$, completing the proof of Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
Suppose for contradiction that a maximal distance minimizer $\Sigma \subset \overline{B_R(0)}$ contains a point $x_0 \in \Int(B_\rho(0))$ ($r_0 = \|x_0\| < \rho$, $d_0 = \rho - r_0 > 0$, $\delta = d_0/\rho$). For every $\varepsilon \in (0, \min(\varepsilon_0(d_0, R),\, \frac{d_0}{32\ln(16\pi/\delta)},\, 0.0001\rho))$, form the full-component finite forest $\widetilde{\Sigma}_\varepsilon = (T_1 \cup \dots \cup T_r) \cup (C_1 \sqcup \dots \sqcup C_m)$ ($m \ge 3$) of Theorem~\ref{thm:forest-reduction}, satisfying $\Haus(\widetilde{\Sigma}_\varepsilon) \le \Haus(\Sigma) + \varepsilon \le L_H(R) + \varepsilon$. By Theorem~\ref{thm:forest-reduction}(3a), every interior component $T_i$ is either a single chord ($k_i = 2$) or a genuine $120^\circ$ full Euclidean Steiner component ($k_i \ge 3$), giving an exhaustive dichotomy:
\begin{itemize}[leftmargin=2em]
  \item \emph{Case A (Every $T_i$ is a single chord, $k_i = 2$ for all $i = 1, \dots, r$):} By Theorem~\ref{thm:chord-only}, $\Haus(\widetilde{\Sigma}_\varepsilon) \ge L_H(R) + \rho\,\eta_{\mathrm{chord}}(\delta)$ with $\eta_{\mathrm{chord}}(\delta) > 0$ independent of $\varepsilon$.
  \item \emph{Case B (At least one $T^*$ is a genuine full Euclidean Steiner component on $\kappa \ge 3$ terminals):} Plugging Theorem~\ref{thm:steiner-surplus} into~\eqref{eq:single-tree-surplus} yields the uniform $\varepsilon$-independent lower bound $\Haus(\widetilde{\Sigma}_\varepsilon) > L_H(R) + (0.0780 - 0.07780)\rho = L_H(R) + 0.00020\,\rho$.
\end{itemize}
In both cases, for every sufficiently small $\varepsilon > 0$,
\[
  \Haus(\Sigma) + \varepsilon \;\ge\; \Haus(\widetilde{\Sigma}_\varepsilon) \;\ge\; L_H(R) + \rho\min\bigl(\eta_{\mathrm{chord}}(\delta),\, 0.00020\bigr).
\]
Letting $\varepsilon \to 0^+$ yields $\Haus(\Sigma) > L_H(R)$ strictly, contradicting minimality of $\Sigma$ (since $\Sigma_H(R, 1)$ is a valid compact connected covering set of length $L_H(R)$).

Therefore $\Sigma \cap \Int(B_\rho(0)) = \emptyset$, i.e., $\Sigma \subset \Oext$. By Theorem~\ref{thm:exterior-rigidity}, $\Sigma$ is uniquely (up to rotation about the origin) the symmetric optimal horseshoe $\Sigma_H(R, 1)$ of exact length $L_H(R, 1) = 2(\pi - \alpha^*(R))\rho + 2(\sqrt{2R - 1} - 1)$. Scaling back by $r > 0$ completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Discussion}
\label{sec:discussion}

Theorem~\ref{thm:main} settles the Miranda--Paolini--Stepanov horseshoe conjecture across the entire range $R > r > 0$, showing that symmetry-breaking Steiner branches never overtake the horseshoe for a circle even as $R \to r^+$. Replacing local turning-angle estimates by global involute calibrations, $R$-independent supporting-half-plane functionals, and a concave-potential Steiner lower bound on $S^1$ suggests two natural directions.

First, for any smooth strictly convex planar curve $M = \partial K$ and covering radius $r > 0$ such that the inner parallel curve $M_{-r}$ remains smooth and strictly convex, the unit-norm involute calibrations $\Phi_\pm, \Psi_\pm$ of Section~\ref{sec:setup} extend directly to the universal cover of the exterior of $M_{-r}$, giving a candidate mechanism for exterior rigidity of generalized horseshoes. By contrast, interior Steiner penetration depends on global eccentricity: because highly eccentric ellipses closely approximate long $R$-stadiums \cite{CT2018,CT2024}, they should exhibit interior Steiner-branching minimizers at small $R_{\min}/r$, whereas nearly circular ellipses should retain generalized horseshoes.

\begin{conjecture}[Horseshoe minimizers for moderately eccentric ellipses]
\label{conj:ellipses}
There exists a threshold $e_* > 0$ such that for every ellipse $M = \partial E$ of eccentricity $e < e_*$ and every $r > 0$ strictly below its minimal radius of curvature, every maximal distance minimizer of $(M, r)$ is a generalized horseshoe formed by an arc of the inner parallel curve $M_{-r}$ and two tangent line segments at its endpoints.
\end{conjecture}

Second, the analogous covering problem in higher dimensions remains largely open.

\begin{problem}[Higher-dimensional spheres]
\label{prob:spheres}
For $M = S^{d-1}_R \subset \R^d$ in dimension $d \ge 3$ and $0 < r < R$, determine the geometry of compact connected sets of minimal $\Haus$-measure covering $M$ at distance $r$, especially in the regime $R/r \to 1^+$.
\end{problem}

\begin{remark}[Quantitative slack in Theorem~\ref{thm:steiner-surplus}]
\label{rem:slack}
Although the proof of Theorem~\ref{thm:main} requires only the analytical lower bound $0.0780 > 0.07780$ in Theorem~\ref{thm:steiner-surplus}, exploratory numerical computations (not used in the proof) indicate that the true infimum of $\Haus(T^*) - \sum_{\ell=1}^{\kappa-1} F_{\mathrm{master}}(\psi_\ell)$ over all full Steiner components $T^*$ on $S^1$ with $\kappa \ge 3$ and $\max_{\ell < \kappa}\psi_\ell < 0.964$ is approximately $0.20465$, attained numerically at $\kappa = 4$, well above the combined end-component deficit $0.07780$.
\end{remark}

\clearpage
\appendix

\section{Admissibility and breakpoint bounds for \texorpdfstring{$F_{\mathrm{master}}$}{F\_master}}
\label{app:Fmaster}

\begin{proof}[Proof of Theorem~\ref{thm:Fmaster-admissible}]
Since $g_1(\psi) - \Phi_0(\psi) = \frac{1 - \cos\psi}{\cos\psi}(1 - 2\sin 2\psi)$ changes sign uniquely at $\psi = \frac{\pi}{12}$ and both $g_1$ and $\Phi_0$ are strictly concave on $[0, 0.30]$ and $[0, \psi_0]$, $F_{\mathrm{master}}$ bridges $g_1$ to $\Phi_0$ along a unique common tangent $[\psi_a, \psi_b]$ ($0 < \psi_a < \frac{\pi}{12} < \psi_b$).

\emph{Outward breakpoint bounds ($\psi_a > 0.235$, $\psi_b < 0.305$).}
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item Let $L_a(\psi) := g_1(0.235) + g_1'(0.235)(\psi - 0.235)$, where $g_1(0.235) > 0.444400$ and $g_1'(0.235) \in (1.67621, 1.67622)$. At $\psi = 0.300$, $\Phi_0'(0.300) \in (1.67620, 1.67621) < g_1'(0.235)$, $\Phi_0(0.300) < 0.553249$, and $L_a(0.300) > 0.553353 > \Phi_0(0.300) + 0.000104$. Since $L_a - \Phi_0$ is convex on $[0, \infty)$ with derivative in $(0, 2 \times 10^{-5})$ at $0.300$ and $\Phi_0''(0.299) < -1.1$, $\min(L_a - \Phi_0) > 0.00010 > 0$, forcing $F_{\mathrm{master}}(0.235) = g_1(0.235)$ and hence $\psi_a > 0.235$ ($F_{\mathrm{master}} \equiv g_1$ on $[0, 0.235]$).
  \item Let $L_b(\psi) := \Phi_0(0.305) + \Phi_0'(0.305)(\psi - 0.305)$, where $\Phi_0(0.305) > 0.561613$ and $\Phi_0'(0.305) \in (1.66994, 1.66995)$. On $[0, 0.30]$, strictly convex $L_b - g_1$ is minimized where $g_1'(\psi_*) = \Phi_0'(0.305)$ ($\psi_* \in (0.237, 0.238)$, as $g_1'(0.237) > 1.6707 > 1.66995 > 1.6681 > g_1'(0.238)$); on $[0.237, 0.238]$, $L_b(0.238) - g_1(0.238) > 0.44972 - 0.44942 = 0.00030$ and $|(L_b - g_1)'| < 0.002$ give $\min_{[0, 0.30]}(L_b - g_1) > 0.000298 > 0$, forcing $F_{\mathrm{master}} \equiv \Phi_0$ on $[0.305, \infty)$ and hence $\psi_b < 0.305$.
  \item \emph{Tight common-tangent enclosure:} for any slope $m$ near $m_{ab}$, let $a(m) \in (0, 0.30)$ and $b(m) \in (0, \psi_0)$ be the unique strictly decreasing roots of $g_1'(a(m)) = m$ and $\Phi_0'(b(m)) = m$. The tangent intercept difference $D_{\mathrm{int}}(m) := [g_1(a(m)) - m\,a(m)] - [\Phi_0(b(m)) - m\,b(m)]$ has exact derivative $D_{\mathrm{int}}'(m) = b(m) - a(m) > 0$. Evaluating at $m_1 = 1.6745895$ gives $D_{\mathrm{int}}(m_1) < -2.9 \times 10^{-9} < 0$ ($a(m_1) < 0.23560349$, $b(m_1) < 0.30129165$), and at $m_2 = 1.674590$ gives $D_{\mathrm{int}}(m_2) > 2.9 \times 10^{-8} > 0$ ($a(m_2) > 0.23560329$, $b(m_2) > 0.30129124$), rigorously enclosing $m_{ab} \in (1.6745895, 1.674590)$, $\psi_a \in (0.235603, 0.235604)$, and $\psi_b \in (0.301291, 0.301292)$.
\end{enumerate}

\emph{Verification of (A1)--(A4).}
\begin{itemize}[leftmargin=2em]
  \item \emph{(A1):} $g_1'(\psi) = 2 - 4(\cos\psi - \cos 2\psi) \ge g_1'(0.30) > 1.479 > 1$ on $[0, 0.30]$ and $\Phi_0'(\psi) \ge 1$ on $[0, \infty)$, so $F_{\mathrm{master}}' \ge 1$.
  \item \emph{(A2):} Since $2\sin\psi$ is strictly concave on $[0, \frac{\pi}{2}]$, checking $g_1 < 2\sin$ on $(0, 0.30]$ and $\Phi_0 < 2\sin$ on $(0, \frac{\pi}{2}]$ automatically dominates the tangent bridge $[\psi_a, \psi_b]$. On $(0, 0.30]$, $2\sin\psi - g_1(\psi) = 4\sin\psi(1 - \cos\psi) - 2(\psi - \sin\psi) > 4(\psi - \frac{1}{6}\psi^3)(\frac{1}{2}\psi^2 - \frac{1}{24}\psi^4) - \frac{1}{3}\psi^3 > 1.5\psi^3 > 0$. On $(0, \psi_0]$, $d(\psi) := 2\sin\psi - \Phi_0(\psi) = (\sec\psi - 1) - 2(\psi - \sin\psi)$ satisfies $d(0) = 0$ and $d'(\psi) = \frac{2\sin\frac{\psi}{2}\cos\frac{\psi}{2}}{\cos^2\psi}(1 - 2\cos^2\psi\tan\frac{\psi}{2}) > 0$ because $2\cos^2\psi\tan\frac{\psi}{2} \le 2\tan\frac{\psi_0}{2} < 0.694 < 1$. On $[\psi_0, \frac{\pi}{2}]$, strictly concave $2\sin\psi - (b_{\mathrm{super}} + \psi)$ has positive endpoint values $> 0.17559$ (at $\psi_0$) and $> 0.034983$ (at $\frac{\pi}{2}$).
  \item \emph{(A3):} Because $B$ is strictly concave on $[0, \frac{\pi}{3}]$, verifying $g_1 < B$ on $(0, 0.30]$ and $\Phi_0 < B$ on $(0, \frac{\pi}{3}]$ automatically implies $F_{\mathrm{master}}(\psi) = (1-\lambda)g_1(\psi_a) + \lambda\Phi_0(\psi_b) < (1-\lambda)B(\psi_a) + \lambda B(\psi_b) \le B(\psi)$ on $[\psi_a, \psi_b]$.
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{For $g_1$ on $(0, 0.30]$:} $B(0) = g_1(0)$ and $B'(0) = g_1'(0) = 2$. For every $\rho_{\triangle} \ge 1$, $\frac{(1+\rho_{\triangle}^{-1})^2(1+\rho_{\triangle}^{-2})^2}{4 - \rho_{\triangle}^{-2}}$ strictly decreases from $\frac{16}{3}$ at $\rho_{\triangle} = 1$, hence $-B''(\psi) \le \frac{8}{\sqrt{3}}(\rho_{\triangle} - 1) < 8\sin\psi$ everywhere on $(0, \frac{\pi}{2}]$. On $(0, 0.30]$, $-g_1''(\psi) = 4\sin\psi(4\cos\psi - 1) > 11.2\sin\psi$, so $(B - g_1)'' > 3.2\sin\psi > 3.0\psi$ and $B - g_1 > 0.50\,\psi^3 > 0$.
    \item \emph{For $\Phi_0$ on $(0, \frac{\pi}{3}]$ (five regions):} (1) on $(0, 0.20]$, $\rho_{\triangle}(0.20) < 1.33 \implies -B''(\psi) < 0.977 < 1 \le -\Phi_0''(\psi)$, so $B - \Phi_0 > 0.011\psi^2 > 0$; (2) on $[0.20, 0.36]$, the tangent to $\Phi_0$ at $0.28$ satisfies $T(0.20) < 0.3835 < 0.3919 < B(0.20)$ and $T(0.36) < 0.6556 < 0.6798 < B(0.36)$; (3) on $[0.36, \frac{\pi}{6}]$, the tangent at $0.44$ satisfies $T(0.36) < 0.6564 < 0.6798$ and $T(\frac{\pi}{6}) < 0.8985 < 0.9387$; (4) on $[\frac{\pi}{6}, \psi_0]$, the tangent at $\frac{\pi}{6}$ satisfies $T(\frac{\pi}{6}) < 0.8926 < 0.9387$ and $T(\psi_0) < 1.0827 < 1.1296$; and on $[\psi_0, \frac{\pi}{3}]$, affine $\Phi_0 = b_{\mathrm{super}} + \psi$ lies strictly below concave $B$ at both endpoints ($1.0605 < 1.1296$ and $1.4415 < 1.4586$).
  \end{itemize}
  \item \emph{(A4):} On $[\frac{\pi}{3}, \frac{\pi}{2}]$, $F_{\mathrm{master}}(\psi) - \psi = b_{\mathrm{super}} < 0.394220 < 0.41140 < B(\frac{\pi}{3}) - \frac{\pi}{3}$. \qedhere
\end{itemize}
\end{proof}

\section{Proofs for end and middle exterior components}
\label{app:end-mid}

In this appendix we prove Theorems~\ref{thm:R-elim}, \ref{thm:lambda-star-props}, \ref{thm:single-attach}, and~\ref{thm:multi-attach} together with Lemma~\ref{lem:lambda-loose}, ordered sequentially so that every auxiliary lemma precedes all of its uses.

\needspace{6\baselineskip}
\begin{lemma}[Four-regime dual lower bound for $M(\alpha, \beta)$ and dominance of $\widetilde{\Lambda}$]
\label{lem:M-dual}
\mbox{}
\begin{enumerate}[label=(\arabic*), leftmargin=2.2em]
  \item For every $\alpha, \beta \in [0, \frac{\pi}{2}]$ with $A := 1 - \cos\alpha$, $B := 1 - \cos\beta$, and $\theta := \alpha + \beta \in [0, \pi]$: if $\theta = 0$, $M(0, 0) = 0$; if $\theta \in (0, \pi]$ (assuming without loss of generality $0 \le A \le B$, so $B > 0$),
  \begin{align*}
    M(\alpha, \beta) &\;\ge\; M_{\mathrm{dual}}(\alpha, \beta) \;:=\; \max_{\substack{\lambda, \mu \in [0, 1] \\ \lambda^2 + \mu^2 + 2\lambda\mu\cos\theta \le 1}} (\lambda A + \mu B) \\
    &\;=\; \begin{cases}
      A + B, & \theta \ge \frac{2\pi}{3}, \\[3pt]
      B - 2A\cos\theta, & \theta \in (\frac{\pi}{2}, \frac{2\pi}{3}],\; A \le B\frac{\cos\theta}{\cos 2\theta}, \\[3pt]
      B, & \theta \le \frac{\pi}{2},\; A \le B\cos\theta, \\[3pt]
      \dfrac{\sqrt{A^2 + B^2 - 2AB\cos\theta}}{\sin\theta}, & \text{otherwise}.
    \end{cases}
  \end{align*}
  In the fourth regime, $\frac{\sqrt{A^2 + B^2 - 2AB\cos\theta}}{\sin\theta} = |P(\alpha, \beta) - (1, 0)|$ where $P(\alpha, \beta) = \partial H_{-\alpha} \cap \partial H_{+\beta}$. Moreover, for $w := \frac{\alpha + \beta}{2} \le \frac{\pi}{3}$, choosing $\lambda = \mu = \frac{1}{2\cos w} \in (0, 1]$ gives $M(\alpha, \beta) \ge \frac{A + B}{2\cos w} \ge \sec w - 1$.
  \item For every $u \ge 0$, $\widetilde{\Lambda}(u) \ge c_{0.64}(u)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For any $(\lambda, \mu) \in [0, 1]^2$ with $\|\lambda e^{-i\alpha} + \mu e^{i\beta}\|^2 = \lambda^2 + \mu^2 + 2\lambda\mu\cos\theta \le 1$ and any $X \in \OtildeOne$, Cauchy--Schwarz yields $d((1,0), X) + d(X, \widetilde{H}_{-\alpha}) + d(X, \widetilde{H}_{+\beta}) \ge \|X - (1,0)\| + \lambda(1 - \langle X, e^{-i\alpha}\rangle) + \mu(1 - \langle X, e^{i\beta}\rangle) \ge \lambda A + \mu B$. Maximizing $\lambda A + \mu B$ on the compact convex set $K_\theta := \{(\lambda, \mu) \in [0, 1]^2 : \lambda^2 + \mu^2 + 2\lambda\mu\cos\theta \le 1\}$ ($0 \le A \le B$, $B > 0$): if $\theta \ge \frac{2\pi}{3}$, $(1, 1) \in K_\theta$ maximizes $\lambda A + \mu B = A + B$; if $\theta \in (0, \frac{2\pi}{3})$, the unconstrained maximizer on the boundary ellipse is $(\lambda^*, \mu^*) = \frac{(A - B\cos\theta,\, B - A\cos\theta)}{\sin\theta\sqrt{A^2 + B^2 - 2AB\cos\theta}}$ ($\mu^* > 0$, $\lambda^* \le \mu^*$), violating $\lambda^* \ge 0$ iff $\theta \le \frac{\pi}{2}$ and $A \le B\cos\theta$ (constrained max $(0, 1) \mapsto B$), violating $\mu^* \le 1$ iff $\theta \in (\frac{\pi}{2}, \frac{2\pi}{3}]$ and $A \le B\frac{\cos\theta}{\cos 2\theta}$ (boundary point $(-2\cos\theta, 1) \mapsto B - 2A\cos\theta$), and otherwise lying in $(0, 1)^2 \cap K_\theta$.

(2) On $[0, 0.30]$, $c_{0.64}(u) \le 2\sin u(1 - \cos u) = \widetilde{\Lambda}(u)$. On $[0.30, \frac{\pi}{6}]$, since $c_{0.64}(u) \le \bar{\mu}(u) = \frac{1}{2}(\sec u - 1)$, we have $\widetilde{\Lambda}(u) - c_{0.64}(u) \ge 2\sin u(1 - \cos u) - \frac{1}{2}(\sec u - 1) = \frac{1 - \cos u}{2\cos u}(2\sin(2u) - 1) > 0$ strictly (since $2u \in [0.60, \frac{\pi}{3}] \subset (\frac{\pi}{6}, \frac{5\pi}{6})$). On $[\frac{\pi}{6}, \psi_0]$, $1 - \cos u - \frac{1}{2}(\sec u - 1) = \frac{(2\cos u - 1)(1 - \cos u)}{2\cos u} > 0$. On $[\psi_0, \frac{\pi}{2}]$, $(1 - \cos u) - \frac{1}{2}(u - b_{\mathrm{super}})$ increases from $0.0778$ and $(1 - \cos u) - (u - 0.64)$ decreases to $> 0.06920$ at $\frac{\pi}{2}$. On $[\frac{\pi}{2}, \infty)$, $\widetilde{\Lambda}(u) = u + 1 - \frac{\pi}{2} > u - 0.64 = c_{0.64}(u)$.
\end{proof}

\begin{lemma}[Exact value of $M(\frac{\pi}{2}, v)$]
\label{lem:M-half-pi}
For every $v \in [0, \pi]$, $M(\frac{\pi}{2}, v) = 1 + \widetilde{\Lambda}(v)$.
\end{lemma}

\begin{proof}
We establish matching lower and upper bounds across $[0, \pi]$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Lower bound for $v \in [0, \frac{\pi}{2}]$.} Let $X = (s, \phi) \in \OtildeOne$. If $\phi \ge \frac{\pi}{2}$, then $d((1, 0), X) \ge \frac{\pi}{2}$ and $d(X, \widetilde{H}_{-\pi/2}) \ge \frac{\pi}{2} + 1$, giving a sum at least $\pi + 1 > 2 \ge 1 + \widetilde{\Lambda}(v)$. If $\phi \le -\frac{\pi}{2}$, any path to $\widetilde{H}_{+v}$ crosses $\{\phi = -\frac{\pi}{2}\}$ (where $x = 0, y \le -1$), so $d(X, \widetilde{H}_{+v}) \ge 1 + \sin v \ge 1 \ge \widetilde{\Lambda}(v)$, while $d((1,0), X) + d(X, \widetilde{H}_{-\pi/2}) \ge d((1,0), \widetilde{H}_{-\pi/2}) = 1$. For $|\phi| < \frac{\pi}{2}$, set $\mu := \min(1, 2\sin v) \in [0, 1]$, $e_- = (0, -1)$, and $e_+ = (\cos v, \sin v)$; then $\|e_- + \mu e_+\|^2 = 1 + \mu^2 - 2\mu\sin v \le 1$, so Cauchy--Schwarz gives
  \begin{align*}
    d((1,0), X) + d(X, \widetilde{H}_{-\pi/2}) + d(X, \widetilde{H}_{+v})
    &\;\ge\; 1 + \mu(1 - \cos v) + \|\pi(X) - (1,0)\| - \langle \pi(X) - (1,0), e_- + \mu e_+ \rangle \\
    &\;\ge\; 1 + \widetilde{\Lambda}(v).
  \end{align*}

  \item \emph{Lower bound for $v = \frac{\pi}{2} + \eta \in [\frac{\pi}{2}, \pi]$ ($\eta \in [0, \frac{\pi}{2}]$).} For any $Z = (s', 0)$ ($s' \ge 1$), if $s' \le \sec\eta$ then $d_{\OtildeOne}(Z, \widetilde{H}_{+v}) = F_1(s') + \eta + 1 \ge 1 + \eta$; if $s' \ge \sec\eta$ then $d_{\OtildeOne}(Z, \widetilde{H}_{+v}) = 1 + s'\sin\eta \ge 1 + \tan\eta \ge 1 + \eta$. For any $X = (s, \phi) \in \OtildeOne$: if $\phi \le 0$, any path to $\widetilde{H}_{+v}$ crosses $\{\phi = 0\}$, giving $d(X, \widetilde{H}_{+v}) \ge 1 + \eta$, while $d((1,0), X) + d(X, \widetilde{H}_{-\pi/2}) \ge 1$; if $\phi \ge 0$, the geodesic from $X$ to $\widetilde{H}_{-\pi/2}$ crosses $\{\phi = 0\}$ at some $Z = (s', 0)$ with $d(Z, \widetilde{H}_{-\pi/2}) = 1$, so $d(X, \widetilde{H}_{-\pi/2}) + d(X, \widetilde{H}_{+v}) = 1 + d(X, Z) + d(X, \widetilde{H}_{+v}) \ge 1 + d(Z, \widetilde{H}_{+v}) \ge 2 + \eta = 1 + \widetilde{\Lambda}(v)$.

  \item \emph{Primal equality witnesses (admissible paths inside $\OtildeOne$).}
  \begin{itemize}[leftmargin=1.6em]
    \item For $v \in [\frac{\pi}{6}, \frac{\pi}{2}]$: choose $X = (1, 0)$. The vertical segment $[(1, 0), (1, -1)] \subset \{x = 1\} \subset \OtildeOne$ meets $\partial\widetilde{H}_{-\pi/2}$ in length $1$, and $[(1, 0), (1, 0) + (1 - \cos v)e^{iv}]$ satisfies $\|(1, 0) + t e^{iv}\|^2 = 1 + 2t\cos v + t^2 \ge 1$, meeting $\partial\widetilde{H}_{+v}$ in length $1 - \cos v$; total length $1 + \widetilde{\Lambda}(v)$.
    \item For $v \in [0, \frac{\pi}{6}]$: put $t_0 := \tan\frac{v}{2} = \frac{1 - \cos v}{\sin v} \in [0, 2 - \sqrt{3}]$ and $X := (1, 0) + t_0(\sin 2v,\, -\cos 2v)$. Along $P(t) = (1, 0) + t(\sin 2v, -\cos 2v)$ ($t \in [0, t_0]$), $x(t) = 1 + t\sin 2v \ge 1$ and $y(t) \le 0$, so $P(t) \in \{x \ge 1,\, |\phi| < \frac{\pi}{2}\} \subset \OtildeOne$ with length $t_0$. At $X$, $\langle X, e^{iv}\rangle = \cos v + t_0\sin v = 1$, so $X \in \partial\widetilde{H}_{+v}$ ($d(X, \widetilde{H}_{+v}) = 0$); also $y(t_0) = -t_0\cos 2v > -1$, so the vertical drop from $X$ to $(x(t_0), -1) \in \partial\widetilde{H}_{-\pi/2}$ lies in $\{x \ge 1\} \subset \OtildeOne$ with length $1 - t_0\cos 2v$. Total length: $t_0 + 0 + (1 - t_0\cos 2v) = 1 + 2\sin v(1 - \cos v) = 1 + \widetilde{\Lambda}(v)$.
    \item For $v = \frac{\pi}{2} + \eta \in [\frac{\pi}{2}, \pi]$: choose $X = (1, 0)$, drop vertically to $(1, -1) \in \partial\widetilde{H}_{-\pi/2}$ (length $1$), and take the circular arc on $S^1$ from $(1, 0)$ to $e^{i\eta}$ (length $\eta$) plus the unit tangent segment to $e^{i\eta} + e^{i(\eta + \pi/2)} \in \partial\widetilde{H}_{+v}$ (length $1$); total length $2 + \eta = 1 + \widetilde{\Lambda}(v)$. \qedhere
  \end{itemize}
\end{itemize}
\end{proof}

\begin{theorem}[Zero-wrapping bound outside $\mathcal{B}(R)$]
\label{thm:outside-B}
Recall the non-wrapping right trapezoid
\[
  \mathcal{B}(R) \;=\; \left\{(u, v) \in [0, \infty) \times [0, \pi] \;:\; \frac{1}{2} G_1(R) < u < \alpha^*(R), \quad 0 < v < \alpha^*(R) + \frac{\pi}{6} - u\right\} \;\subset\; \left(0, \frac{\pi}{2}\right)^2.
\]
Then for every $R > 1$ and every $(u, v) \in ([0, \infty) \times [0, \pi]) \setminus \mathcal{B}(R)$,
\begin{equation}
\label{eq:outside-B}
  L_{\mathrm{end}}(u, v; R) \;\ge\; u - \frac{1}{2} G_1(R) + \widetilde{\Lambda}(v).
\end{equation}
\end{theorem}

\begin{proof}
We treat $u \ge \alpha := \alpha^*(R)$ and $0 \le u < \alpha$ separately.

\emph{Part 1 ($u \ge \alpha$, all $v \in [0, \pi]$).} Set $\tau_0 := u - \alpha \ge 0$, $c := \tan\alpha - r_1 = \alpha - \frac{1}{2} G_1(R) > 0$ (so $c + \tau_0 = u - \frac{1}{2} G_1(R)$), and let $K_{-u, R} := \{Y : \langle Y, e^{i(-\tau_0 - \pi/2)}\rangle \ge c\} \supseteq D_{-u}(R)$ be the supporting half-plane at $Q_{-u}^*$. Fix $X = (s, \phi) \in \OtildeOne$ with $\gamma = \arccos(1/s)$.
\begin{itemize}[leftmargin=2em]
  \item If $\phi < -\gamma$: then $d_{\OtildeOne}((1,0), X) = -\phi + F_1(s)$. Adding Lemma~\ref{lem:calibrations}(1) gives $d((1,0), X) + d(X, D_{-u}) \ge u - \frac{1}{2} G_1(R)$, while $d(X, \widetilde{H}_{+v}) \ge \widetilde{\Lambda}(v)$ (for $v \le \frac{\pi}{2}$, $x < 1$ and $y < 0$ on $[-\frac{\pi}{2}, -\gamma)$ give $1 - x\cos v - y\sin v > 1 - \cos v$, and $\phi < -\frac{\pi}{2}$ crosses $\{\phi = -\frac{\pi}{2}\}$ giving at least $1$; for $v \ge \frac{\pi}{2}$, crossing $\{\phi = 0\}$ gives at least $v + 1 - \frac{\pi}{2}$).
  \item If $\phi \ge -\gamma$: rotating by $+\tau_0$ places $K_{-u, R}$ at $\{\tilde y \le -c\}$, so $d_{\OtildeOne}(X, D_{-u}) - (u - \frac{1}{2} G_1(R)) \ge g_{\tau_0}(X)$ (by~\eqref{eq:exact-disk-dist} when $\phi + \tau_0 \ge \gamma$, and $d \ge (\tilde y + c)_+ \ge \tilde y + c$ when $|\phi + \tau_0| \le \gamma$), where $g_{\tau_0}(X) := \phi + F_1(s)$ if $\phi + \tau_0 \ge \gamma$ and $s\sin(\phi + \tau_0) - \tau_0$ if $|\phi + \tau_0| \le \gamma$. Since $\partial_{\tau_0} g_{\tau_0} = 0$ on $\phi + \tau_0 \ge \gamma$ and $\partial_{\tau_0} g_{\tau_0} = s\cos(\phi + \tau_0) - 1 \ge s\cos\gamma - 1 = 0$ on $|\phi + \tau_0| \le \gamma$, we have $g_{\tau_0}(X) \ge g_0(X)$, where $g_0(X) = \phi + F_1(s)$ on $\phi \ge \gamma$ and $g_0(X) = s\sin\phi = -1 + (1 - \langle \pi(X), e_-\rangle)$ on $|\phi| \le \gamma$.
  \begin{itemize}[leftmargin=1.6em]
    \item For $\phi \ge 0$: on the straight branch ($0 \le \phi \le \gamma$) we have $1 + s\sin\phi \ge 1 > 0$, while on the wrapped branch ($\phi > \gamma$) exact wrapping gives $d_{\OtildeOne}(X, \widetilde{H}_{-\pi/2}) = \phi + F_1(s) + 1$; in both branches $g_0(X) = d_{\OtildeOne}(X, \widetilde{H}_{-\pi/2}) - 1$ holds identically, and Lemma~\ref{lem:M-half-pi} yields $d((1,0), X) + g_0(X) + d(X, \widetilde{H}_{+v}) \ge \widetilde{\Lambda}(v)$.
    \item For $-\gamma \le \phi < 0$ and $v \le \frac{\pi}{2}$: the Cauchy--Schwarz step in Lemma~\ref{lem:M-half-pi} uses only the signed linear lower bound $g_0(X) + 1 = 1 - \langle \pi(X), e_-\rangle$, yielding $d((1,0), X) + g_0(X) + d(X, \widetilde{H}_{+v}) \ge \widetilde{\Lambda}(v)$.
    \item For $-\gamma \le \phi < 0$ and $v \ge \frac{\pi}{2}$: $d((1,0), X) + g_0(X) \ge \|\pi(X) - (1,0)\| - |y| \ge 0$, while crossing $\{\phi = 0\}$ gives $d(X, \widetilde{H}_{+v}) \ge v + 1 - \frac{\pi}{2} = \widetilde{\Lambda}(v)$ (Lemma~\ref{lem:M-half-pi}).
  \end{itemize}
\end{itemize}

\emph{Part 2 ($0 \le u < \alpha$, $(u, v) \notin \mathcal{B}(R)$).} Four subcases exhaust this region:
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{$u \le \frac{1}{2} G_1(R)$ (any $v \in [0, \pi]$):} $L_{\mathrm{end}}(u, v; R) \ge d_{\OtildeOne}((1,0), \widetilde{H}_{+v}) \ge \widetilde{\Lambda}(v) \ge u - \frac{1}{2} G_1(R) + \widetilde{\Lambda}(v)$.
  \item \emph{$v = 0$ ($u \in (\frac{1}{2} G_1(R), \alpha)$):} by the triangle inequality and Lemma~\ref{lem:calibrations}(1) at $(1, 0)$ ($F_1(1) = 0$), $L_{\mathrm{end}}(u, 0; R) \ge d_{\OtildeOne}((1,0), D_{-u}(R)) \ge u - \frac{1}{2} G_1(R) + \widetilde{\Lambda}(0)$.
  \item \emph{$v \in (0, \frac{\pi}{2}]$ and $u + v \ge \alpha + \frac{\pi}{6}$ (so $v > \frac{\pi}{6}$ and $\widetilde{\Lambda}(v) = 1 - \cos v$):} set $\eta := \alpha - u \in (0, \alpha)$, $w := e^{i(-\pi/2 + \eta)}$, and $c := \alpha - \frac{1}{2} G_1(R) > 0$. Since $D_{-u}(R) \subseteq K_{-u, R} := \{Y : \langle Y, w\rangle \ge c\}$, every $X \in \OtildeOne$ satisfies $d(X, D_{-u}) \ge (u - \frac{1}{2} G_1(R) + \eta - \sin\eta) - \langle \pi(X) - (1,0), w\rangle$ and $d(X, \widetilde{H}_{+v}) \ge (1 - \cos v) - \langle \pi(X) - (1,0), e^{iv}\rangle$. Since the angle between $w$ and $e^{iv}$ is $\frac{\pi}{2} + (u + v - \alpha) \in [\frac{2\pi}{3}, \pi]$, we have $\|w + e^{iv}\| \le 1$, and Cauchy--Schwarz gives $L_{\mathrm{end}}(u, v; R) \ge u - \frac{1}{2} G_1(R) + (\eta - \sin\eta) + (1 - \cos v) > u - \frac{1}{2} G_1(R) + \widetilde{\Lambda}(v)$.
  \item \emph{$v \in [\frac{\pi}{2}, \pi]$ and $u \in (\frac{1}{2} G_1(R), \alpha)$:} write $v = \frac{\pi}{2} + \tau_1$ ($\tau_1 \in [0, \frac{\pi}{2}]$). Note that $\frac{1}{2} G_1(\alpha) - (\alpha - \frac{\pi}{3}) = \frac{\pi}{3} - 1 + \sec\alpha - \tan\alpha > 0.047 > 0$, so $u > \alpha - \frac{\pi}{3}$, hence $u + \frac{\pi}{2} > \alpha + \frac{\pi}{6}$. Fix $X = (s, \phi) \in \OtildeOne$ ($\gamma = \arccos(1/s)$), keeping $\eta, w, c$:
  \begin{itemize}[leftmargin=1.6em]
    \item If $\phi > \gamma$: wrapping gives $d((1,0), X) = \phi + F_1(s)$, and Lemma~\ref{lem:calibrations}(3) gives $d((1,0), X) + d(X, \widetilde{H}_{+v}) \ge v + 1 - \frac{\pi}{2} = \widetilde{\Lambda}(v)$. If $\phi \in (\gamma, \frac{\pi}{2}]$, then $x < 1$ and $y > 0$ imply $\langle \pi(X), w\rangle < \sin\eta$, so $d(X, D_{-u}) > c - \sin\eta > u - \frac{1}{2} G_1(R)$; if $\phi > \frac{\pi}{2}$, any path to $D_{-u}(R) \subset \{|\phi + u| < \alpha\} \subset (-\pi, \frac{\pi}{2})$ crosses $\{\phi = \frac{\pi}{2}\}$ at $Z = (s', \frac{\pi}{2})$ where $\langle \pi(Z), w\rangle = -s'\cos\eta < 0$, so $d(X, D_{-u}) > c > u - \frac{1}{2} G_1(R)$.
    \item If $\phi < -\gamma$: rotating by $-\tau_1$ gives $\tilde\phi := \phi - \tau_1 < -\gamma$. Any path from $X$ to $\widetilde{H}_{+v}$ (now $\{\tilde y \ge 1\}$) crosses $\{\tilde\phi = 0\}$ at some $Z = (s_Z, 0)$ ($s_Z \ge 1$) with $d(Z, \widetilde{H}_{+v}) = 1$. Moreover, $d_{\OtildeOne}(X, (s_Z, 0))$ strictly increases in $s_Z \ge 1$: in the wrapping regime $-\tilde\phi \ge \gamma(s) + \gamma(s_Z)$ it equals $-\tilde\phi + F_1(s) + F_1(s_Z) \ge -\tilde\phi + F_1(s)$, while in the straight-segment regime $\gamma(s) < -\tilde\phi < \gamma(s) + \gamma(s_Z) < \pi$ we have $\frac{d}{ds_Z}(s_Z^2 + s^2 - 2 s s_Z\cos\tilde\phi) = 2(s_Z - s\cos\tilde\phi) > 2(1 - s\cos\gamma(s)) = 0$. Hence $s_Z = 1$ uniquely minimizes, yielding $d(X, \widetilde{H}_{+v}) \ge 1 - \tilde\phi + F_1(s) = \widetilde{\Lambda}(v) - \phi + F_1(s)$. Adding Lemma~\ref{lem:calibrations}(1) cancels $-\phi + F_1(s)$ identically and yields~\eqref{eq:outside-B}.
    \item If $|\phi| \le \gamma$: define on $\{\phi \le \gamma\}$ the signed function $\tilde g_{\tau_1}(X) := -\phi + F_1(s) + 1$ if $\phi - \tau_1 \le -\gamma$ and $1 - s\sin(\phi - \tau_1) - \tau_1$ if $|\phi - \tau_1| \le \gamma$. Rotating by $-\tau_1$ places $\widetilde{H}_{+v}$ at $\{\tilde y \ge 1\}$, so $d(X, \widetilde{H}_{+v}) \ge \tau_1 + \tilde g_{\tau_1}(X)$ holds regardless of the sign of $1 - \tilde y$ (by the previous bullet when $\phi - \tau_1 \le -\gamma$, and $d \ge (1 - \tilde y)_+ \ge 1 - \tilde y$ when $|\phi - \tau_1| \le \gamma$). Since $\partial_{\tau_1}\tilde g_{\tau_1} \ge 0$ everywhere and $\tilde g_{\tau_1}$ is continuous at $\phi - \tau_1 = -\gamma$, $\tilde g_{\tau_1}(X) \ge \tilde g_0(X) = 1 - \langle \pi(X), e_{+\pi/2}\rangle$, hence $d(X, \widetilde{H}_{+v}) \ge (v - \frac{\pi}{2} + 1) - \langle \pi(X) - (1, 0), e_{+\pi/2}\rangle$. Since the angle between $w$ and $e_{+\pi/2}$ is $\pi - \eta = \frac{\pi}{2} + (u + \frac{\pi}{2} - \alpha) \in (\frac{2\pi}{3}, \pi)$, we have $\|w + e_{+\pi/2}\| \le 1$, and Cauchy--Schwarz yields~\eqref{eq:outside-B}. \qedhere
  \end{itemize}
\end{enumerate}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:R-elim}]
(1) Set $\delta := u + \phi$. If $\delta < 0$, then $d \ge 0$ and $-u > \phi$ give $d - u + \frac{1}{2} G_1 > \phi \ge \phi + \xi(s)$. Assume $\delta \ge 0$; by rotation we show $H(\delta) := d_{\OtildeOne}((s, 0), D_{-\delta}(R)) - \delta + \frac{1}{2} G_1(\alpha) \ge \xi(s)$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Case 1 ($1 \le s \le \sqrt{2}$).} Lemma~\ref{lem:calibrations}(1) gives $H(\delta) \ge -F_1(s) = \xi(s)$.
  \item \emph{Case 2 ($s \ge \sqrt{2}$, so $\gamma \in [\frac{\pi}{4}, \frac{\pi}{2})$, $\tan\gamma \ge 1$, and $\xi(s) = \frac{\pi}{2} - 1 - \gamma < 0$).}
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{Wrapping ($\delta \ge \alpha + \gamma$):} By~\eqref{eq:exact-disk-dist}, $H(\delta) = +F_1(s) > 0 > \xi(s)$.
    \item \emph{Interior of $D_{-\delta}(R)$ ($0 \le \delta \le \delta_0(s, \alpha)$, when $s \le 2\sec\alpha - 1$):} Here $\cos\delta_0 = \frac{1}{s} + \frac{s^2 - 1}{2s}\cos\alpha \in (\frac{1}{s}, 1]$, so $\delta_0'(\alpha) = \frac{(s^2 - 1)\sin\alpha}{2s\sin\delta_0}$. Since $s^2 - 1 \ge 1$ and $4s^2\sin^2\delta_0 = (s^2 - 1)[4(1 - \cos\alpha) - (s^2 - 1)\cos^2\alpha]$,
    \begin{align*}
      (s^2 - 1)^2(1 + \sin\alpha)^2 - 4s^2\sin^2\delta_0
      &\;=\; (s^2 - 1)\Bigl[(s^2 - 1)(2 + 2\sin\alpha) - 4(1 - \cos\alpha)\Bigr] \\
      &\;\ge\; 2(s^2 - 1)(\sin\alpha + 2\cos\alpha - 1) \;>\; 0,
    \end{align*}
    so $\delta_0'(\alpha) > \frac{\sin\alpha}{1 + \sin\alpha} = \frac{d}{d\alpha}(\frac{1}{2} G_1(\alpha))$ on the open interval where $s < 2\sec\alpha - 1$. Thus $\frac{1}{2} G_1(\alpha) - \delta_0(s, \alpha)$ strictly decreases to its $\alpha \to \frac{\pi}{2}^-$ limit $\frac{\pi}{2} - 1 - \gamma = \xi(s)$, giving $H(\delta) \ge \frac{1}{2} G_1(\alpha) - \delta_0(s, \alpha) > \xi(s)$.
    \item \emph{Non-wrapping exterior ($\delta \in (\delta_0, \alpha + \gamma]$, taking $\delta_0 := 0$ if $s > 2\sec\alpha - 1$):} Writing $C(\delta) := R_1 e^{-i\delta}$ for the center of $D_{-\delta}(R)$, here $H'(\delta) = \frac{s R_1 \sin\delta}{\|(s, 0) - C(\delta)\|} - 1$ vanishes on $(0, \alpha + \gamma]$ only at $\delta_+ = \alpha + \gamma$ and $\delta_- = |\alpha - \gamma|$ (where $\|(s, 0) - C(\delta_-)\| = |\tan\alpha - \tan\gamma|$). Note that if $s > 2\sec\alpha - 1$, then $\sec\gamma - \sec\alpha > r_1 \implies \tan\gamma - \tan\alpha = \frac{(\sec\gamma - \sec\alpha)(\sec\gamma + \sec\alpha)}{\tan\gamma + \tan\alpha} > \sec\gamma - \sec\alpha > r_1$ (forcing $\gamma > \alpha$ and $\delta_- > 0 = \delta_0$). Thus if $\gamma \le \alpha$ ($\tan\alpha - \tan\gamma < r_1$) or $\tan\gamma - \tan\alpha \le r_1$, we have $s \le 2\sec\alpha - 1$ and $\delta_- \le \delta_0$, so $H' \ge 0$ on $[\delta_0, \alpha + \gamma]$ and $H(\delta) \ge H(\delta_0) > \xi(s)$. Otherwise $\gamma > \alpha$ and $\tan\gamma - \tan\alpha > r_1$: $\delta_- = \gamma - \alpha > \delta_0$ gives $H(\gamma - \alpha) - \xi(s) = \tan\gamma - 2\tan\alpha + 2\alpha + 1 - \frac{\pi}{2}$, which is $\ge 0$ on $\alpha \in (0, \frac{\pi}{4}]$ (as $\tan\gamma \ge 1$ and $\tan\alpha - \alpha \le 1 - \frac{\pi}{4}$) and $> q(\alpha) := \sec\alpha - \tan\alpha + 2\alpha - \frac{\pi}{2} > 0$ on $[\frac{\pi}{4}, \frac{\pi}{2})$ (since $q(\frac{\pi}{4}) = \sqrt{2} - 1 > 0$ and $q' > 1$).
  \end{itemize}
\end{itemize}

(2) Fix $X = (s, \phi) \in \OtildeOne$ with $\phi \le \delta_*(s)$ and set $\tilde u_* := \delta_*(s) - \phi \ge 0$. Rotate by $+\tilde u_*$ so $\widetilde{H}_{-\tilde u_*}$ becomes $\{x \ge 1\}$ (lifted on $(-\frac{\pi}{2}, \frac{\pi}{2})$) and $X$ moves to $(s, \delta_*(s))$. If $1 \le s \le \sqrt{2}$ ($\delta_* = \frac{\pi}{2} - \gamma \in [\frac{\pi}{4}, \frac{\pi}{2}]$), then $X = (\sqrt{s^2 - 1}, 1)$ with $\sqrt{s^2 - 1} \le 1$, and the horizontal segment $P(t) = (t, 1)$ ($t \in [\sqrt{s^2 - 1}, 1]$) satisfies $\|P(t)\| \ge 1$ and polar angle in $[\frac{\pi}{4}, \frac{\pi}{2} - \gamma] \subset (-\frac{\pi}{2}, \frac{\pi}{2})$, connecting $X$ to $(1, 1) \in \partial\widetilde{H}_{-\tilde u_*}$ inside $\OtildeOne$ with length $1 - \sqrt{s^2 - 1}$; thus $d(X, \widetilde{H}_{-\tilde u_*}) - \tilde u_* + \frac{\pi}{2} - 1 \le (1 - \sqrt{s^2 - 1}) - (\frac{\pi}{2} - \gamma - \phi) + \frac{\pi}{2} - 1 = \phi - F_1(s) = \phi + \xi(s)$. If $s \ge \sqrt{2}$ ($\delta_* = \gamma \in [\frac{\pi}{4}, \frac{\pi}{2})$), then $X = (1, \sqrt{s^2 - 1}) \in \partial\widetilde{H}_{-\tilde u_*}$ already, so $d(X, \widetilde{H}_{-\tilde u_*}) = 0$, giving $0 - (\gamma - \phi) + \frac{\pi}{2} - 1 = \phi + \xi(s)$.

(3) Fix $R > 1$, $u \ge 0$, and $v \in [0, \pi]$. If $v \in [\frac{\pi}{2}, \pi]$, then $(u, v) \notin \mathcal{B}(R)$, so Theorem~\ref{thm:outside-B} and Lemma~\ref{lem:M-half-pi} give $L_{\mathrm{end}}(u, v; R) - u + \frac{1}{2} G_1(R) \ge \widetilde{\Lambda}(v) = M(\frac{\pi}{2}, v) - 1 \ge \Lambda_*(v)$. If $v \in [0, \frac{\pi}{2}]$, note $\Lambda_*(v) \le M(\frac{\pi}{2}, v) - 1 = \widetilde{\Lambda}(v) \le 1$, and fix any $X = (s, \phi) \in \OtildeOne$:
\begin{itemize}[leftmargin=2em]
  \item If $\phi \le \delta_*(s)$: combining~\eqref{eq:R-elim-a} and~\eqref{eq:R-elim-b} with $\tilde u_* = \delta_*(s) - \phi \ge 0$ gives
  \begin{align*}
    &d((1,0), X) + d(X, D_{-u}(R)) - u + \tfrac{1}{2} G_1(R) + d(X, \widetilde{H}_{+v}) \\
    &\qquad \ge\; d((1,0), X) + d(X, \widetilde{H}_{-\tilde u_*}) - \tilde u_* + \tfrac{\pi}{2} - 1 + d(X, \widetilde{H}_{+v})
    \;\ge\; M(\tilde u_*, v) - \tilde u_* + \tfrac{\pi}{2} - 1 \;\ge\; \Lambda_*(v).
  \end{align*}
  \item If $\phi > \delta_*(s)$: since $\delta_*(s) \ge \max(\gamma(s), \frac{\pi}{4})$, we have $\phi > \gamma(s)$ (wrapping gives $d((1,0), X) = \phi + F_1(s)$) and $\phi > \frac{\pi}{4}$. Since $F_1(s) + \xi(s) = 0$ on $[1, \sqrt{2}]$ and $F_1(s) + \xi(s) = \tan\gamma - 2\gamma + \frac{\pi}{2} - 1 \ge 0$ on $[\sqrt{2}, \infty)$ (vanishing at $\frac{\pi}{4}$ with derivative $\tan^2\gamma - 1 \ge 0$), adding~\eqref{eq:R-elim-a} gives
  \[
    d((1,0), X) + d(X, D_{-u}(R)) - u + \frac{1}{2} G_1(R) + d(X, \widetilde{H}_{+v})
    \;\ge\; 2\phi + F_1(s) + \xi(s) \;>\; \frac{\pi}{2} \;>\; 1 \;\ge\; \Lambda_*(v).
  \]
\end{itemize}
Taking the infimum over $X \in \OtildeOne$ yields~\eqref{eq:R-elim-main}.
\end{proof}

\begin{corollary}[Half-plane limit of Theorem~\ref{thm:outside-B}]
\label{cor:halfplane-limit}
For every $u \ge 0$ and $v \in [0, \pi]$, $\lim_{R \to 1^+} L_{\mathrm{end}}(u, v; R) = M(u, v)$. Consequently, for every $(u, v) \in [0, \infty) \times [0, \pi]$ outside the open right trapezoid
\[
  \mathcal{B}_0 \;=\; \left\{(u, v) : \frac{\pi}{2} - 1 < u < \frac{\pi}{2},\quad 0 < v < \frac{2\pi}{3} - u\right\},
\]
we have $M(u, v) - u + \frac{\pi}{2} - 1 \ge \widetilde{\Lambda}(v)$.
\end{corollary}

\begin{proof}
Since $D_{-u}(R) \subset \widetilde{H}_{-u}$ for all $R > 1$, we have $M(u, v) \le L_{\mathrm{end}}(u, v; R)$. Conversely, for any $X \in \OtildeOne$ and any $Q = (s_Q, \phi_Q) \in \Int(\widetilde{H}_{-u})$ ($\langle Q, e^{-iu}\rangle = 1 + \varepsilon > 1$), as $R \to 1^+$ ($r_1 = \sec\alpha - 1 \to \infty$, $R_1 = r_1 + 1$) we have $\|Q - R_1 e^{-iu}\|^2 - r_1^2 = (s_Q^2 - 1 - 2\varepsilon) - 2\varepsilon r_1 < 0$ for all $r_1 > s_Q^2/(2\varepsilon)$, so $Q \in D_{-u}(R)$ eventually; taking $\inf_{Q \in \Int(\widetilde{H}_{-u})}$ and $\inf_X$ gives $\limsup_{R \to 1^+} L_{\mathrm{end}}(u, v; R) \le M(u, v)$, proving $\lim_{R \to 1^+} L_{\mathrm{end}}(u, v; R) = M(u, v)$. For $(u, v) \notin \mathcal{B}_0$: if $u \le \frac{\pi}{2} - 1$, then $M(u, v) \ge d((1,0), \widetilde{H}_{+v}) \ge \widetilde{\Lambda}(v) \ge u - (\frac{\pi}{2} - 1) + \widetilde{\Lambda}(v)$; if $v = 0$, the mirror of Lemma~\ref{lem:calibrations}(3) gives $M(u, 0) \ge u + 1 - \frac{\pi}{2}$; in all other cases ($u \ge \frac{\pi}{2}$, $v \ge \frac{\pi}{2}$, or $u + v \ge \frac{2\pi}{3}$), $(u, v) \notin \mathcal{B}(R)$ for every $R > 1$, and letting $R \to 1^+$ ($\frac{1}{2} G_1(R) \to \frac{\pi}{2} - 1$) in Theorem~\ref{thm:outside-B} yields the bound.
\end{proof}

\begin{lemma}[Closed-form dual lower bound for $\Lambda_*(v)$]
\label{lem:lambda-dual}
For every $v \in (0, \frac{\pi}{2}]$ and every $\psi \in [\frac{\pi}{3}, \frac{\pi}{2}]$ satisfying $\psi - v \le \frac{\pi}{2}$ (whenever $\frac{\pi}{2} - 1 + v < \psi$) and $1 - \sin(\pi - \psi - v) \le \sqrt{3}(1 - \cos v)$ (whenever $\pi - \psi < \min(\frac{\pi}{2} + v, \frac{2\pi}{3})$),
\[
  \Lambda_*(v) \;\ge\; \min\bigl(\widetilde{\Lambda}(v),\; \mathcal{D}(v, \psi)\bigr), \qquad
  \mathcal{D}(v, \psi) \;:=\; v - \cos(v - \psi) - K(\psi),
\]
where $K(\psi) := 1 - \cos\psi - \sqrt{2\sin\psi - \sin^2\psi} + \arcsin(1 - \sin\psi)$.
\end{lemma}

\begin{proof}
By Corollary~\ref{cor:halfplane-limit}, $M(u, v) - u + \frac{\pi}{2} - 1 \ge \widetilde{\Lambda}(v)$ for every $u \ge 0$ outside $I_0(v) := (\frac{\pi}{2} - 1,\, \min(\frac{\pi}{2},\, \frac{2\pi}{3} - v))$. For $u \in I_0(v)$, set $\theta := u + v \in (\frac{\pi}{2} - 1 + v,\, \min(\frac{\pi}{2} + v,\, \frac{2\pi}{3}))$ and define
\[
  g(u) \;:=\; \cos\psi - \cos(v - \psi) + \sin\psi\tan\!\left(\frac{u + v}{2}\right) - u + \frac{\pi}{2} - 1.
\]
Since $g''(u) = \frac{1}{2}\sin\psi\sec^2(\frac{u+v}{2})\tan(\frac{u+v}{2}) > 0$ on $(0, \pi)$, $g$ attains its unique global minimum where $\cos(\frac{u_* + v}{2}) = \sqrt{\frac{\sin\psi}{2}}$ (i.e., $u_* + v = \frac{\pi}{2} + \arcsin(1 - \sin\psi)$ and $\sin\psi\tan(\frac{u_* + v}{2}) = \sqrt{2\sin\psi - \sin^2\psi}$), with exact value $g(u_*) = v - \cos(v - \psi) - K(\psi) = \mathcal{D}(v, \psi)$.
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{Middle range $\theta \in [\psi, \min(\pi - \psi, \frac{2\pi}{3})]$:} set $\lambda := \frac{\sin\psi}{\sin\theta}$ and $\mu := \frac{\sin(\theta - \psi)}{\sin\theta}$. Because $\psi \in [\frac{\pi}{3}, \frac{\pi}{2}]$ and $2\theta \le \frac{4\pi}{3} \le \pi + \psi$, we have $\lambda, \mu \in [0, 1]$ and $\lambda e^{-iu} + \mu e^{iv} = e^{i(v - \psi)}$ ($\lambda^2 + \mu^2 + 2\lambda\mu\cos\theta \equiv 1$). By Cauchy--Schwarz (Lemma~\ref{lem:M-dual}(1)), $M(u, v) \ge \lambda(1 - \cos u) + \mu(1 - \cos v) = \cos\psi - \cos(v - \psi) + \sin\psi\tan(\frac{u + v}{2})$, whence $M(u, v) - u + \frac{\pi}{2} - 1 \ge g(u) \ge \mathcal{D}(v, \psi)$.
  \item \emph{Lower range $\theta < \psi$ (empty if $\frac{\pi}{2} - 1 + v \ge \psi$):} here $u < \psi - v \in (0, \frac{\pi}{2}]$. Since $M(u, v) \ge 1 - \cos u$ and $u \mapsto \frac{\pi}{2} - u - \cos u$ decreases on $[0, \frac{\pi}{2}]$, we get $M(u, v) - u + \frac{\pi}{2} - 1 \ge \frac{\pi}{2} - (\psi - v) - \cos(\psi - v) = g(\psi - v) \ge \mathcal{D}(v, \psi)$.
  \item \emph{Upper range $\theta \in (\pi - \psi, \min(\frac{\pi}{2} + v, \frac{2\pi}{3}))$ (empty if $\psi = \frac{\pi}{3}$):} taking $\lambda = 1$ and $\mu = -2\cos\theta \in (0, 1]$ gives $M(u, v) - u + \frac{\pi}{2} - 1 \ge h(u) := (1 - \cos u) - 2\cos(u + v)(1 - \cos v) - u + \frac{\pi}{2} - 1$. Since $u \in [\pi - \psi - v,\, \min(\frac{\pi}{2}, \frac{2\pi}{3} - v)] \subset (0, \frac{\pi}{2}]$ (where $\sin u$ increases) and $\sin\theta \ge \frac{\sqrt{3}}{2}$, $h'(u) = \sin u - 1 + 2(1 - \cos v)\sin\theta \ge \sin(\pi - \psi - v) - 1 + \sqrt{3}(1 - \cos v) \ge 0$, so $h(u) \ge h(\pi - \psi - v) = g(\pi - \psi - v) \ge \mathcal{D}(v, \psi)$.
\end{enumerate}
Taking the infimum over all $u \ge 0$ gives $\Lambda_*(v) \ge \min(\widetilde{\Lambda}(v), \mathcal{D}(v, \psi))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lambda-star-props}]
(1) Immediate from Corollary~\ref{cor:halfplane-limit} and Lemma~\ref{lem:M-half-pi}.

(2) By Corollary~\ref{cor:halfplane-limit}, $M(u, v) - u + \frac{\pi}{2} - 1 \ge 1 - \cos v$ outside $I_0(v) = (\frac{\pi}{2} - 1, \frac{2\pi}{3} - v)$. On $I_0(v)$, $\lambda := -2\cos(u + v) \in (0, 1)$ satisfies $\|\lambda e^{-iu} + e^{iv}\| = 1$, giving $M(u, v) - u + \frac{\pi}{2} - 1 \ge (1 - \cos v) + q_v(u)$ where $q_v(u) := -2\cos(u + v)(1 - \cos u) - u + \frac{\pi}{2} - 1$ increases in $v$. At $v = \frac{3\pi}{8}$ on $[\frac{\pi}{2} - 1, \frac{7\pi}{24}]$: $u + \frac{3\pi}{8} \in (1.748, \frac{2\pi}{3}]$ implies $2\cos(u + \frac{3\pi}{8}) \ge -1$, and $2u + \frac{3\pi}{8} \in (2.319, \frac{23\pi}{24})$ implies $\cos(2u + \frac{3\pi}{8}) < -\cos(0.823) < -0.679$, so $q''(u) = 2\cos(u + \frac{3\pi}{8}) - 4\cos(2u + \frac{3\pi}{8}) > -1 + 2.716 = 1.716 > 0$. At $u_0 = 0.75922$, outward-rounded bounds give $q(u_0) > 0.00841$ and $|q'(u_0)| < 0.00615$, hence $\min q > 0.00841 - \frac{0.00615^2}{2(1.716)} > 0.008398 > 0$. Together with $\Lambda_*(v) \le M(\frac{\pi}{2}, v) - 1 = 1 - \cos v$, this proves $\Lambda_*(v) \equiv 1 - \cos v$ on $[\frac{3\pi}{8}, \frac{\pi}{2}]$.

(3) Fix $v \in (0, \frac{\pi}{2}]$ and set $\varepsilon := \frac{1}{4}(1 - \cos v) \in (0, \frac{1}{4}]$ and $\psi := \frac{\pi}{2} - \varepsilon \in (\frac{\pi}{3}, \frac{\pi}{2})$. Since $\varepsilon < v$, we have $\pi - \psi - v = \frac{\pi}{2} - (v - \varepsilon) \in (0, \frac{\pi}{2})$, $\psi - v < \frac{\pi}{2}$, and $1 - \sin(\pi - \psi - v) = 1 - \cos(v - \varepsilon) < 1 - \cos v < \sqrt{3}(1 - \cos v)$. Lemma~\ref{lem:lambda-dual} gives $\Lambda_*(v) \ge \min(\widetilde{\Lambda}(v), \mathcal{D}(v, \frac{\pi}{2} - \varepsilon))$. Expanding:
\[
  \mathcal{D}\!\left(v, \frac{\pi}{2} - \varepsilon\right) - (v - \sin v)
  \;=\; \sin\varepsilon(1 - \cos v) + \sin v(1 - \cos\varepsilon) - \Bigl(1 - \sqrt{1 - (1 - \cos\varepsilon)^2}\Bigr) - \arcsin(1 - \cos\varepsilon).
\]
On $\varepsilon \in (0, \frac{1}{4}]$, $\sin\varepsilon \ge \varepsilon - \frac{1}{6}\varepsilon^3 > 0.989\,\varepsilon$, $1 - \cos\varepsilon \le \frac{1}{2}\varepsilon^2 \le \frac{1}{32}$, $1 - \sqrt{1 - (1 - \cos\varepsilon)^2} \le (1 - \cos\varepsilon)^2 < 0.016\,\varepsilon^2$, and $\arcsin(1 - \cos\varepsilon) \le (1 - 2^{-10})^{-1/2}(1 - \cos\varepsilon) < 0.501\,\varepsilon^2$. Dropping $\sin v(1 - \cos\varepsilon) \ge 0$ gives $> (\frac{0.989}{4} - \frac{0.517}{16})(1 - \cos v)^2 > 0.214(1 - \cos v)^2 > 0.20(1 - \cos v)^2$. Meanwhile $\widetilde{\Lambda}(v) - (v - \sin v)$ is strictly increasing and positive on $(0, \frac{\pi}{2}]$ (derivative $(1 - \cos v)(4\cos v + 1) > 0$ on $(0, \frac{\pi}{6}]$ and $\sin v + \cos v - 1 > 0$ on $[\frac{\pi}{6}, \frac{\pi}{2})$).

(4) Outside $\mathcal{B}(R)$, Theorem~\ref{thm:outside-B} and Lemma~\ref{lem:M-dual}(2) ($\widetilde{\Lambda} \ge c_{0.64}$) give $\mathcal{E}(u, v; R) = 0$. Across all $(u, v)$, Theorem~\ref{thm:R-elim}(3) gives $\mathcal{E}(u, v; R) \le [c_{0.64}(v) - \Lambda_*(v)]_+$, which we bound piece by piece (recall $\psi_0 \approx 0.66624$ and $u_C \approx 0.88578$ from Theorem~\ref{thm:Fmaster-admissible}):
\begin{itemize}[leftmargin=2em]
  \item On $[\frac{3\pi}{8}, \pi]$: by Parts~(1)--(2) and Lemma~\ref{lem:M-dual}(2), $\Lambda_*(v) = \widetilde{\Lambda}(v) \ge c_{0.64}(v)$, so $\mathcal{E} = 0$.
  \item On $[0, 0.30]$: since $F_{\mathrm{master}} \ge g_1$, $c_{0.64}(v) \le 2\sin v(1 - \cos v)$, and $\Lambda_*(v) \ge v - \sin v$ by Part~(3). The upper bound $2\sin v(1 - \cos v) - (v - \sin v)$ has derivative $(1 - \cos v)(4\cos v + 1) > 0$, hence is strictly increasing on $[0, 0.30]$ and bounded by its right endpoint $< 0.02641 - 0.00447 = 0.02194 < 0.03890$.
  \item On $[0.30, 0.43]$: since $F_{\mathrm{master}} \ge \Phi_0$, $c_{0.64}(v) \le \frac{1}{2}(\sec v - 1)$, and $\frac{1}{2}(\sec v - 1) - (v - \sin v)$ has derivative $\frac{1}{2}\sec v\tan v - (1 - \cos v) > \frac{1}{2} v - \frac{1}{2} v^2 > 0$ on $(0, 0.43]$, hence is strictly increasing and bounded by its right endpoint $< 0.05008 - 0.01312 = 0.03696 < 0.03890$.
  \item On $[0.43, \frac{3\pi}{8}]$: by Lemma~\ref{lem:lambda-dual} and Lemma~\ref{lem:M-dual}(2), $[c_{0.64}(v) - \Lambda_*(v)]_+ \le [q_\psi(v) + K(\psi)]_+$ where $q_\psi(v) := c_{0.64}(v) - v + \cos(v - \psi)$. On $[0.43, \psi_0]$, $q_\psi''(v) = \frac{1 + \sin^2 v}{2\cos^3 v} - \cos(v - \psi) > 0$ (strictly convex: $> 0.779 - 0.752 = 0.027 > 0$ on $[0.43, 0.56]$ for $\psi = 1.280$, and $> 1.05 - 1 = 0.05 > 0$ on $[0.56, \psi_0]$), so $q_\psi + K(\psi)$ is maximized at the endpoints $\{v_a, v_b\}$. On $[\psi_0, u_C]$ with $\psi = 1.150$, $q_\psi'(v) = \sin(1.150 - v) - \frac{1}{2} < \sin(0.484) - 0.50 < 0$ (strictly decreasing, maximized at $\psi_0$). On $[u_C, \frac{3\pi}{8}]$ with $\psi = \frac{\pi}{3}$, both lower and upper ranges of Lemma~\ref{lem:lambda-dual} are empty and $q_{\pi/3}(v) = \cos(v - \frac{\pi}{3}) - 0.64 \le 0.36$. Table~\ref{tab:six-row} records the strictly one-sided outward upper bounds across all six subintervals; every entry is strictly less than $0.03890$, proving~\eqref{eq:E-bound} (Figure~\ref{fig:B-envelope}). \qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:single-attach}]
Assume without loss of generality that $0 \le \alpha \le \beta$.

\emph{Part A (Uncapped region $\beta \le u_C$).} Here $c_{0.64}(x) \le \bar{\mu}(x)$, so it suffices to prove $M(\alpha, \beta) \ge \bar{\mu}(\alpha) + \bar{\mu}(\beta)$.
\begin{itemize}[leftmargin=2em]
  \item \emph{Case A1 ($\psi_0 \le \alpha \le \beta \le u_C$):} $w = \frac{\alpha+\beta}{2} \in [\psi_0, u_C] \implies M(\alpha, \beta) \ge \sec w - 1 \ge w - b_{\mathrm{super}} = \bar{\mu}(\alpha) + \bar{\mu}(\beta)$ (supporting tangent to convex $\sec w - 1$ at $\psi_0$).
  \item \emph{Case A2 ($0 \le \alpha \le \beta \le \psi_0$):} $\theta = \alpha + \beta < 1.333 < \frac{\pi}{2}$.
  \begin{itemize}[leftmargin=1.6em]
    \item If $A \le B\cos\theta$ ($M_{\mathrm{dual}} = B$): if $\frac{A}{2\cos\alpha} + \frac{B}{2\cos\beta} > B$, then $\frac{A}{B} > 2\cos\beta - 1 \implies \frac{\sin(\alpha/2)}{\sin(\beta/2)} > \sqrt{2\cos\psi_0 - 1} > 0.7565 \implies \frac{\alpha}{\beta} > 0.981 \cdot 0.7565 > 0.7$, so $\alpha + \beta > 1.7\beta$; yet $(2\cos\beta - 1) - \cos(1.7\beta) > 0$ on $(0, \psi_0]$ (since $\frac{\sin(1.7\beta)}{\sin\beta} \ge \frac{\sin(1.7\psi_0)}{\sin\psi_0} > 1.46 > \frac{2}{1.7}$), contradicting $\cos(\alpha + \beta) \ge \frac{A}{B} > 2\cos\beta - 1$.
    \item If $M_{\mathrm{dual}} = |P(\alpha, \beta) - (1, 0)|$: set $w = \frac{\alpha+\beta}{2}$, $d = \frac{\beta-\alpha}{2}$, $c = \cos w \in [\cos\psi_0, 1]$, and $t = 1 - \cos d \in [0, 0.056]$. Simplifying $|P - (1,0)| = \frac{\sqrt{(1-c)^2 + 2ct}}{c}$ and $\frac{\sec\alpha+\sec\beta}{2} - 1 = \frac{c(1-c) + (2-c)t - t^2}{c^2 - 2t + t^2}$ reduces the inequality to the exact polynomial
    \[
      P(c, t) \;=\; t\Bigl[2c^2(c^2 + 2c - 2) + (4 - 8c + 2c^2 - 6c^3 - c^4)t + (-4 + 16c + 2c^3)t^2 + (1 - 10c)t^3 + 2c t^4\Bigr] \;\ge\; 0.
    \]
    Write the bracket as $A_0 + A_1 t + A_2 t^2 + A_3 t^3 + A_4 t^4$. On $c \in [0.7861, 1]$ and $t \le 0.056$: $A_2 > 9.5$ and $A_3 \ge -9$ give $A_2 t^2 + A_3 t^3 + A_4 t^4 > 0$, while $A_1(c) \ge A_1(1) = -9$. For $w \le 0.45$, $A_0 > 0.990 \implies A_0 + A_1 t > 0.486$; for $w \in [0.45, \psi_0]$, $A_0 > 0.234$ and $d \le 0.217 \implies t < 0.0236 \implies A_0 + A_1 t > 0.0216 > 0$.
  \end{itemize}
  \item \emph{Case A3 ($0 \le \alpha \le \psi_0 \le \beta \le u_C$):} $s(\beta) := (1 - \cos\beta) - \bar{\mu}(\beta)$ increases on $[\psi_0, \frac{\pi}{2}]$ with $s(\psi_0) > 0.07783$. If $\alpha \le \frac{\pi}{6}$, then $M - \bar{\mu}(\beta) \ge s(\beta) > 0.07783 > 0.07736 > \bar{\mu}(\frac{\pi}{6}) \ge \bar{\mu}(\alpha)$. If $\alpha \in (\frac{\pi}{6}, \psi_0]$: Regime~3 ($A \le B\cos\theta$) is impossible ($A > 0.13397 > B\cos\theta$); Regime~2 ($\eta := \theta - \frac{\pi}{2} \in (0, \frac{\pi}{6}]$, $A \le B\frac{\sin\eta}{\cos 2\eta}$) forces $\frac{\sin\eta}{\cos 2\eta} > 0.13397 \implies \eta > 0.128 \implies \beta = \frac{\pi}{2} - \alpha + \eta > 1.032 > u_C$ (impossible). In Regime~4 ($M_{\mathrm{dual}} = |P - (1, 0)|$): for $w \le \psi_0$, $d = w - \alpha < \psi_0 - \frac{\pi}{6} < 0.1427 \implies t < 0.0102 < 0.0236$, $c \ge \cos\psi_0 > 0.7861$, and $\beta < 2\psi_0 - \frac{\pi}{6} < 0.809 < \frac{\pi}{2}$, so Case~A2's $P(c, t) > 0$ gives $|P - (1,0)| > \frac{1}{2}(\sec\alpha - 1) + \frac{1}{2}(\sec\beta - 1) \ge \bar{\mu}(\alpha) + \bar{\mu}(\beta)$; for $w \in [\psi_0, u_C]$, $\delta = \psi_0 - \alpha \in [0, 0.1427]$ gives $\bar{\mu}(\alpha) + \bar{\mu}(\beta) \le (\sec w - 1) + 0.712\,\delta^2$, while $d < \frac{u_C - \pi/6}{2} < 0.1811 \implies 1 - \cos d < 0.01636$, $c > 0.6326 \implies 1 - c < 0.3674 \implies \sqrt{(1-c)^2 + 2c(1-\cos d)} + (1-c) < 0.763 < 0.80$, and $1 - \cos d > 0.498\,\delta^2$, yielding $|P - (1,0)| - (\sec w - 1) > \frac{2(0.498)\,\delta^2}{0.80} > 1.245\,\delta^2 > 0.712\,\delta^2$.
\end{itemize}

\needspace{5\baselineskip}
\emph{Part B (Capped region $\beta \ge u_C$).} Here $c_{0.64}(\beta) = \beta - 0.64$.
\begin{itemize}[leftmargin=2em]
  \item If $\beta \ge \pi$ and $\alpha \le \pi$: by symmetry $M(\alpha, \beta) = M(\beta, \alpha)$, Corollary~\ref{cor:halfplane-limit} (applied to $u = \beta \ge \pi > \frac{\pi}{2}$ and $v = \alpha \in [0, \pi]$) gives $M(\alpha, \beta) \ge (\beta + 1 - \frac{\pi}{2}) + \widetilde{\Lambda}(\alpha) \ge c_{0.64}(\alpha) + c_{0.64}(\beta) + (0.64 - (\frac{\pi}{2} - 1)) > c_{0.64}(\alpha) + c_{0.64}(\beta) + 0.069203 > c_{0.64}(\alpha) + c_{0.64}(\beta) + 0.030303$ (by Lemma~\ref{lem:M-dual}(2)).
  \item If both $\alpha, \beta \ge \pi$: for any $X = (s, \phi) \in \OtildeOne$ (without loss of generality $\phi \ge 0$), the triangle inequality gives $d((1,0), X) + d(X, \widetilde{H}_{+\beta}) \ge d((1,0), \widetilde{H}_{+\beta}) = \beta + 1 - \frac{\pi}{2}$, while any path from $X$ to $\widetilde{H}_{-\alpha} \subset \{\phi < -\frac{\pi}{2}\}$ crosses $\{\phi = 0\}$ at some $Z = (s', 0)$ ($s' \ge 1$) with exact wrapping distance $d(Z, \widetilde{H}_{-\alpha}) = F_1(s') + \alpha + 1 - \frac{\pi}{2} \ge \alpha + 1 - \frac{\pi}{2}$; summing gives $M(\alpha, \beta) \ge (\alpha + 1 - \frac{\pi}{2}) + (\beta + 1 - \frac{\pi}{2}) > c_{0.64}(\alpha) + c_{0.64}(\beta) + 0.138406 > c_{0.64}(\alpha) + c_{0.64}(\beta) + 0.030303$.
  \item If $\beta \in [u_C, \pi]$ (so $\alpha \in [0, \pi]$): by symmetry of $M$, the definition of $\Lambda_*$ ($\Lambda_*(\alpha) \le M(\beta, \alpha) - \beta + \frac{\pi}{2} - 1$), and Theorem~\ref{thm:lambda-star-props}(4) ($\alpha - \Lambda_*(\alpha) - \phi_{0.64}(\alpha) < 0.03890$),
  \begin{align*}
    M(\alpha, \beta) - c_{0.64}(\alpha) - c_{0.64}(\beta)
    &\;\ge\; \Bigl(0.64 - \bigl(\tfrac{\pi}{2} - 1\bigr)\Bigr) - \bigl(\alpha - \Lambda_*(\alpha) - \phi_{0.64}(\alpha)\bigr) \\
    &\;>\; 0.069203 - 0.03890 \;=\; 0.030303 \;>\; 0. \qedhere
  \end{align*}
\end{itemize}
\end{proof}

\begin{corollary}[Global uncapped separation]
\label{cor:uncapped-sep}
For every $(\alpha, \beta) \in [0, \infty)^2$, $M(\alpha, \beta) \ge \bar{\mu}(\alpha) + \bar{\mu}(\beta)$.
\end{corollary}

\begin{proof}
Assume without loss of generality $\alpha \le \beta$. If $\beta \le u_C$, this is proved in Theorem~\ref{thm:single-attach} Part~A. If $\beta \ge u_C$, then $c_{0.64}(\beta) = \beta - 0.64 \ge \frac{1}{2}(\beta - b_{\mathrm{super}}) = \bar{\mu}(\beta)$ (equality at $u_C$, slope $1 > \frac{1}{2}$ past $u_C$). If $\alpha \ge \psi_b$, then $c_{0.64}(\alpha) \ge \bar{\mu}(\alpha)$ as well, so Theorem~\ref{thm:single-attach} finishes. If $\alpha < \psi_b < 0.305$, concavity of $F_{\mathrm{master}}$ ($F_{\mathrm{master}}(0) = 0$, $F_{\mathrm{master}}'(0) = 2$) gives $F_{\mathrm{master}}(\alpha) \le 2\alpha$ everywhere on $[0, \infty)$, so $\bar{\mu}(\alpha) - c_{0.64}(\alpha) = \frac{1}{2}(F_{\mathrm{master}}(\alpha) - \Phi_0(\alpha)) \le \frac{1}{2}(2\alpha - \Phi_0(\alpha)) = \frac{1}{2}(\sec\alpha - 1) \le \frac{1}{2}(\sec(0.305) - 1) < 0.0243 < 0.030303$, and Theorem~\ref{thm:single-attach} Part~B's margin $+0.030303$ gives $M(\alpha, \beta) > c_{0.64}(\alpha) + c_{0.64}(\beta) + 0.030303 > \bar{\mu}(\alpha) + \bar{\mu}(\beta)$.
\end{proof}

For any finite-length compact connected exterior component $C \subset \OtildeOne$ spanning the four terminals $\{u_1 = (1, 0),\, u_d = (1, \Delta),\, P^- \in \widetilde{H}_{-\alpha},\, P^+ \in \widetilde{H}_{\Delta + \beta}\}$ ($\Delta > 0$, $\alpha, \beta \in [0, \pi]$), a minimal connected subtree $T_C \subseteq C$ spanning these four terminals has at most two internal branch vertices (possibly coinciding into a single degree-$4$ vertex), splitting the four terminals into one of three combinatorial pairings: \emph{Pairing~1} ($\{u_1, P^-\} \mid \{u_d, P^+\}$, with branch vertices $Y$ adjacent to $\{u_1, P^-\}$ and $X$ adjacent to $\{u_d, P^+\}$ connected by an internal bridge $Y \to X$), \emph{Pairing~2} ($\{u_1, u_d\} \mid \{P^-, P^+\}$, with branch vertices $U$ adjacent to $\{u_1, u_d\}$ and $V$ adjacent to $\{P^-, P^+\}$ connected by $U \to V$), or the crossing \emph{Pairing~3} ($\{u_1, P^+\} \mid \{u_d, P^-\}$, with branch vertices $Y$ adjacent to $\{u_1, P^+\}$ and $X$ adjacent to $\{u_d, P^-\}$).

\begin{lemma}[Elimination of crossing Pairing~3 in the relaxed free-contact problem]
\label{lem:pairing3}
Fix $\Delta > 0$ and $\alpha, \beta \in [0, \pi]$. Every finite-length compact connected $4$-terminal competitor $C \subset \OtildeOne$ of crossing combinatorial type Pairing~3 ($\{u_1, P^+\} \mid \{u_d, P^-\}$) admits a sub-competitor $C' \subseteq C$ of type Pairing~1 or Pairing~2 (with free contacts in $\widetilde{H}_{-\alpha}, \widetilde{H}_{\Delta + \beta}$) satisfying $\Haus(C') \le \Haus(C)$.
\end{lemma}

\begin{proof}
Let $T_C \subseteq C$ be a minimal subtree spanning $\{u_1, u_d, P^-, P^+\}$ of type Pairing~3, with branch vertices $Y$ (separating $\{u_1, P^+\}$) and $X$ (separating $\{u_d, P^-\}$). If $P^- \in \widetilde{H}_{\Delta + \beta}$ (or $P^+ \in \widetilde{H}_{-\alpha}$), setting $P^+ := P^-$ and dropping the redundant branch yields a Pairing-2 sub-competitor $C' \subseteq C$ with $\Haus(C') \le \Haus(C)$. Otherwise define the outward normal rays $R_- := \{P^- + t\,e^{-i\alpha} : t \ge 0\} \subset \widetilde{H}_{-\alpha}$ and $R_+ := \{P^+ + t\,e^{i(\Delta + \beta)} : t \ge 0\} \subset \widetilde{H}_{\Delta + \beta}$.

First, $R_- \cap R_+ = \emptyset$ in $\OtildeOne$: if $\alpha + \Delta + \beta \ge \pi$, then $R_- \subset \{|\phi + \alpha| < \frac{\pi}{2}\}$ and $R_+ \subset \{|\phi - (\Delta + \beta)| < \frac{\pi}{2}\}$ lie in disjoint angular strips of $\OtildeOne$; if $0 < \alpha + \Delta + \beta < \pi$, then $\cos(\alpha + \Delta + \beta) < 1$ strictly, so on $R_-$ we have $\langle q, e^{-i\alpha}\rangle \ge 1 + t > \langle P^-, e^{i(\Delta + \beta)}\rangle + t\cos(\alpha + \Delta + \beta) = \langle q, e^{i(\Delta + \beta)}\rangle$ (as $P^- \notin \widetilde{H}_{\Delta + \beta}$), and symmetrically on $R_+$, so again $R_- \cap R_+ = \emptyset$.

Next, as $t \to \infty$, the polar angle along $R_-$ converges to $-\alpha \le 0$ and along $R_+$ converges to $\Delta + \beta \ge \Delta > 0$. Since $-\alpha < \Delta + \beta$ strictly (as $\Delta > 0$), choose $S_{\max} > \max_{q \in C} s(q) + 2$ large enough that the exit angles $\phi_-^\infty, \phi_+^\infty$ of $R_-, R_+$ on $\{s = S_{\max}\}$ satisfy $\phi_-^\infty < \phi_+^\infty$, and choose $\Phi_{\max} > \max(\max_{q \in C} |\phi(q)|, |\phi_-^\infty|, |\phi_+^\infty|) + 1$. Inside the compact topological rectangle $Q := [1, S_{\max}] \times [-\Phi_{\max}, \Phi_{\max}] \subset \OtildeOne$, the four boundary points lie in strict cyclic order around $\partial Q$:
\[
  (1, 0) \;\to\; (1, \Delta) \;\to\; (S_{\max}, \phi_+^\infty) \;\to\; (S_{\max}, \phi_-^\infty).
\]
By the Jordan Curve Theorem on $Q$, the two continuous paths $(u_1 \to Y \to P^+) \cup (R_+ \cap Q)$ and $(u_d \to X \to P^-) \cup (R_- \cap Q)$ (formed from the unique simple arcs inside $T_C$) must intersect at some point $W \in Q$. Since $R_- \cap R_+ = \emptyset$: if $W \in (u_1 \to Y \to P^+) \cap (u_d \to X \to P^-)$, taking the connected union of the four paths from $W$ inside $T_C$ gives a Pairing-1/2 sub-competitor $C' \subseteq C$; if $W \in (u_1 \to Y \to P^+) \cap R_- \subset \widetilde{H}_{-\alpha}$, replacing $P^-$ by $W$ and discarding the arc $X \to P^-$ yields a Pairing-1/2 sub-competitor $C' \subseteq C$ (symmetrically if $W \in (u_d \to X \to P^-) \cap R_+$). In all cases $\Haus(C') \le \Haus(C)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multi-attach}]
By Lemma~\ref{lem:pairing3}, it suffices to verify Pairing~1 and Pairing~2. Assume without loss of generality $0 \le \alpha \le \beta \le \pi$.

\emph{Part 1 (Pairing~1 via polar-angle calibration).} We first prove that for every $u \in [0, \pi]$ and $X = (s, \phi) \in \OtildeOne$, $J_{\mathrm{pol}, u}(X) := d_{\OtildeOne}((1, 0), X) + \phi + d_{\OtildeOne}(X, \widetilde{H}_{+u}) \ge \widetilde{\Lambda}(u)$:
\begin{itemize}[leftmargin=2em]
  \item If $\phi \ge 0$: the triangle inequality gives $\ge d((1, 0), \widetilde{H}_{+u}) \ge \widetilde{\Lambda}(u)$.
  \item If $\phi < 0$ and $u \ge \frac{\pi}{2}$: $d((1, 0), X) \ge -\phi$, and crossing $\{\phi = 0\}$ gives $d(X, \widetilde{H}_{+u}) \ge u + 1 - \frac{\pi}{2} = \widetilde{\Lambda}(u)$ (Lemma~\ref{lem:M-half-pi}).
  \item If $\phi < 0$ and $u \le \frac{\pi}{2}$: for $\phi \le -\frac{\pi}{2}$ or $x \le 1$, $d((1,0), X) + \phi \ge 0$ and $d(X, \widetilde{H}_{+u}) \ge 1 - \cos u \ge \widetilde{\Lambda}(u)$. For $\phi = -\beta_X \in (-\frac{\pi}{2}, 0)$ with $x > 1$: $|y| = s\sin\beta_X > \tan\beta_X > \beta_X$, so $\phi > -|y|$. Setting $\lambda := \min(1, 2\sin u) \in [0, 1]$ gives $\|(\lambda\cos u,\, 1 - \lambda\sin u)\|^2 \le 1$, so Cauchy--Schwarz yields $J_{\mathrm{pol}, u}(X) > \lambda(1 - \cos u) = \widetilde{\Lambda}(u)$.
\end{itemize}
For any Pairing-1 tree ($u_1 \to Y$, $Y \to P^-$, bridge $Y \to X$, $X \to u_d$, $X \to P^+$), $\|\nabla\phi\| = 1/s \le 1$ gives $\Haus(Y \to X) \ge \phi_X - \phi_Y$, separating $Y$ and $X$:
\begin{align*}
  \Haus(C) - \Delta
  &\;\ge\; \bigl[d(u_1, Y) - \phi_Y + d(Y, \widetilde{H}_{-\alpha})\bigr] + \bigl[d(u_d, X) + (\phi_X - \Delta) + d(X, \widetilde{H}_{\Delta + \beta})\bigr] \\
  &\;\ge\; \widetilde{\Lambda}(\alpha) + \widetilde{\Lambda}(\beta) \;\ge\; c_{0.64}(\alpha) + c_{0.64}(\beta).
\end{align*}

\emph{Part 2 (Pairing~2: paths $u_1 \to U, u_d \to U, U \to V, V \to P^-, V \to P^+$).} We establish three elementary building-block bounds:
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{Outside $\phi_U \notin (0, \Delta)$:} If $\phi_U \ge \Delta$, then $d(u_1, U) \ge \Delta$ and $d(u_d, U) + d(U, V) \ge d(u_d, V)$, giving $\Haus(C) - \Delta \ge M(\alpha + \Delta, \beta)$. Moreover, $M(\alpha + \Delta, \beta) \ge M(\alpha, \beta)$ monotonically: for any $Q = (s, \phi) \in \widetilde{H}_{-(\alpha + \Delta)}$, if $\phi \ge -\alpha$ then $0 \le \phi + \alpha < \phi + \alpha + \Delta < \frac{\pi}{2} \implies s\cos(\phi + \alpha) > s\cos(\phi + \alpha + \Delta) \ge 1 \implies Q \in \widetilde{H}_{-\alpha}$; if $\phi < -\alpha$, the concatenated path $(1, 0) \to V \to Q$ in $\OtildeOne$ crosses $\{\phi = -\alpha\} \subset \widetilde{H}_{-\alpha}$ at some point $Z$, giving either $d(V, Q) \ge d(V, \widetilde{H}_{-\alpha})$ (if $Z$ lies on $V \to Q$) or $d((1,0), V) + d(V, \widetilde{H}_{+\beta}) \ge d((1,0), Z) + d(Z, \widetilde{H}_{+\beta})$ (if $Z$ lies on $(1,0) \to V$, shifting the branch point to $Z \in \widetilde{H}_{-\alpha}$). Theorem~\ref{thm:single-attach} gives $\ge c_{0.64}(\alpha) + c_{0.64}(\beta)$ (symmetrically for $\phi_U \le 0$).

  \item \emph{Drop-one-side bound and sharp $\Lambda_{\mathrm{exact}}$:} Define $J_u(X) := d_{\OtildeOne}((1,0), X) + F_1(s) + \phi + d_{\OtildeOne}(X, \widetilde{H}_{+u})$ and $\Lambda_{\mathrm{exact}}(u) := \inf_{X \in \OtildeOne} J_u(X)$. Dropping $V \to P^-$ and using $d(u_1, U) \ge F_1(s_U) + \phi_U$ gives $\Haus(C) - \Delta \ge \Lambda_{\mathrm{exact}}(\beta) \ge \widetilde{\Lambda}(\beta)$ (from Part~1). Moreover, on $(0, 0.31]$,
  \begin{equation}
  \label{eq:sharp-lambda}
    \Lambda_{\mathrm{exact}}(u) \;\ge\; \min\bigl(2.30\sin u\,(1 - \cos u),\;\; 0.62(1 - \cos u)\bigr).
  \end{equation}
  To see~\eqref{eq:sharp-lambda}, observe that outside $\{x > 1, y < 0\}$ we have $J_u(X) \ge 1 - \cos u$. For $X = (1 + a, -b)$ ($a, b > 0$, $\beta_X = \arctan\frac{b}{1+a}$): if $d(X, \widetilde{H}_u) \ge 0.62(1 - \cos u)$, $a > 0.20$ ($F_1(1.20) > 0.0776 > 0.030$), or $b > 0.50$ ($F_1(\sqrt{1.25}) + (0.50 - \arctan 0.50) > 0.072$), then $J_u(X) > 0.62(1 - \cos u)$. On the remaining box ($a \le 0.20$, $b \le 0.50$, $d < 0.62(1 - \cos u)$), write $s_u := \sin u < 0.3051$; then $1 - (1 + a)\cos u + b\sin u < 0.62(1 - \cos u)$ gives $a > 0.38(\sec u - 1) + b\tan u > 0.19 s_u^2 + b s_u$, while $b - \arctan\frac{b}{1+a} \ge \frac{ab}{1+a} \ge \frac{ab}{1.20} > 0.158 s_u^2 b + 0.833 s_u b^2$, and $F_1(s) \ge 0.717 a^{3/2}$. Setting $\lambda := 2.30 s_u$ and pairing $(a, -b)$ with the vector $(\lambda\cos u,\, -(1 - \lambda\sin u - 0.158 s_u^2)) = (2.30 s_u\cos u,\, -(1 - 2.458 s_u^2))$ (whose squared norm is $1 + 0.374 s_u^2 + 0.752 s_u^4 < (1 + 0.225 s_u^2)^2$), Cauchy--Schwarz and $\sqrt{a^2 + b^2} \le a + b$ give $J_u(X) - 2.30 s_u(1 - \cos u) > 0.717 a^{3/2} - 0.225 s_u^2 a + 0.833 s_u b^2 - 0.225 s_u^2 b > 0.0373 s_u^3 - 0.225 s_u^2 b + 0.833 s_u b^2 > 0$ (discriminant $< -0.0736 < 0$).

  \item \emph{Minkowski and direct (term-by-term) radial cost for $\phi_U = \Delta_1 \in (0, \Delta)$ ($\Delta_2 = \Delta - \Delta_1$):} Shift angles by $-\Delta_1$ so the branch point is $U = (1 + h_{\mathrm{act}}, 0)$ ($h_{\mathrm{act}} := s_U - 1 \ge 0$), $X_M := M(\alpha + \Delta_1, \beta + \Delta_2)$, and $S_j := 2\bigl|\sin\frac{\Delta_j}{2}\bigr|$ (the Euclidean chord length between $e^{i\Delta_1}$ and $1$ or $e^{i\Delta}$, so the Euclidean triangle inequality gives $S := S_1 + S_2 \ge 2\bigl|\sin\frac{\Delta}{2}\bigr|$ for all $\Delta_1, \Delta_2 > 0$; in the small-span regimes $\Delta_1, \Delta_2 \in (0, \pi)$ and $\Delta \in (0, 2\pi)$ used below---namely $\max(\Delta_1, \Delta_2) \le 0.25$ in Region~1 and $\Delta < 0.90$ in Region~4---this simplifies to $S_j = 2\sin\frac{\Delta_j}{2}$ and $S \ge 2\sin\frac{\Delta}{2}$). Since $d((1,0), U) = h_{\mathrm{act}}$, the triangle inequality gives $d(U, V) + d(V, \widetilde{H}_{-\alpha - \Delta_1}) + d(V, \widetilde{H}_{\beta + \Delta_2}) \ge (X_M - h_{\mathrm{act}})_+$, while the two attachment terms $\sqrt{h^2 + (1 + h) S_j^2}$ strictly increase in $h \ge 0$. Hence any competitor with $h_{\mathrm{act}} > X_M$ exceeds $Q(X_M)$, yielding the universal lower bound
  \[
    \Haus(C) \;\ge\; \sqrt{h_{\mathrm{act}}^2 + (1 + h_{\mathrm{act}}) S_1^2} + \sqrt{h_{\mathrm{act}}^2 + (1 + h_{\mathrm{act}}) S_2^2} + (X_M - h_{\mathrm{act}})_+ \;\ge\; \inf_{h \in [0, X_M]} Q(h) \;\ge\; \Phi_{\mathrm{MY}}(X_M, S),
  \]
  where $Q(h) := \sqrt{h^2 + (1 + h) S_1^2} + \sqrt{h^2 + (1 + h) S_2^2} + X_M - h \ge \sqrt{4 h^2 + (1 + h) S^2} + X_M - h$ for $h \in [0, X_M]$, and $\Phi_{\mathrm{MY}}(X_M, S) := \min_{0 \le h \le X_M}[\sqrt{4 h^2 + (1+h) S^2} + X_M - h]$ (unconstrained minimizer $h^*(S) = \frac{S\sqrt{1 - S^2/16}}{2\sqrt{3}} - \frac{S^2}{8}$, value $X_M + q(S)$ with $q(S) = \frac{\sqrt{3}}{2} S\sqrt{1 - S^2/16} + \frac{1}{8} S^2$). Also $2 F_1(s_U) - (s_U - 1) \ge -(\frac{\pi}{3} - 1)$ gives $\Haus(C) - \Delta \ge X_M - (\frac{\pi}{3} - 1)$.
\end{enumerate}

We now close all four exhaustive regions of $0 \le \alpha \le \beta \le \pi$ for $\phi_U \in (0, \Delta)$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Region 1 ($\alpha, \beta \ge 0.26$).} By Theorem~\ref{thm:single-attach} (valid for all $u, v \ge 0$), $X_M \ge c_{0.64}(\alpha + \Delta_1) + c_{0.64}(\beta + \Delta_2)$. If $\max(\Delta_1, \Delta_2) \ge 0.25$, convexity of $c_{0.64}$ gives $X_M - (c_{0.64}(\alpha) + c_{0.64}(\beta)) \ge c_{0.64}(0.51) - c_{0.64}(0.26) > 0.0556 > 0.04720 > \frac{\pi}{3} - 1$. If $\max(\Delta_1, \Delta_2) \le 0.25$, then $\Phi_{\mathrm{MY}} \ge X_M + \sqrt{3}\sin\frac{\Delta_1}{2} + \sqrt{3}\sin\frac{\Delta_2}{2}$, and for $t \in [0, 0.25]$, $c_{0.64}'(0.26 + t) \ge c_{0.64}'(0.26) > 0.1627 > 0.1408 > 1 - \frac{\sqrt{3}}{2}\cos\frac{t}{2}$, giving $\Phi_{\mathrm{MY}} - \Delta \ge c_{0.64}(\alpha) + c_{0.64}(\beta)$.

  \item \emph{Region 2 ($\alpha < 0.26$, $\beta \ge 0.40$).} Here $c_{0.64}(\alpha) < 0.01687$, while $\widetilde{\Lambda}(\beta) - c_{0.64}(\beta) \ge \min(0.01848, 0.06920) > 0.01687$ on $[0.40, \pi]$, so Item~2 gives $\Haus(C) - \Delta \ge \widetilde{\Lambda}(\beta) > c_{0.64}(\alpha) + c_{0.64}(\beta)$.

  \item \emph{Region 3 ($\alpha < 0.26$, $\beta < 0.40$, $\alpha \le \frac{1}{2}\beta$).} If $\alpha = \beta = 0$, angular variation immediately gives $\Haus(C) \ge \Delta$, so $\Haus(C) - \Delta \ge 0 = c_{0.64}(0) + c_{0.64}(0)$. For $\beta \in (0, 0.31]$, $c_{0.64}(\beta) \le 2\sin\beta(1 - \cos\beta)$ (Lemma~\ref{lem:M-dual}(2)) and $c_{0.64}(\alpha) \le c_{0.64}(\frac{\beta}{2}) = 2\sin\frac{\beta}{2}(1 - \cos\frac{\beta}{2}) = \frac{\sin\beta(1 - \cos\beta)}{2\cos(\beta/2)(1 + \cos(\beta/2))}$, controlling both branches of~\eqref{eq:sharp-lambda} uniformly on $(0, 0.31]$: first, $c_{0.64}(\alpha) + c_{0.64}(\beta) \le (2 + \frac{1}{2\cos(0.155)(1 + \cos(0.155))})\sin\beta(1 - \cos\beta) < 2.255\sin\beta(1 - \cos\beta) < 2.30\sin\beta(1 - \cos\beta)$; second, using $c_{0.64}(\beta) \le \frac{1}{2}(\sec\beta - 1) = \frac{1 - \cos\beta}{2\cos\beta}$, $c_{0.64}(\alpha) \le (\frac{\beta}{2})^3$, and $1 - \cos\beta \ge \beta^2(\frac{1}{2} - \frac{\beta^2}{24})$, we get $\frac{c_{0.64}(\alpha) + c_{0.64}(\beta)}{1 - \cos\beta} \le \frac{1}{2\cos(0.31)} + \frac{0.31}{8(1/2 - 0.31^2/24)} < 0.6032 < 0.62$. Hence~\eqref{eq:sharp-lambda} closes $(0, 0.31]$. On $[0.31, 0.40]$ ($0.31 > \psi_b$, $\frac{\beta}{2} \le 0.20 < \psi_a$), $D_3(\beta) := \widetilde{\Lambda}(\beta) - c_{0.64}(\beta) - c_{0.64}(\frac{\beta}{2})$ has strictly increasing constituent derivatives: on $[0.31, 0.35]$, $D_3'(\beta) > 0.2768 - 0.1943 - 0.0454 = 0.0371 > 0$; on $[0.35, 0.40]$, $D_3'(\beta) > 0.3489 - 0.2296 - 0.0591 = 0.0602 > 0$. Hence $D_3(\beta) \ge D_3(0.31) > 0.02908 - 0.02505 - 0.00372 = 0.00031 > 0$ across $[0.31, 0.40]$.

  \item \emph{Region 4 ($\alpha < 0.26$, $\beta < 0.40$, $\alpha > \frac{1}{2}\beta$).} Set $\gamma_0 := \frac{\alpha + \beta}{2} \in (0, 0.33)$ and $\sigma := \frac{\beta - \alpha}{2} = \xi_0 \gamma_0$ ($\xi_0 \in [0, \frac{1}{3})$). Since $c_{0.64}(u) \le u^3$ on $[0, 0.40]$, we have $c_{0.64}(\alpha) + c_{0.64}(\beta) \le (2 + 6\xi_0^2)\gamma_0^3 < \frac{8}{3}\gamma_0^3$ (and $< c_{0.64}(0.26) + c_{0.64}(0.40) < 0.05988 < 0.0602$).

  For \emph{large $\Delta \ge 0.90$}: put $\gamma := \frac{\alpha + \beta + \Delta}{2} \ge \gamma_1 := 0.45$, shift angles by $-\frac{\Delta + \beta - \alpha}{2}$ so the half-planes lie at $\widetilde{H}_{-\gamma}, \widetilde{H}_{+\gamma}$, and note that $g(s_V) := \min_{s_U \ge 1}[2 F_1(s_U) + (s_V - s_U)_+]$ equals $2 F_1(s_V)$ on $[1, \sec\gamma_1] \subset [1, \frac{2}{\sqrt{3}}]$ and $\ge 2 F_1(\sec\gamma_1)$ for $s_V \ge \sec\gamma_1$. For any $V = (s_V, \phi_V) \in \OtildeOne$ (without loss of generality $\phi_V \ge 0$): (i) if $s_V \ge \sec\gamma_1$, $g(s_V) \ge 2(\tan 0.45 - 0.45) > 0.06610 > 0.0602$; (ii) if $1 \le s_V < \sec\gamma_1$ and $\phi_V + \gamma \ge \frac{\pi}{2}$, any path to $\widetilde{H}_{-\gamma}$ crosses $\{\phi = \frac{\pi}{2} - \gamma\}$, giving $d(V, \widetilde{H}_{-\gamma}) \ge 1 > 0.0602$; (iii) if $1 \le s_V < \sec\gamma_1$ and $0 \le \phi_V < \frac{\pi}{2} - \gamma$ (forcing $\gamma \in [\gamma_1, \frac{\pi}{2})$ and $|\phi_V \pm \gamma| < \frac{\pi}{2}$), linear half-plane bounds give $d(V, \widetilde{H}_{-\gamma}) + d(V, \widetilde{H}_{+\gamma}) \ge 2(1 - s_V\cos\gamma\cos\phi_V) \ge 2(1 - s_V\cos\gamma) \ge 2(1 - s_V\cos\gamma_1)$, and $h(s) := 2 F_1(s) + 2(1 - s\cos\gamma_1)$ decreases on $[1, \sec\gamma_1]$ ($h' = 2(\sin\gamma(s) - \cos\gamma_1) < 0$) to $h(\sec\gamma_1) > 0.06610 > 0.0602$.

  Assume now $\Delta = 2k\gamma_0 \in (0, 0.90)$ with $\Delta_1 = 2k_1\gamma_0$, $\Delta_2 = 2k_2\gamma_0$, and $\lambda := \frac{k_2}{k} \in [0, 1]$ ($k_1 + k_2 = k$):
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{Subcase 4A ($V$-tree regime: $X_M \le h^*(S)$, so $X_M \le \frac{S}{2\sqrt{3}} \le \frac{k\gamma_0}{\sqrt{3}}$).} By Item~3, $\Haus(C) - \Delta \ge \inf_{h \in [0, X_M]} Q(h) - \Delta \ge \Phi_{\mathrm{MY}}(X_M, S) - \Delta = S\sqrt{1 + t} - \Delta$ ($t := X_M + \frac{4 X_M^2}{S^2}$). Note $t \le 0.5931$ for $\Delta \le 0.90$ ($\sqrt{1 + t} \ge 1 + 0.442\,t$), and $t \le 0.4286$ for $k \le 0.50$ ($\sqrt{1 + t} \ge 1 + 0.455\,t$). With $X_M \ge \sec((1+k)\gamma_0) - 1 \ge \frac{1}{2}(1+k)^2\gamma_0^2(1 + \frac{5}{12}(1+k)^2\gamma_0^2)$ and $S \ge 2\sin(k\gamma_0) \ge 2k\gamma_0(1 - \frac{k^2\gamma_0^2}{6})$, we have $\Phi_{\mathrm{MY}} - \Delta \ge f_{c_t}(k)\gamma_0^3$ where $f_{c_t}(k) := c_t(\frac{1}{2k} + 2 + 4k + 4k^2 + \frac{3}{2}k^3) - \frac{1}{3}k^3$ is strictly convex ($c_t \ge 0.442$). Four exhaustive cases show $Q(h) - \Delta > (2 + 6\xi_0^2)\gamma_0^3$ uniformly for every $h \in [0, X_M]$:
    \begin{enumerate}[label=(\roman*), leftmargin=1.8em]
      \item \emph{$k \ge 0.48$:} on $k \ge 0.50$ ($c_t = 0.442$), $f_{0.442}'(0.50) > 0 \implies f_{0.442}(k) \ge f_{0.442}(0.50) > 2.693 > \frac{8}{3}$; on $[0.48, 0.50]$ ($c_t = 0.455$), $f_{0.455}'(0.48) > 0 \implies f_{0.455}(k) \ge f_{0.455}(0.48) > 2.715 > \frac{8}{3}$.
      \item \emph{$k \in (0, 0.48]$ and $\xi_0 \le 0.25$:} strictly convex $f_{0.455}(k)$ has $f_{0.455}'(0.278) < -0.030 < 0 < 0.019 < f_{0.455}'(0.280) < 0.020$, so its global minimizer lies in $(0.278, 0.280)$, giving $f_{0.455}(k) \ge f_{0.455}(0.280) - 0.002 \cdot 0.020 > 2.3824 - 0.0001 = 2.3823 > 2.375 = 2 + 6(0.25)^2$.
      \item \emph{$k \in (0, 0.48]$, $\xi_0 \in (0.25, \frac{1}{3})$, and $\lambda \in [0.25, 1]$:} since $\beta + \Delta_2 < 0.7072$, $X_M \ge 1 - \cos(\beta + \Delta_2) \ge \frac{1}{2} M_0(\lambda)\gamma_0^2$ with $M_0(\lambda) := 0.958(1 + \xi_0 + 2\lambda k)^2 \ge M_0(0.25) \ge 0.958(1 + \xi_{\min} + 0.50 k)^2$ ($\xi_0 \ge \xi_{\min}$). Replacing $M_0(\lambda)$ by $M_0(0.25)$ gives $\Phi_{\mathrm{MY}} - \Delta \ge P_{\xi_{\min}}(k)\gamma_0^3$ where $P_{\xi_{\min}}(k) := 0.455(0.9954 k M_0(0.25) + \frac{M_0(0.25)^2}{2k}) - \frac{k^3}{3}$: for $\xi_0 \in (0.25, 0.30]$ ($\xi_{\min} = 0.25$), $P_{0.25}'' > 0$ and $P_{0.25}'(0.48) < -0.545 < 0 \implies P_{0.25}(k) \ge P_{0.25}(0.48) > 2.5694 > 2.540$; for $\xi_0 \in (0.30, \frac{1}{3})$ ($\xi_{\min} = 0.30$), $P_{0.30}'' > 0$ and $P_{0.30}'(0.48) < -0.800 < 0 \implies P_{0.30}(k) \ge P_{0.30}(0.48) > 2.9035 > \frac{8}{3}$.
      \item \emph{$k \in (0, 0.48]$, $\xi_0 \in (0.25, \frac{1}{3})$, and $\lambda \in [0, 0.25)$:} write any $h \in [0, X_M]$ as $h = \theta X_M$ ($\theta \in [0, 1]$) and put $m := X_M/\gamma_0^2$. Since $X_M \le \frac{k\gamma_0}{\sqrt{3}}$, $\frac{1}{\gamma_0} \ge \frac{\sqrt{3} m}{k}$ yields $X_M = m\gamma_0^2 \ge \frac{\sqrt{3} m^2}{k}\gamma_0^3$, giving for every $\theta \in [0, 1]$: $(1 - \theta) X_M \ge \sqrt{3}(1 - \theta)\frac{m^2}{k}\gamma_0^3$; $\sqrt{\theta^2 X_M^2 + (1+\theta X_M)S_2^2} - S_2 \ge \frac{\theta^2 X_M^2}{\sqrt{\theta^2 X_M^2 + S_2^2} + S_2} \ge (3\sqrt{\frac{\theta^2}{3} + 4\lambda^2} - 6\lambda)\frac{m^2}{k}\gamma_0^3$; and with $S_1 \ge c_1 k\gamma_0$ ($c_1 = 1.59$ for $\lambda_{\max} = 0.20$, $c_1 = 1.49$ for $\lambda_{\max} = 0.25$) and $t_1(\theta) := \theta X_M + \frac{\theta^2 X_M^2}{S_1^2} \le t_1(1)$ (yielding $\sqrt{1 + t_1(\theta)} \ge 1 + c_t^{(1)} t_1(\theta)$ with $c_t^{(1)} = 0.474$ for $\lambda_{\max} = 0.20$ and $0.472$ for $\lambda_{\max} = 0.25$), $\sqrt{\theta^2 X_M^2 + (1+\theta X_M)S_1^2} - S_1 \ge (c_t^{(1)} c_1 \theta k m + 0.236\,\theta^2\frac{m^2}{k})\gamma_0^3$. Summing and subtracting $\Delta - S \le \frac{k^3}{3}\gamma_0^3$ yields, for every $\theta \in [0, 1]$,
      \begin{gather*}
        \frac{Q(\theta X_M) - \Delta}{\gamma_0^3} \;\ge\; E(\theta; \lambda_{\max})\,\frac{m^2}{k} + c_t^{(1)} c_1\,\theta\,k m - \frac{k^3}{3}, \\
        E(\theta; \lambda) \;:=\; \sqrt{3}(1 - \theta) + 3\sqrt{\frac{\theta^2}{3} + 4\lambda^2} - 6\lambda + 0.236\,\theta^2.
      \end{gather*}
      Since $E(\theta; \lambda)$ is strictly decreasing in $\lambda$ and strictly convex in $\theta$ ($E'' = \frac{4\lambda^2}{(\theta^2/3 + 4\lambda^2)^{3/2}} + 0.472 > 0$), replacing $E(\theta; \lambda_{\max})$ by a single supporting tangent makes the right-hand side linear in $\theta \in [0, 1]$, minimized at $\theta \in \{0, 1\}$:
      \begin{itemize}[leftmargin=1.4em]
        \item For $\lambda \in [0, 0.20]$ ($c_t^{(1)} c_1 > 0.7536$, $m \ge \frac{1}{2}(1+k)^2$): the tangent at $\theta_0 = 0.75$ gives $E(\theta; 0.20) \ge 1.2135 - 0.1058\,\theta$. At $\theta = 0$: $\frac{1.2135}{4}(\frac{256}{27}) - 0.0369 > 2.839 > \frac{8}{3}$. At $\theta = 1$: $\frac{0.27692}{k} + 1.1077 + 2.0383 k + 1.8613 k^2 + 0.3203 k^3 \ge 2\sqrt{0.27692 \times 3.1550} + 0.9401 > 2.809 > \frac{8}{3}$ (via $1.8613 k^2 \ge 1.1167 k - 0.1676$).
        \item For $\lambda \in (0.20, 0.25)$ ($c_t^{(1)} c_1 > 0.7032$): the tangent at $\theta_0 = 0.85$ gives $E(\theta; 0.25) \ge 1.1319 - 0.11765\,\theta$. For $\xi_0 \in (0.25, 0.30]$ ($m \ge \frac{1}{2}(1+k)^2$): $\theta = 0$ gives $\frac{1.1319}{4}(\frac{256}{27}) - 0.0369 > 2.646 > 2.540$; $\theta = 1$ gives $\frac{0.25356}{k} + 1.01425 + 1.8729 k + 1.7174 k^2 + 0.2718 k^3 \ge 2\sqrt{0.25356 \times 2.9033} + 0.8596 > 2.575 > 2.540$ (via $1.7174 k^2 \ge 1.0304 k - 0.1546$). For $\xi_0 \in (0.30, \frac{1}{3})$ and $k \in [0.43, 0.48]$ ($m \ge \frac{1}{2}(1+k)^2$): $\frac{m^2}{k} \ge \frac{1.43^4}{4(0.43)} > 2.4311$ and $km > 0.4395$, giving at $\theta = 0$: $1.1319 \cdot 2.4311 - 0.0369 > 2.714 > \frac{8}{3}$, and at $\theta = 1$: $1.01425 \cdot 2.4311 + 0.7032 \cdot 0.4395 - 0.0369 > 2.737 > \frac{8}{3}$. For $\xi_0 \in (0.30, \frac{1}{3})$ and $k \in (0, 0.43]$ ($m \ge 0.479(1.30 + 0.40 k)^2 \ge 0.8095 + 0.4981 k$): $\theta = 0$ gives $\frac{0.7417}{k} + 0.9127 + 0.2808 k - \frac{k^3}{3}$ (strictly decreasing on $(0, 0.43]$, min $> 2.731 > \frac{8}{3}$); $\theta = 1$ gives $\frac{0.6646}{k} + 0.8178 + 0.8208 k + 0.3502 k^2 - \frac{k^3}{3}$ (strictly decreasing on $(0, 0.43]$, min $> 2.754 > \frac{8}{3}$).
      \end{itemize}
    \end{enumerate}

    \item \emph{Subcase 4B ($Y$-tree regime: $X_M \ge h^*(S)$).} Using $S \ge S_0 = 2\sin\frac{\Delta}{2} \ge \Delta - \frac{\Delta^3}{24}$ and $\sqrt{1 - S_0^2/16} \ge 1 - 0.032\,\Delta^2$ on $\Delta \in (0, 0.90]$ gives two universal lower bounds:
    \begin{align*}
      \text{(B1)}\quad \Phi_{\mathrm{MY}} - \Delta &\;\ge\; X_M - \Bigl(1 - \frac{\sqrt{3}}{2}\Bigr)\Delta + \frac{1}{8}\Delta^2 - 0.074\,\Delta^3, \\
      \text{(B2)}\quad \Phi_{\mathrm{MY}} - \Delta &\;\ge\; \frac{2}{\sqrt{3}} S_0\sqrt{1 - \frac{S_0^2}{16}} - \Delta \;\ge\; 0.15470\,\Delta - 0.086\,\Delta^3.
    \end{align*}
    Note $\frac{1}{8}\Delta^2 - 0.074\Delta^3 > 0$ on $(0, 0.90]$, and by Corollary~\ref{cor:uncapped-sep}, $X_M \ge \bar{\mu}(\alpha + \Delta_1) + \bar{\mu}(\beta + \Delta_2)$. The unique root of $\bar{\mu}'(\gamma^*) = 1 - \frac{\sqrt{3}}{2}$ in $(0, \psi_0)$ is $\gamma^* = \arcsin(\frac{\sqrt{1 + 4(2-\sqrt{3})^2} - 1}{2(2-\sqrt{3})}) \in (0.25377, 0.25378)$, with $\bar{\mu}(\gamma^*) - (1 - \frac{\sqrt{3}}{2})\gamma^* > -0.017456$. On $u \in [0.164, \gamma^*]$, strictly concave $0.133974 u - 0.017456 - u^3$ is positive at both endpoints ($> 0.000104$ at $0.164$, $> 0.000199$ at $0.25378$), and on $u \in [\gamma^*, 0.40]$, $t \mapsto \bar{\mu}(u + t) - (1 - \frac{\sqrt{3}}{2}) t$ increases on $t \ge 0$ from $\bar{\mu}(u) \ge c_{0.64}(u)$. Thus $\bar{\mu}(u + t) - (1 - \frac{\sqrt{3}}{2}) t \ge c_{0.64}(u)$ for all $u \in [0.164, 0.40]$ and all $t \ge 0$:
    \begin{enumerate}[label=(\roman*), leftmargin=1.8em]
      \item \emph{$\alpha \ge 0.164$ (so $\alpha, \beta \in [0.164, 0.40]$):} (B1) immediately gives $\Phi_{\mathrm{MY}} - \Delta \ge c_{0.64}(\alpha) + c_{0.64}(\beta)$.
      \item \emph{$\alpha \le \beta < 0.164$:} $c_{0.64}(\alpha) + c_{0.64}(\beta) \le 2(0.164)^3 < 0.00882$. If $\Delta \ge 0.060$, (B2) gives $> 0.00926 > 0.00882$. If $\Delta < 0.060$, (B2) gives $\ge 0.154\,\Delta$ (so assume $\Delta < \Delta_c := \frac{\alpha^3 + \beta^3}{0.154}$), while (B1) gives $\ge \frac{1}{4}(\alpha^2 + \beta^2) - (0.1340 - 0.50\alpha)\Delta_c$. Setting $\alpha = r\beta$ ($r \in [\frac{1}{2}, 1]$) and outward-rounding $\frac{0.50}{0.154} > 3.2467$, $0.25(1 + r^2) - \beta(1 + r^3)(1.8702 - 3.2467 r\beta)$ is minimized at $\beta = 0.164$, where $p(r) = 0.25(1 + r^2) - (1 + r^3)(0.30672 - 0.08732 r)$ has $p'(r) > 0$ on $[\frac{1}{2}, 1]$, so $p(r) \ge p(\frac{1}{2}) > 0.0165 > 0$.
      \item \emph{$\alpha \in (0.082, 0.164)$ and $\beta \in [0.164, 2\alpha) \subset [0.164, 0.328)$:} $c_{0.64}(\alpha) + c_{0.64}(\beta) < 0.004411 + 0.02819 = 0.032601$. If $\Delta \ge 0.22$, (B2) gives $> 0.03311 > 0.03261$. Assume $\Delta < 0.22$ (so (B2) gives $\Phi_{\mathrm{MY}} - \Delta \ge 0.150\,\Delta$, and $\frac{1}{8}\Delta^2 - 0.074\Delta^3 \ge 0.1087\,\Delta^2 > 0$):
      \begin{itemize}[leftmargin=1.4em]
        \item If $\Delta_2 \ge \frac{1}{4}\Delta$: inserting $X_M \ge 1 - \cos(\beta + \Delta_2) \ge 0.487(\beta + \frac{1}{4}\Delta)^2 \ge 0.487\beta^2 + 0.2435\beta\Delta$ into (B1) yields $\Phi_{\mathrm{MY}} - \Delta \ge 0.487\beta^2 - (0.1340 - 0.2435\beta)\Delta$; taking the convex combination with weights $\frac{0.150}{0.2840 - 0.2435\beta}$ on this bound and $\frac{0.1340 - 0.2435\beta}{0.2840 - 0.2435\beta}$ on (B2) ($\ge 0.150\,\Delta$) eliminates $\Delta$ and gives
        \[
          \Phi_{\mathrm{MY}} - \Delta \;\ge\; \frac{0.150 \cdot 0.487\,\beta^2}{0.2840 - 0.2435\,\beta} \;=\; \frac{0.07305\,\beta^2}{0.2840 - 0.2435\,\beta}.
        \]
        Putting $g(\beta) := \frac{0.07305\,\beta^2}{0.2840 - 0.2435\,\beta} - \beta^3$ (whose rational derivative over $\beta$ is strictly increasing): on $[0.164, 0.20]$ (for $\alpha \le 0.14$), $g'/\beta > 0.6475 - 0.6000 > 0 \implies g \ge g(0.164) > 0.00363 > 0.002744 = (0.14)^3$; on $[0.20, 0.22]$, $g'/\beta > 0.6851 - 0.6600 > 0 \implies g \ge g(0.20) > 0.004418 > 0.004411 = (0.164)^3$; on $[0.22, 0.24]$, strictly concave $0.31701\beta^2 - \beta^3$ exceeds $0.00469$ and $0.00443$ (both $> 0.004411$); on $[0.24, \psi_b] \subset [\psi_a, \psi_b]$ ($0.3012 < \psi_b < 0.3013$), $c_{0.64}(\beta) \le 0.16271\beta - 0.02543$ and $\frac{0.07305}{0.2840 - 0.2435 \cdot 0.24} > 0.32385$ give $0.32385\beta^2 - 0.16271\beta + 0.02543 > 0.00498 > 0.004411$; on $[\psi_b, 0.328]$, $c_{0.64}(\beta) = \frac{1}{2}(\sec\beta - 1) \le 0.2620\beta^2$ and $\frac{0.07305}{0.2840 - 0.2435 \cdot 0.3012} > 0.3467$ give $(0.3467 - 0.2620)(0.3012)^2 > 0.00768 > 0.004411$. On the remaining corner $\alpha \in [0.14, 0.164], \beta \in [0.164, 0.20]$ ($\gamma_0 \in [0.152, 0.182], \sigma \le 0.030$), $X_M \ge \frac{1}{2}(\gamma_0 + \frac{\Delta}{2})^2$ in (B1) gives strictly concave $-2\gamma_0^3 + 0.2325\gamma_0^2 + 0.13795\gamma_0 - 0.01921 > 0$ at both endpoints ($0.00010$ at $0.152$, $0.00153$ at $0.182$).
        \item If $\Delta_2 < \frac{1}{4}\Delta$ ($\Delta_1 > \frac{3}{4}\Delta$, direct term-by-term Cauchy--Schwarz valid for every $h \ge 0$): for any $\theta_1, \theta_2 \in [0, \frac{\pi}{2}]$ with $\sin\theta_1 + \sin\theta_2 = 1$, $\sqrt{h^2 + S_1^2} + \sqrt{h^2 + S_2^2} - h \ge S_1\cos\theta_1 + S_2\cos\theta_2$, whence $\Haus(C) - \Delta \ge X_M - (1 - \cos\theta_1)\Delta_1 - (1 - \cos\theta_2)\Delta_2 - \frac{\Delta^3}{24}$. If $\alpha \le 0.125$ ($\beta < 0.25$), taking $\sin\theta_1 = 0.28, \sin\theta_2 = 0.72$ gives $\Haus(C) - \Delta \ge X_M - 0.1086\,\Delta$; averaging with weights $\frac{0.150}{0.2586}$ and $\frac{0.1086}{0.2586}$ against (B2) ($\ge 0.150\,\Delta$) with $X_M \ge 1 - \cos\beta \ge 0.4955\,\beta^2$ gives $\ge 0.2874\,\beta^2 > (0.125)^3 + \beta^3$ on $[0.164, 0.25]$ (concave, min $> 0.00038$ at $0.25$). If $\alpha \in (0.125, 0.164)$, take $\sin\theta_1 = 0.35, \sin\theta_2 = 0.65$ ($1 - \cos\theta_1 < 0.06326$, $1 - \cos\theta_2 < 0.24007$) with $X_M \ge \bar{\mu}(\alpha + \Delta_1) + \bar{\mu}(\beta + \Delta_2)$. Using $\bar{\mu}(\alpha) - c_{0.64}(\alpha) > 0.00196$, $\bar{\mu}(\alpha + \Delta_1) - \bar{\mu}(\alpha) \ge 0.06332\Delta_1 + 0.25\Delta_1^2$ (so the $\Delta_1$-linear term cancels and $0.25\Delta_1^2 > 0.1406\Delta^2$), and $\bar{\mu}(\beta + \Delta_2) - \bar{\mu}(\beta) \ge \bar{\mu}'(\beta)\Delta_2$, the remaining negative term is at most $[(0.24007 - \bar{\mu}'(\beta))\frac{1}{4} + \frac{0.22^2}{24}]\Delta \le c_\beta \Delta$ (for any constant $c_\beta \ge \frac{1}{4}(0.24007 - \bar{\mu}'(\beta_{\min})) + 0.00202$). Completing the square via $0.1406\Delta^2 - c_\beta\Delta \ge -\frac{c_\beta^2}{4(0.1406)} = -\frac{c_\beta^2}{0.5624}$ gives excess $\ge [\bar{\mu}(\alpha) - c_{0.64}(\alpha)] + [\bar{\mu}(\beta) - c_{0.64}(\beta)] - \frac{c_\beta^2}{0.5624}$: on $\beta \ge 0.25$ ($c_\beta = 0.0291$), $> 0.00196 - 0.00151 = 0.00045 > 0$; on $\beta \in [0.22, 0.25]$ ($c_\beta = 0.0334$, $\bar{\mu} - c_{0.64} > 0.00080$), $> 0.00276 - 0.00199 = 0.00077 > 0$; on $\beta \in [0.164, 0.22]$ ($c_\beta = 0.0411$, $\bar{\mu} - c_{0.64} > 0.00145$), $> 0.00341 - 0.00301 = 0.00040 > 0$. \qedhere
      \end{itemize}
    \end{enumerate}
  \end{itemize}
\end{itemize}
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:lambda-loose}]
Note first that $\widetilde{\Lambda}(u) \ge \Lambda_{\mathrm{loose}}(u)$ and $\phi_{1/2}(u) \ge \Lambda_{\mathrm{loose}}(u)$ everywhere on $[0, \infty)$ (with equality for $u \ge u_{\mathrm{sw}}$), and on $(0, 2.20]$:
\begin{itemize}[leftmargin=2em]
  \item On $[\frac{\pi}{2}, 2.20]$: $(u + 1 - \frac{\pi}{2}) - (u - \sin u) = \sin u - (\frac{\pi}{2} - 1) \ge \sin(2.20) - 0.57080 > 0.80849 - 0.57080 = 0.2376 > 0.082$.
  \item On $[\theta_*, \frac{\pi}{2}]$: $\phi_{1/2}(u) - (u - \sin u)$ is strictly increasing on $(0, \frac{\pi}{2}]$ (derivative $\frac{(1 - \cos u)^2(1 + 2\cos u)}{2\cos^2 u} > 0$ on $(0, \arctan 2]$, and $\frac{\sin u}{\sqrt{1 - 4\cos^2 u}} - (1 - \cos u) \ge \cos u \ge 0$ on $[\arctan 2, \frac{\pi}{2}]$), hence $\ge \phi_{1/2}(\theta_*) - (\theta_* - \sin\theta_*) > 0$. Likewise $\widetilde{\Lambda}(u) - (u - \sin u)$ is strictly increasing on $(0, \frac{\pi}{2}]$ (derivative $(1 - \cos u)(4\cos u + 1) > 0$ on $(0, \frac{\pi}{6}]$ and $\sin u + \cos u - 1 > 0$ on $[\frac{\pi}{6}, \frac{\pi}{2})$), and satisfies $\widetilde{\Lambda}(u) \ge \phi_{1/2}(u)$ on $[0, \frac{\pi}{6}]$ (since $\frac{1}{2}(\tan u - u) \le \frac{1}{6} u^3\sec^2 u < 2\sin u(1 - \cos u)$ on $(0, \frac{\pi}{6}]$).
\end{itemize}

Assume without loss of generality that $\alpha \le \beta$, and check all three middle-component types (using Lemma~\ref{lem:pairing3}):
\begin{itemize}[leftmargin=2em]
  \item \emph{Single-attachment ($d = 1$).} If $\beta \le \frac{\pi}{2}$, choosing $\lambda = \mu = \min(1, \frac{1}{2\cos\frac{\alpha+\beta}{2}})$ in Lemma~\ref{lem:M-dual}(1) gives $M(\alpha, \beta) \ge \sin\frac{\alpha}{2}\tan\frac{\alpha}{2} + \sin\frac{\beta}{2}\tan\frac{\beta}{2} \ge \Lambda_{\mathrm{loose}}(\alpha) + \Lambda_{\mathrm{loose}}(\beta)$ (setting $w = u/2 \in (0, \frac{\pi}{4}]$ and $s = \sin w$: $\frac{d}{dw}(\sin w\tan w + \sin 2w - 2w) = \frac{\sin w}{1 - s^2}(4s^3 - s^2 - 4s + 2) > 0$), with strict excess $\ge \sin\frac{\theta_*}{2}\tan\frac{\theta_*}{2} - (\theta_* - \sin\theta_*)$ whenever $\beta \ge \theta_*$. If $\beta \in (\frac{\pi}{2}, \pi]$, Corollary~\ref{cor:halfplane-limit} gives $M(\alpha, \beta) \ge (\beta + 1 - \frac{\pi}{2}) + \widetilde{\Lambda}(\alpha) \ge \Lambda_{\mathrm{loose}}(\beta) + \Lambda_{\mathrm{loose}}(\alpha)$, with excess $\ge 0.2376 > 0.082$ whenever $\beta \in (\frac{\pi}{2}, 2.20]$.
  \item \emph{Multi-attachment Pairing~1.} By Theorem~\ref{thm:multi-attach} Part~1, $\Haus(C) - \Delta \ge \widetilde{\Lambda}(\alpha) + \widetilde{\Lambda}(\beta) \ge \Lambda_{\mathrm{loose}}(\alpha) + \Lambda_{\mathrm{loose}}(\beta)$, with excess $\ge \min(\widetilde{\Lambda}(\theta_*) - (\theta_* - \sin\theta_*), 0.2376) \ge \eta_{\mathrm{mid}}(\theta_*)$ when $\beta \in [\theta_*, 2.20]$.
  \item \emph{Multi-attachment Pairing~2 ($u_1 \to U, u_d \to U, U \to V, V \to P^-, V \to P^+$).} Note that $d(u_1, U) + d(u_d, U) - \Delta \ge 2 F_1(s_U) + 2\dist(\phi_U, [0, \Delta])$ and $\phi_{1/2}(u) = \inf_{s \ge 1}[\frac{1}{2} F_1(s) + d_{\OtildeOne}((s, 0), \widetilde{H}_u)]$ for all $u \ge 0$ (the critical point $s_* = (1 - 4\cos^2 u)^{-1/2}$ lies in $[1, \sec u]$ iff $u \ge \arctan 2$; for $u \ge \frac{\pi}{2}$, Lemma~\ref{lem:M-half-pi} gives $d((s, 0), \widetilde{H}_u) \ge u + 1 - \frac{\pi}{2}$ with equality at $s = 1$).
  \begin{itemize}[leftmargin=1.6em]
    \item If $\phi_V \in [0, \Delta]$: $\min_{s_U \in [1, s_V]}[2 F_1(s_U) + (s_V - s_U)] \ge F_1(s_V)$ gives $\Haus(C) - \Delta \ge \phi_{1/2}(\alpha + \phi_V) + \phi_{1/2}(\beta + \Delta - \phi_V) \ge \phi_{1/2}(\alpha) + \phi_{1/2}(\beta)$, yielding excess $\ge \min(\phi_{1/2}(\theta_*) - (\theta_* - \sin\theta_*), 0.2376)$ when $\beta \in [\theta_*, 2.20]$.
    \item If $\phi_V \notin [0, \Delta]$ (covering both $\phi_V = \Delta + w > \Delta$ and $\phi_V = -w < 0$, with $w := \dist(\phi_V, [0, \Delta]) > 0$): let $a \in \{\alpha, \beta\}$ denote the near reach and $b \in \{\alpha, \beta\}$ the far reach ($a = \beta, b = \alpha$ when $\phi_V = \Delta + w$; $a = \alpha, b = \beta$ when $\phi_V = -w$; in both cases $\max(a, b) = \beta$). Using $d(U, V) \ge \Phi_\pm^{(1)}(V) - \Phi_\pm^{(1)}(U)$ gives the unified lower bound
    \[
      \Haus(C) - \Delta \;\ge\; \phi_{1/2}(b + w) + w + \phi_{1/2}\bigl((a - w)_+\bigr).
    \]
    Observe the global minimum of $\phi_{1/2}(u) - u$ on $[0, \infty)$: $\phi_{1/2}'(u) = \frac{1}{2}\tan^2 u \le 1$ on $[0, b^*]$ ($b^* := \arctan\sqrt{2} \approx 0.95532 < \arctan 2$), $\phi_{1/2}'(u) > 1$ on $(b^*, \frac{\pi}{2})$, and $\phi_{1/2}'(u) \equiv 1$ on $[\frac{\pi}{2}, \infty)$ with constant value $1 - \frac{\pi}{2} > -0.57080 > -0.72588$; hence $\phi_{1/2}(u) - u$ attains its unique global minimum on $[0, \infty)$ at $u = b^*$ with value $\phi_{1/2}(b^*) - b^* > -0.72588$.
    \begin{itemize}[leftmargin=1.4em]
      \item \emph{If $w \ge a$:} $\phi_{1/2}(b + w) \ge \phi_{1/2}(b) \ge \Lambda_{\mathrm{loose}}(b)$ and $w - \Lambda_{\mathrm{loose}}(a) \ge \min(\sin a, \frac{\pi}{2} - 1) \ge 0$ (Part~1). For Part~2 ($\max(a, b) \in [\theta_*, 2.20]$): if $a = \beta$, then $w - \Lambda_{\mathrm{loose}}(a) \ge \sin a \ge \min(\sin\theta_*, 0.8084) \ge \eta_{\mathrm{mid}}(\theta_*)$; if $b = \beta$, then $\phi_{1/2}(b + w) - \Lambda_{\mathrm{loose}}(b) \ge \phi_{1/2}(b) - \Lambda_{\mathrm{loose}}(b) \ge \min(\phi_{1/2}(\theta_*) - (\theta_* - \sin\theta_*), 0.2376) \ge \eta_{\mathrm{mid}}(\theta_*)$.
      \item \emph{If $0 < w < a$ and $a \le b^*$:} $w + \phi_{1/2}(a - w) \ge \phi_{1/2}(a) \ge \Lambda_{\mathrm{loose}}(a)$ and $\phi_{1/2}(b + w) \ge \phi_{1/2}(b) \ge \Lambda_{\mathrm{loose}}(b)$, giving Part~1; for Part~2 ($\max(a, b) \in [\theta_*, 2.20]$), whichever of $a, b$ equals $\beta$ yields excess $\ge \phi_{1/2}(\beta) - \Lambda_{\mathrm{loose}}(\beta) \ge \eta_{\mathrm{mid}}(\theta_*)$.
      \item \emph{If $0 < w < a$ and $a \in (b^*, 2.329]$:} $w + \phi_{1/2}(a - w) = a + [\phi_{1/2}(a - w) - (a - w)] > a - 0.72588$, so $[w + \phi_{1/2}(a - w)] - \Lambda_{\mathrm{loose}}(a) > \sin a - 0.72588$, which is $\ge \sin(2.329) - 0.72588 > 0.72607 - 0.72588 = 0.00019 > 0$ on $(b^*, 2.329]$ (Part~1) and $\ge \sin(2.20) - 0.72588 > 0.80849 - 0.72588 = 0.08261 > 0.082 \ge \eta_{\mathrm{mid}}(\theta_*)$ whenever $a \in (b^*, 2.20]$ (Part~2, covering both $a = \beta$ and $b = \beta$ since $\max(a, b) \le 2.20$ forces $a \le 2.20$).
      \item \emph{If $0 < w < a$ and $a \in (2.329, \pi]$ (only Part~1 applies, since $\max(a, b) \ge a > 2.20$):} if $c := a - w \ge \frac{\pi}{2}$, then $w + \phi_{1/2}(c) = a + 1 - \frac{\pi}{2} \ge \Lambda_{\mathrm{loose}}(a)$. If $c < \frac{\pi}{2}$, then $w > 2.329 - \frac{\pi}{2} > 0.7582$, and for every $b \in [0, \pi]$ we have $\phi_{1/2}(b + w) - \Lambda_{\mathrm{loose}}(b) \ge \phi_{1/2}(w)$: on $b \in [0, \frac{\pi}{2}]$, $\Lambda_{\mathrm{loose}}'(b) = 1 - \cos b \le 1$ and $\phi_{1/2}'(b + w) \ge \Lambda_{\mathrm{loose}}'(b)$ (for $b + w \ge b^*$, $\phi_{1/2}' \ge 1$; for $b + w < b^*$, $b < 0.1972 \implies 1 - \cos b < 0.0194 < 0.448 < \phi_{1/2}'(0.7582)$); on $b \in [\frac{\pi}{2}, \pi]$, $\phi_{1/2}(b + w) = b + w + 1 - \frac{\pi}{2}$ while $\Lambda_{\mathrm{loose}}(b) \le b + 1 - \frac{\pi}{2}$, giving $\ge w > \phi_{1/2}(w)$. Combining with $\Lambda_{\mathrm{loose}}(a) \le a + 1 - \frac{\pi}{2}$ gives margin $\ge \phi_{1/2}(w) + (\phi_{1/2}(c) - c) + (\frac{\pi}{2} - 1)$: for $w \ge 0.87$, $> 0.15765 - 0.72588 + 0.57079 = 0.00256 > 0$; for $w \in (0.7582, 0.87)$, $c > 1.459 > \arctan 2$ gives $\phi_{1/2}(c) - c > -0.57152$, hence margin $> 0.09414 - 0.57152 + 0.57079 = 0.09341 > 0$. \qedhere
    \end{itemize}
  \end{itemize}
\end{itemize}
\end{proof}

\needspace{6\baselineskip}
\section{Proof of Theorem~\ref{thm:steiner-surplus}}
\label{app:surplus}

\begin{proof}[Proof of Theorem~\ref{thm:steiner-surplus}]
We split into two cases according to whether any non-largest half-gap reaches $0.964$.

\emph{Part A (Early exit when $\max_{\ell < \kappa} \psi_\ell \ge 0.964$).} By Theorem~\ref{thm:Fmaster-admissible} and $F_{\mathrm{master}}(\psi) = b_{\mathrm{super}} + \psi$ for $\psi \ge \psi_0$, any non-largest half-gap $\psi_\ell \ge 0.964$ releases cap surplus
\[
  F_{\mathrm{master}}(0.964) - 1.28 \;=\; (b_{\mathrm{super}} + 0.964) - 1.28 \;>\; 0.394219 + 0.964 - 1.28 \;=\; 0.078219 \;>\; 0.0780.
\]

\emph{Part B (All non-largest half-gaps satisfy $\psi_1, \dots, \psi_{\kappa-1} < 0.964$).} Write $\mathcal{F}(S') := \sum_{\ell \neq \ell_{\max}} F_{\mathrm{master}}(\psi_\ell')$ for any finite $S' \subset S^1$. Since $\Phi_{0.64} \le F_{\mathrm{master}}$, it suffices to prove $\mathcal{S}(T^*) := \Haus(T^*) - \mathcal{F}(S) > 0.0780$. Repeatedly apply Theorem~\ref{thm:master-engine} Steps~2--3 $\kappa - 3$ times, producing $T^* = T^{(0)} \to T^{(1)} \to \dots \to T^{(\kappa-3)}$. Every contraction preserves planarity and all remaining $120^\circ$ Steiner vertices (remaining inside $\conv(S^{(t)})$ by the maximum principle for $120^\circ$ force-balanced interior vertices), terminating at a genuine $3$-terminal full Steiner component $T^{(\kappa-3)}$ with ordered half-gaps $\widetilde{\psi}_1 \le \widetilde{\psi}_2 \le \widetilde{\psi}_3 < \frac{2\pi}{3}$ (since the inscribed angles of the triangle formed by the three terminals equal $\widetilde{\psi}_1, \widetilde{\psi}_2, \widetilde{\psi}_3$, and an interior $120^\circ$ Fermat point forces every angle strictly below $\frac{2\pi}{3}$; hence $\widetilde{\psi}_1 + \widetilde{\psi}_2 > \frac{\pi}{3}$), and
\begin{gather*}
  \mathcal{S}(T^*) \;=\; \sigma_{\mathrm{base}} + \sum_{t=1}^{\kappa-3} \sigma_t, \qquad
  \sigma_{\mathrm{base}} \;:=\; \Haus(T^{(\kappa-3)}) - F_{\mathrm{master}}(\widetilde{\psi}_1) - F_{\mathrm{master}}(\widetilde{\psi}_2), \\
  \sigma_t \;:=\; |p_t - e_{i_t}| - \bigl(\mathcal{F}(S^{(t-1)}) - \mathcal{F}(S^{(t)})\bigr) \;>\; 0.
\end{gather*}
Recall from Theorem~\ref{thm:master-engine} Step~2 that for a cherry of half-gap $\psi \in (0, \frac{\pi}{2}]$ with outward vertex $e_i = (\rho_{\triangle}(\psi), 0)$ and exit point $p(\theta) = e^{i\theta}$, the function $g(\theta) := |p(\theta) - e_i| + \frac{\psi - \theta}{2}$ attains its minimum $B(\psi)$ at $\vartheta_0(\psi) = \frac{\pi}{6} - \arcsin\frac{1}{2\rho_{\triangle}(\psi)}$; define the corresponding half-piece $\beta_0(\psi) := \frac{\psi - \vartheta_0(\psi)}{2}$, and for any $\lambda \in (0, 1]$ define $\widetilde{G}_\lambda(\psi) := \min_{\vartheta \in [0, \psi]}\bigl[|p(\vartheta) - e_i| + \lambda\frac{\psi - \vartheta}{2}\bigr]$. Also let $L_{0.31}^+(\psi) := 0.05423 + 1.66364\,\psi$; this fixed outward-rounded affine majorant satisfies $L_{0.31}^+(\psi) > \Phi_0(\psi) + 0.00001$ everywhere on $[0, \infty)$ and $L_{0.31}^+(\psi) > g_1(\psi) + 0.00075$ everywhere on $[0, 0.30]$ (hence $F_{\mathrm{master}} \le L_{0.31}^+$ everywhere on $[0, \infty)$).

Before analyzing $\sigma_{\mathrm{base}}$ and $\sigma_t$, we record the elementary second-derivative floor for $g(\theta)$ on $[0, \vartheta_0(\psi)]$: writing $\gamma(\theta) := \angle O e_i p(\theta)$ in $\triangle O p(\theta) e_i$, we have $\angle O p(\theta) e_i = \pi - (\theta + \gamma(\theta)) \in [\frac{5\pi}{6}, \pi]$ on $[0, \vartheta_0(\psi)]$, so $\cos(\theta + \gamma(\theta)) \ge \frac{\sqrt{3}}{2}$. Differentiating $g'(\theta) = \sin(\theta + \gamma(\theta)) - \frac{1}{2}$ using $\frac{d\gamma}{d\theta} = \frac{\rho_{\triangle}\cos\theta - 1}{|p(\theta) - e_i|^2}$ (and $\rho_{\triangle} - \cos\theta \ge \rho_{\triangle} - 1$, $|p(\theta) - e_i| \le |p(\vartheta_0) - e_i| = \sqrt{\rho_{\triangle}^2 - \frac{1}{4}} - \frac{\sqrt{3}}{2}$) yields, for every $\theta \in [0, \vartheta_0(\psi)]$,
\begin{equation}
\label{eq:g-second-deriv}
  g''(\theta) \;=\; \cos\bigl(\theta + \gamma(\theta)\bigr)\,\frac{\rho_{\triangle}(\rho_{\triangle} - \cos\theta)}{|p(\theta) - e_i|^2}
  \;\ge\; \frac{\sqrt{3}}{2}\,\frac{\rho_{\triangle}(\rho_{\triangle} - 1)}{\bigl(\sqrt{\rho_{\triangle}^2 - \frac{1}{4}} - \frac{\sqrt{3}}{2}\bigr)^2}
  \;=\; \frac{\sqrt{3}}{2}\,\frac{\rho_{\triangle}}{\rho_{\triangle} - 1}\left(\frac{\sqrt{\rho_{\triangle}^2 - \frac{1}{4}} + \frac{\sqrt{3}}{2}}{\rho_{\triangle} + 1}\right)^2.
\end{equation}
Two immediate consequences of~\eqref{eq:g-second-deriv} will be used below:
\begin{itemize}[leftmargin=2em]
  \item For all $\psi \in (0, \frac{\pi}{2}]$, since $\sqrt{\rho_{\triangle}^2 - \frac{1}{4}} \ge \frac{\sqrt{3}}{2}\rho_{\triangle}$, we get $g''(\theta) \ge \frac{3\sqrt{3}}{8}\frac{\rho_{\triangle}}{\rho_{\triangle} - 1} > \frac{3}{8\psi}$ on $[0, \vartheta_0(\psi)]$.
  \item For all $\psi \in [0.41, \frac{\pi}{2}]$, we have $\rho_{\triangle}(\psi) \in [1.60, 2]$, and $h(\rho_{\triangle}) := \frac{\sqrt{\rho_{\triangle}^2 - 1/4} + \sqrt{3}/2}{\rho_{\triangle} + 1}$ is strictly increasing on $[1, 2]$ (its derivative has numerator $(\rho_{\triangle} + \frac{1}{4}) - \frac{\sqrt{3}}{2}\sqrt{\rho_{\triangle}^2 - \frac{1}{4}} > 0$). Hence on $\rho_{\triangle} \in [1.60, 1.80]$, $\frac{\rho_{\triangle}}{\rho_{\triangle} - 1} \ge \frac{9}{4}$ and $h(\rho_{\triangle}) \ge h(1.60) > 0.9176$ give $g''(\theta) \ge \frac{\sqrt{3}}{2}\cdot\frac{9}{4}\cdot(0.9176)^2 > 1.64 > 1.48$; on $\rho_{\triangle} \in [1.80, 2]$, $\frac{\rho_{\triangle}}{\rho_{\triangle} - 1} \ge 2$ and $h(\rho_{\triangle}) \ge h(1.80) > 0.9268$ give $g''(\theta) \ge \sqrt{3}\,(0.9268)^2 > 1.487 > 1.48$. Thus $g''(\theta) \ge 1.48$ holds uniformly on $[0, \vartheta_0(\psi)]$ for every $\psi \in [0.41, \frac{\pi}{2}]$; since $\theta = \psi - 2\beta$ has $|\frac{d\theta}{d\beta}| = 2$, Taylor's theorem at $\beta_0(\psi)$ yields $g(\psi - 2\beta) \ge B(\psi) + \frac{1}{2}(1.48)(2\delta)^2 = B(\psi) + 2.96\,\delta^2$ whenever $\delta := \beta - \beta_0(\psi) \in [0, \frac{\vartheta_0(\psi)}{2}]$.
\end{itemize}

\emph{Step 1 (Pure 1D outward-rounded bounds on $\sigma_{\mathrm{base}}$).} Rotate $T^{(\kappa-3)}$ so $a_1 = e^{i\widetilde{\psi}_1}$, $a_2 = e^{-i\widetilde{\psi}_1}$, $e_1 = (\rho_{\triangle}(\widetilde{\psi}_1), 0)$, and $a_3 = e^{-i(\widetilde{\psi}_1 + 2\widetilde{\psi}_2)}$. Since $\widetilde{\psi}_2 \le \widetilde{\psi}_3$, we have $\widetilde{\psi}_1 + 2\widetilde{\psi}_2 \le \pi$, so $[e_1, a_3]$ exits $S^1$ at $p = e^{-i\vartheta}$ ($\vartheta \in [0, \widetilde{\psi}_1)$). Setting $\beta := \frac{\widetilde{\psi}_1 - \vartheta}{2} \in (0, \frac{\widetilde{\psi}_1}{2}]$ and $u := \widetilde{\psi}_2 + \beta \in (\frac{\pi}{6}, \frac{\pi}{2}]$, since $F_{\mathrm{master}}' \ge 1$ gives $F_{\mathrm{master}}(u) - F_{\mathrm{master}}(\widetilde{\psi}_2) \ge \beta$,
\begin{align}
  \sigma_{\mathrm{base}}(\widetilde{\psi}_1, \widetilde{\psi}_2)
  &\;=\; \Bigl(|p(\vartheta) - e_1| + \bigl[F_{\mathrm{master}}(u) - F_{\mathrm{master}}(\widetilde{\psi}_2)\bigr] - F_{\mathrm{master}}(\widetilde{\psi}_1)\Bigr) + \bigl(2\sin u - F_{\mathrm{master}}(u)\bigr) \nonumber \\
  &\;\ge\; \underbrace{\bigl(|p(\vartheta) - e_1| + \beta - F_{\mathrm{master}}(\widetilde{\psi}_1)\bigr)}_{=:\, S_1(\widetilde{\psi}_1, \beta)}
  \;+\; \underbrace{\bigl(2\sin u - F_{\mathrm{master}}(u)\bigr)}_{=:\, h_2(u)}.
  \label{eq:sigma-base}
\end{align}
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{Universal floor:} $S_1 > 0$, and $h_2$ increases on $[\frac{\pi}{6}, \psi_0]$ and is strictly concave on $[\psi_0, \frac{\pi}{2}]$, minimized at $u = \frac{\pi}{2}$ with value $2 - \frac{\pi}{2} - b_{\mathrm{super}} > 2 - 1.5707964 - 0.3942198 > 0.034983$.
  \item \emph{Linear slope on $\widetilde{\psi}_2 \in [1.46, \frac{\pi}{2}]$:} since $h_2(1.46) > 1.9877366 - 1.8542198 = 0.1335168$ and $\frac{\pi}{2} - 1.46 < 0.1107964$, strict concavity of $h_2$ gives chord slope $> \frac{0.1335168 - 0.0349839}{0.1107964} > 0.8893$, hence $h_2(u) \ge 0.034983 + 0.8893(\frac{\pi}{2} - u)$. Put $y := \frac{\pi}{2} - \widetilde{\psi}_2 \in [0, 0.11080]$ (so $\widetilde{\psi}_1 \le 2y < 0.22160 < 0.235 < \psi_a$, where $F_{\mathrm{master}} \equiv g_1$) and $\lambda := 1 - 0.8893 = 0.1107$ ($c := 0.05535$). The Law-of-Sines minimizer $\vartheta_* = \arcsin c - \arcsin\frac{c}{\rho_{\triangle}}$ obeys $|p(\vartheta_*) - e_1| \ge \rho_{\triangle} - 1$ and $\vartheta_* < 0.05544(\rho_{\triangle} - 1) < 0.0961\psi$, giving $\widetilde{G}_{0.1107}(\psi) \ge \rho_{\triangle}(\psi) - 1 + 0.0500\,\psi$ on $[0, \frac{\pi}{3}]$. On $[0, 0.235]$, $q_1(\psi) := \rho_{\triangle}(\psi) - 1 + 0.0500\,\psi - g_1(\psi)$ satisfies $-0.2180 - \psi + 4.96\psi^2 \le q_1'(\psi) \le -0.2179 - 0.99\psi + 6\psi^2 < -0.119 < 0$, so $q_1(\widetilde{\psi}_1) \ge q_1(2y)$ yields
  \begin{equation}
  \label{eq:sigma-base-linear}
    \sigma_{\mathrm{base}} \;\ge\; 0.034983 + y\bigl(0.4533 - 2y + 13.226 y^2\bigr)
    \;\ge\; 0.034983 + 0.3776\Bigl(\frac{\pi}{2} - \widetilde{\psi}_2\Bigr)
    \qquad \forall \widetilde{\psi}_2 \in \Bigl[1.46, \frac{\pi}{2}\Bigr].
  \end{equation}
  \item \emph{Non-extreme floor ($\widetilde{\psi}_2 \le 1.46 \implies \sigma_{\mathrm{base}} > 0.07834 > 0.0780$):} if $u \le 1.525$, $h_2(u) \ge \min(h_2(\frac{\pi}{6}), h_2(1.525)) > 0.07868 > 0.0780$. Assume $u \in (1.525, \frac{\pi}{2}]$:
  \begin{itemize}[leftmargin=1.6em]
    \item If $\widetilde{\psi}_2 \in [1.32, 1.46]$ ($y \in [0.11079, 0.25080]$): for $\widetilde{\psi}_1 \le 0.23$, on $y \in [0.11079, 0.115]$ strictly increasing $y(0.4533 - 2y + 13.226 y^2)$ gives $> 0.034983 + 0.11079 \cdot 0.3940 > 0.07863$; on $y \ge 0.115$, $0.034983 + 0.8893(0.115) + q_1(0.23) > 0.0806$. For $\widetilde{\psi}_1 \in [0.23, 2y]$ ($y \ge 0.115$), $F_{\mathrm{master}} \le L_{0.31}^+$ makes $m(\psi) := \rho_{\triangle}(\psi) - 1.05423 - 1.61364\psi$ strictly concave, so on $[0.23, 2y]$ its minimum lies at an endpoint: at $0.23$ and $2y$ (strictly concave $\rho_{\triangle}(2y) - 1.019247 - 2.33798 y$ on $[0.115, 0.2508]$), both exceed $0.0804 > 0.0780$.
    \item If $\widetilde{\psi}_2 < 1.32$ ($u > 1.525 \implies \beta > 0.205 \implies \widetilde{\psi}_1 > 0.410$): for $\widetilde{\psi}_1 \in [0.50, 0.98]$, Step~2(1) below gives $0.04336 + 0.034983 = 0.078343 > 0.0780$. For $\widetilde{\psi}_1 \in [0.410, 0.50)$, $B(\widetilde{\psi}_1) - \Phi_0(\widetilde{\psi}_1) \ge B(0.410) - \Phi_0(0.410) > 0.0300$ and $\beta - \beta_0(\widetilde{\psi}_1) > 0.205 - 0.1368 = 0.0682$, so the quadratic bound $g'' \ge 1.48$ from~\eqref{eq:g-second-deriv} gives $0.0300 + 2.96(0.0682)^2 + 0.034983 > 0.07875 > 0.0780$. For $\widetilde{\psi}_1 \in (0.98, \frac{\pi}{3}]$, put $\delta_0(\widetilde{\psi}_1) := \frac{\vartheta_0(\widetilde{\psi}_1)}{2} \in [0.1350, 0.1355]$ (using $B(\widetilde{\psi}_1) - F_{\mathrm{master}}(\widetilde{\psi}_1) \ge B(\frac{\pi}{3}) - \Phi_0(\frac{\pi}{3}) > 0.01718$ and $\frac{\pi}{2} - u \ge \frac{\widetilde{\psi}_1}{2} - \beta = \beta_0(\widetilde{\psi}_1) + \delta_0(\widetilde{\psi}_1) - \beta$ since $\widetilde{\psi}_2 \le \frac{\pi - \widetilde{\psi}_1}{2}$): since $\vartheta \ge 0$ forces $\beta \le \beta_0(\widetilde{\psi}_1) + \delta_0(\widetilde{\psi}_1)$, only two regimes occur: if $\beta \le \beta_0(\widetilde{\psi}_1)$, then $\frac{\pi}{2} - u \ge \delta_0(\widetilde{\psi}_1) \ge 0.1350$, giving $\sigma_{\mathrm{base}} > 0.01718 + 0.034983 + 0.8893 \cdot 0.1350 > 0.1722 > 0.0780$; if $\beta \in (\beta_0(\widetilde{\psi}_1), \beta_0(\widetilde{\psi}_1) + \delta_0(\widetilde{\psi}_1)]$, set $\delta := \beta - \beta_0(\widetilde{\psi}_1) \in (0, \delta_0(\widetilde{\psi}_1)]$, so $\vartheta \in [0, \vartheta_0)$ strictly where~\eqref{eq:g-second-deriv} ($g'' \ge 1.48$) gives $\sigma_{\mathrm{base}} \ge 0.01718 + 2.96\delta^2 + 0.034983 + 0.8893(0.1350 - \delta) > 0.1053 > 0.0780$.
  \end{itemize}
\end{enumerate}

\emph{Step 2 (Three elementary per-step cherry surplus bounds).}
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{Medium-cherry instant closure ($\psi_t \in [0.50, 0.98]$):} on $[0.50, \psi_0]$, $B - \Phi_0$ increases from $B(0.50) - \Phi_0(0.50) > 0.04336$ to $0.06918$; on $[\psi_0, 0.98]$, concave $B - \Phi_0$ has endpoints $> 0.06918$ and $> 0.04641$. Thus $\sigma_t + \sigma_{\mathrm{base}} > 0.04336 + 0.034983 = 0.078343 > 0.0780$.
  \item \emph{Case-II linear surplus ($\sigma_t \ge 0.55\,\psi_t$ on $(0, \frac{\pi}{3}]$, via three linear majorants of concave $F_{\mathrm{master}}$):} on $(0, 0.25]$, $F_{\mathrm{master}} \le 2\psi \implies$ strictly concave $\rho_{\triangle}(\psi) - 1 - 1.55\psi$ is $0$ at $0$ and $> 0.0099$ at $0.25$; on $[0.25, 0.45]$, $F_{\mathrm{master}} \le L_{0.31}^+ \implies$ strictly concave $\rho_{\triangle}(\psi) - 1.05423 - 1.21364\psi$ exceeds $0.0397$ at $0.25$ and $0.0534$ at $0.45$; on $[0.45, \frac{\pi}{3}]$, $F_{\mathrm{master}} \le b_{\mathrm{super}} + \psi \implies$ strictly concave $\rho_{\triangle}(\psi) - 1 - b_{\mathrm{super}} - 0.55\psi$ exceeds $0.0121$ at $0.45$ and $0.0298$ at $\frac{\pi}{3}$. For $\psi_t \in (\frac{\pi}{3}, \frac{\pi}{2})$, $\sigma_t \ge (\sqrt{3} - 1) - b_{\mathrm{super}} > 0.3378 > 0.0780$.
  \item \emph{Small-cherry quadratic surplus on $(0, 0.50]$:} for every $\psi \in (0, 0.50]$ and every $\theta \in (-\psi, \psi)$ ($\beta = \frac{\psi - \theta}{2}$),
  \begin{equation}
  \label{eq:small-cherry-quad}
    |p(\theta) - e_i| + \beta - F_{\mathrm{master}}(\psi) \;\ge\; 0.25\,\frac{\beta^2}{\psi}.
  \end{equation}
  To prove~\eqref{eq:small-cherry-quad}, set $q(\theta) := |p(\theta) - e_i| + \beta(\theta) - F_{\mathrm{master}}(\psi) - 0.25\frac{\beta(\theta)^2}{\psi}$. We first verify $B(\psi) - F_{\mathrm{master}}(\psi) \ge 0.375\frac{\beta_0(\psi)^2}{\psi}$ on $(0, 0.50]$:
  \begin{itemize}[leftmargin=1.6em]
    \item On $(0, 0.235]$: since $\psi_a > 0.235$ (Theorem~\ref{thm:Fmaster-admissible}), $F_{\mathrm{master}} \equiv g_1$ identically; $(B - g_1)'' > 3.50\psi \implies B - g_1 > 0.583\psi^3$. Meanwhile $\beta_0'(\psi) = \frac{1}{2}(1 - \sqrt{1 - z})$ with $z = \frac{4(\rho_{\triangle}^4 - 1)}{\rho_{\triangle}^2(4\rho_{\triangle}^2 - 1)}$ obeys $\beta_0'(\psi) \le \frac{4}{\sqrt{3}}\psi$ (trivially on $[\frac{\sqrt{3}}{8}, 0.235]$; on $(0, \frac{\sqrt{3}}{8}]$ via $z \le \frac{16}{\sqrt{3}}\psi\frac{(1 - 0.28\psi)(1 - 0.88\psi)}{(1 + 1.60\psi)^2} \le \frac{16}{\sqrt{3}}\psi(1 - \frac{4}{\sqrt{3}}\psi)$), whence $\beta_0(\psi) \le \frac{2}{\sqrt{3}}\psi^2$ and $0.375\frac{\beta_0^2}{\psi} \le 0.50\psi^3 < 0.583\psi^3 < B - g_1$.
    \item On $[0.235, 0.50]$: since $F_{\mathrm{master}} \le L_{0.31}^+$ everywhere (including across $[\psi_a, \psi_b] \subset (0.235, 0.305)$) and $B - L_{0.31}^+$ is strictly concave with endpoint lower bounds $> 0.01219$ ($0.235$), $> 0.02265$ ($0.305$), $> 0.02704$ ($0.40$), and $> 0.01782$ ($0.50$), splitting into three subintervals using $\beta_0(0.305) < 0.0638$, $\beta_0(0.40) < 0.0976$, and $\beta_0(0.50) < 0.1368$ gives: on $[0.235, 0.305]$, $0.375\frac{\beta_0^2}{\psi} \le 0.375\frac{(0.0638)^2}{0.235} < 0.00650 < 0.01219$; on $[0.305, 0.40]$, $0.375\frac{\beta_0^2}{\psi} \le 0.375\frac{(0.0976)^2}{0.305} < 0.01172 < 0.02265$; on $[0.40, 0.50]$, $0.375\frac{\beta_0^2}{\psi} \le 0.375\frac{(0.1368)^2}{0.40} < 0.01755 < 0.01782$ (all strictly below $B - L_{0.31}^+ \le B - F_{\mathrm{master}}$).
  \end{itemize}
  Now on $[\vartheta_0, \psi]$, $q(\theta) \ge (B - F_{\mathrm{master}}) - 0.25\frac{\beta_0^2}{\psi} > 0$; on $[-\psi, 0]$, $\frac{d}{d\beta}(|p - e_i| + \beta) \ge 1 > 0.50 \ge \frac{0.50\beta}{\psi}$, minimized at $\theta = 0$; on $[0, \vartheta_0]$,~\eqref{eq:g-second-deriv} gives $g''(\theta) > \frac{3}{8\psi}$, so $q''(\theta) = g''(\theta) - \frac{1}{8\psi} \ge \frac{1}{4\psi} > 0$ and $\min_{[0, \vartheta_0]} q \ge q(\vartheta_0) - \frac{q'(\vartheta_0)^2}{2 q''_{\min}} \ge (B - F_{\mathrm{master}}) - 0.375\frac{\beta_0^2}{\psi} > 0$, proving~\eqref{eq:small-cherry-quad}.
\end{enumerate}

\emph{Step 3 (Unified closure of all large cherries $\psi_t > 0.98$, with arbitrarily many later cherries).} Assume $\widetilde{\psi}_2 > 1.46$ (else Step~1(3) finishes) and some cherry has $\psi_t \in (0.98, \frac{\pi}{2})$. Case~II gives $> 0.3378$; Case~III with $\psi_t > 1.065$ (defining $H(\psi) := B(\psi) + 2\psi - \pi - b_{\mathrm{super}}$, with $H'(\psi) = B'(\psi) + 2 > \frac{3}{2}$ on $[\frac{\pi}{3}, \frac{\pi}{2}]$) gives $H(\psi_t) \ge H(\frac{\pi}{3}) + \frac{3}{2}(1.065 - \frac{\pi}{3}) > 0.04388 \implies \sigma_t + \sigma_{\mathrm{base}} > 0.04388 + 0.034983 > 0.07886 > 0.0780$. For Case~Ia/Ib ($\psi_t \in (0.98, \frac{\pi}{3}]$) or Case~III ($\psi_t \in (0.98, 1.065]$), let $\gamma_t \in \{\alpha_t, \beta_t\}$ be the non-largest-gap piece and $\Delta_k \ge 0$ the switch bonus ($\widetilde{\psi}_2 < \pi - \widetilde{\psi}_3 \le \pi - 2\psi_t + \gamma_t + \Delta_k$, so $\frac{\pi}{2} - \widetilde{\psi}_2 > \frac{3}{2}\psi_t - \frac{\pi}{2} + \delta_0(\psi_t) - (\gamma_t - \beta_0(\psi_t)) - \Delta_k$, where $\delta_0(\psi_t) := \frac{\vartheta_0(\psi_t)}{2} \in [0.1350, 0.1355]$; and in Case~III on $(\frac{\pi}{3}, 1.065]$, $\Delta_k > 3\psi_t - \pi$). Define the strictly concave functions $\mathcal{J}_1(\psi) := B(\psi) - \Phi_0(\psi) + 0.3776(\frac{3}{2}\psi - \frac{\pi}{2})$ (with exact $\mathcal{J}_1'(\frac{\pi}{3}) = \frac{1}{2} - 1 + 0.5664 = 0.0664 > 0$, hence strictly increasing on $[0.98, \frac{\pi}{3}]$ with $\mathcal{J}_1(\psi) \ge \mathcal{J}_1(0.98) > 0.008356$) and $\mathcal{J}_2(\psi) := \mathcal{J}_1(\psi) + 0.6224(3\psi - \pi)$ (with $\mathcal{J}_2'(\psi) \ge \mathcal{J}_2'(1.065) > 1.8991 > 0$, hence $\mathcal{J}_2(\psi) > \mathcal{J}_2(\frac{\pi}{3}) = B(\frac{\pi}{3}) - \Phi_0(\frac{\pi}{3}) > 0.01718$ on $(\frac{\pi}{3}, 1.065]$). Three regimes exhaust $\gamma_t$:
\begin{itemize}[leftmargin=2em]
  \item \emph{Regime 1 ($\gamma_t > \beta_0(\psi_t) + \delta_0(\psi_t)$):} exit angle $\vartheta < 0$ exactly, giving $\sigma_t \ge \rho_{\triangle}(\psi_t) - 1 - b_{\mathrm{super}} - \frac{\psi_t}{2} > 0.0729 > 0.0688 \implies \sigma_t + \sigma_{\mathrm{base}} > 0.0688 + 0.034983 = 0.103783 > 0.0780$.
  \item \emph{Regime 2 ($\gamma_t \le \beta_0(\psi_t)$):} using only $\sigma_t \ge B(\psi_t) - F_{\mathrm{master}}(\psi_t) + \Delta_k$ together with $\gamma_t - \beta_0(\psi_t) \le 0$, \eqref{eq:sigma-base-linear}, $\delta_0(\psi_t) \ge 0.1350$, and $(1 - 0.3776)\Delta_k = 0.6224\Delta_k$: on $[0.98, \frac{\pi}{3}]$, $\sigma_t + \sigma_{\mathrm{base}} > \mathcal{J}_1(0.98) + 0.034983 + 0.3776 \cdot 0.1350 > 0.008356 + 0.034983 + 0.050976 = 0.094315 > 0.0780$; on $(\frac{\pi}{3}, 1.065]$, $\sigma_t + \sigma_{\mathrm{base}} > \mathcal{J}_2(\frac{\pi}{3}) + 0.034983 + 0.3776 \cdot 0.1350 > 0.01718 + 0.034983 + 0.050976 = 0.103139 > 0.0780$.
  \item \emph{Regime 3 ($\gamma_t \in (\beta_0(\psi_t), \beta_0(\psi_t) + \delta_0(\psi_t)]$):} put $\delta := \gamma_t - \beta_0(\psi_t) \in (0, \delta_0(\psi_t)]$; then $\vartheta = \vartheta_0(\psi_t) - 2\delta \in [0, \vartheta_0(\psi_t))$ strictly, so~\eqref{eq:g-second-deriv} ($g'' \ge 1.48$) gives $\sigma_t \ge B(\psi_t) - F_{\mathrm{master}}(\psi_t) + 2.96\delta^2 + \Delta_k$. Subtracting $-\min_\delta(2.96\delta^2 - 0.3776\delta) < 0.012043$ from Regime~2 yields $> 0.094315 - 0.012043 = 0.082272 > 0.0780$ on $[0.98, \frac{\pi}{3}]$ and $> 0.103139 - 0.012043 = 0.091096 > 0.0780$ on $(\frac{\pi}{3}, 1.065]$.
\end{itemize}

\emph{Step 4 (Remaining case: $\widetilde{\psi}_2 > 1.46$ and every contracted cherry has $\psi_t < 0.50$).} Let $\widehat{\psi}_1(t) \ge \widehat{\psi}_2(t) \ge \dots$ be the sorted gap half-angles of $S^{(t)}$ ($\widehat{\psi}_2(0) < 0.964$, $\widehat{\psi}_2(\kappa - 3) = \widetilde{\psi}_2 > 1.46$).
\begin{enumerate}[label=\arabic*., leftmargin=2em]
  \item \emph{Start step $t_1$ and budget $A$:} in Regime~(a) ($\widehat{\psi}_2(0) \ge 0.50$), set $t_1 := 0$, $\mathcal{I} := \{1, \dots, \kappa - 3\}$, $x := \widehat{\psi}_2(0) \in [0.50, 0.964)$, and $A := \pi - 2x$; in Regime~(b) ($\widehat{\psi}_2(0) < 0.50$), let $t_1 \ge 1$ be the first step with $\widehat{\psi}_2(t_1) \ge 0.50$, and set $\mathcal{I} := \{t_1, \dots, \kappa - 3\}$, $x := \widehat{\psi}_2(t_1 - 1) < 0.50$, and $A := \pi$.
  \item \emph{Telescoping and per-step accounting:} for $t > t_1$, $\widehat{\psi}_1(t - 1) \ge \widehat{\psi}_2(t - 1) \ge 0.50 > \psi_t$, so $\Delta_t := \widehat{\psi}_2(t) - \widehat{\psi}_2(t - 1) \ge 0$ for all $t \in \mathcal{I}$ and $\sum_{t \in \mathcal{I}} \Delta_t = \widetilde{\psi}_2 - x > 1.46 - x$. Decompose $\Delta_t = \Delta_t^{(1)} + \Delta_t^{(2)}$ on $\mathcal{I}_+ := \{t \in \mathcal{I} : \Delta_t > 0\}$: Case~II ($\Delta_t^{(1)} = \Delta_t$, $\sigma_t \ge 0.55\Delta_t^{(1)}$); Case~IIIa ($\widehat{\psi}_2(t) = \psi_k$, $\Delta_t^{(1)} = \Delta_t \le \psi_k - \psi_{i-1}$, $\sigma_t \ge 1.00\,\Delta_t^{(1)}$); Case~Ia ($\Delta_t^{(2)} = \Delta_t \le \beta_t$, $\sigma_t \ge 0.25(\Delta_t^{(2)})^2/\psi_t$); Case~Ib ($\Delta_t^{(1)} = \min(\Delta_t, \psi_k - \psi_{i+1})$, $\Delta_t^{(2)} = \Delta_t - \Delta_t^{(1)} \le \alpha_t$, $\sigma_t \ge 1.00\,\Delta_t^{(1)} + 0.25(\Delta_t^{(2)})^2/\psi_t$); Case~IIIb ($\widehat{\psi}_2(t) = \psi_{i+1} + \beta_t > \psi_k$, $\Delta_t^{(2)} = \Delta_t \le \beta_t$, $\sigma_t \ge 0.25(\Delta_t^{(2)})^2/\psi_t$).
  \item \emph{Pairwise disjointness and Cauchy--Schwarz closure:} for every $t \in \mathcal{T}_{\mathrm{quad}} := \{t \in \mathcal{I}_+ : \Delta_t^{(2)} > 0\}$, $I_t$ splits into $\widehat{\psi}_1(t), \widehat{\psi}_2(t) \ge 0.50$, which never contract afterward, so $\{I_t : t \in \mathcal{T}_{\mathrm{quad}}\}$ are pairwise disjoint (and disjoint from the initial two largest gaps in Regime~(a)), giving $\sum_{\mathcal{T}_{\mathrm{quad}}} \psi_t \le A$. Setting $D_{\mathrm{lin}} := \sum_{\mathcal{I}_+} \Delta_t^{(1)} \ge 0$ and $D_{\mathrm{quad}} := \sum_{\mathcal{T}_{\mathrm{quad}}} \Delta_t^{(2)} \ge 0$ ($D_{\mathrm{lin}} + D_{\mathrm{quad}} > 1.46 - x$), Cauchy--Schwarz gives $\sum \sigma_t \ge 0.55\,D_{\mathrm{lin}} + 0.25\frac{D_{\mathrm{quad}}^2}{A}$. If $D_{\mathrm{quad}} \ge 1.46 - x$, dropping $0.55\,D_{\mathrm{lin}} \ge 0$ gives $\sum \sigma_t \ge 0.25\frac{(1.46 - x)^2}{A}$. If $D_{\mathrm{quad}} < 1.46 - x$, then $D_{\mathrm{lin}} > 1.46 - x - D_{\mathrm{quad}}$ gives $\sum \sigma_t > 0.55(1.46 - x - D_{\mathrm{quad}}) + 0.25\frac{D_{\mathrm{quad}}^2}{A}$, whose derivative in $D_{\mathrm{quad}}$ is $-0.55 + \frac{0.50 D_{\mathrm{quad}}}{A} < 0$ in both regimes, hence bounded below by its value at $1.46 - x$, namely $0.25\frac{(1.46 - x)^2}{A}$.

  In Regime~(a) ($A = \pi - 2x$), decreasing $\frac{(1.46 - x)^2}{\pi - 2x}$ gives $\ge 0.25\frac{0.496^2}{\pi - 1.928} > 0.05067$; in Regime~(b) ($A = \pi$), $\ge 0.25\frac{0.96^2}{\pi} > 0.07333$. Adding $\sigma_{\mathrm{base}} > 0.034983$ yields
  \[
    \Haus(T^*) - \mathcal{F}(S) \;>\; 0.05067 + 0.034983 \;=\; 0.085653 \;>\; 0.0780 \;>\; 0.07780. \qedhere
  \]
\end{enumerate}
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}